\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{mathrsfs,xurl,array}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The Reduced Baum-Connes Conjecture Holds for Closed Real-Analytic Nonpositively Curved 5-Manifolds with Flat-Intersecting Rank-2 Walls, Including Abresch-Schroeder Blow-Ups},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Hy}{\mathbb{H}}

\newcommand{\cF}{\mathcal{F}}
\newcommand{\cW}{\mathcal{W}}

\newcommand{\cT}{\mathcal{T}}
\newcommand{\CMH}{\mathcal{C}_{\mathrm{MH}}}
\newcommand{\CODH}{\mathcal{C}_{\mathrm{ODH}}}
\newcommand{\CAT}{\mathrm{CAT}}
\newcommand{\asdimAN}{\mathrm{asdim}_{\mathrm{AN}}}
\newcommand{\dimAN}{\mathrm{dim}_{\mathrm{AN}}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Cone}{\operatorname{Cone}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Min}{\operatorname{Min}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Or}{\operatorname{O}}

\title[Reduced Baum--Connes for Rank-2 Wall Real-Analytic 5-Manifolds]{The Reduced Baum--Connes Conjecture Holds for Closed Real-Analytic Nonpositively Curved 5-Manifolds with Flat-Intersecting Rank-2 Walls, Including Abresch--Schroeder Blow-Ups}
\author{Dave Goel}
\subjclass[2020]{Primary 46L80; Secondary 19K35, 20F67, 53C23}
\keywords{Baum--Connes conjecture, CAT(0) groups, convolution decay rate, operator diameter-halving, real-analytic nonpositively curved manifolds, Abresch--Schroeder blow-ups}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://github.com/david44hello/paper_reduced_baum_connes_rank2_wall_5manifolds/tree/v1}{December 29, 2026, 17:30 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/CBWPV.WKHPB}{mathpreprints.org/CBWPV.WKHPB}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We establish membership in the operator diameter-halving class $\mathcal{C}_{\mathrm{ODH}}$, zero exponential convolution decay rate $\lim_{R\to\infty} R^{-1}\log C_w(R)=0$, and the reduced Baum--Connes conjecture with trivial complex coefficients for new classes of irreducible rank-$1$ closed real-analytic nonpositively curved $5$-manifolds with intersecting codimension-$1$ walls, addressing the rank-$2$ wall regime of the higher-dimensional real-analytic manifold problem posed in Goel (2026). First, we prove that every closed irreducible rank-$1$ real-analytic nonpositively curved $5$-manifold satisfying the rank-$2$ wall hypotheses (H1)--(H2)---whose maximal higher-rank submanifolds consist of finitely many $\Gamma$-orbits of closed rank-$2$ walls $W\cong Q^3\times\mathbb{R}_W$ (with irreducible nonflat $3$-dimensional bases $Q^3$ and pairwise $3$-flat intersections) and isolated flats disjoint from walls with isolated Tits components---automatically satisfies pairwise wall orthogonality, absence of triple wall intersections (ruling out both transverse and co-axial triple intersections), and the isolated flats property in every base $Q^3$; combining these geometric constraints with radial-band localization and three-dimensional $\mathrm{CAT}(0)$ Assouad--Nagata compression yields $\widetilde{M}^5\in\mathcal{C}_{\mathrm{ODH}}$. Second, we show that every closed real-analytic $5$-manifold equipped with the metric constructed by Abresch and Schroeder (1996) satisfies these hypotheses---resolving the non-orientability of blown-up $3$-dimensional strata via a finite cover diffeomorphic to the orientable double $D(M_0^+)$---and exhibit explicit infinite pairwise non-homeomorphic arithmetic families with intersecting walls whose universal covers lie in $\mathcal{C}_{\mathrm{ODH}}$, without establishing finiteness of asymptotic Assouad--Nagata dimension. Third, for Abresch--Schroeder blow-ups in all dimensions $n\ge 4$, we prove an $N$-fold $\mathrm{CAT}(0)$ tree-of-spaces reduction to closed convex chambers $C$, uncover an exponential indexed overlap trap $c_1\exp(cR)$ for naive codimension-$2$ stratum neighborhoods in dimension $6$ when a triple wall intersection occurs together with a hierarchical-threshold repair restoring uniform overlap multiplicity~$1$ per codimension (total $\le 2$, without claiming coverage of the bad set), and give an explicit concise $\mathbb{H}^3$ convex-chamber counterexample showing that uniform boundary adherence fails to lock geodesics to a single supporting wall.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/CBWPV.WKHPB}{mathpreprints.org/CBWPV.WKHPB} and \href{https://github.com/david44hello/paper_reduced_baum_connes_rank2_wall_5manifolds/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 17:30 UTC} --- v1: \href{https://github.com/david44hello/paper_reduced_baum_connes_rank2_wall_5manifolds/tree/v1}{GitHub}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_reduced_baum_connes_rank2_wall_5manifolds/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}\label{sec:intro}

The reduced Baum--Connes conjecture with trivial complex coefficients remains open for general cocompact $\CAT(0)$ groups. Recent work of Ma, Tiwari, and Yu \cite{MTY26} established that zero exponential convolution decay rate,
\[
  \lim_{R\to\infty}\frac{\log C_w(R)}{R} \;=\; 0
\]
(where $C_w(R)$ denotes the supremum of $\|\lambda(f)\|_{C^*_r(\Gamma)}/\|f\|_{\ell^2(\Gamma)}$ over nonzero functions $f\in\C[\Gamma]$ supported in the word-length ball $B_\Gamma(R)$ of radius $R$), implies the reduced Baum--Connes conjecture for any discrete group $\Gamma$ acting properly and cocompactly by isometries on a proper $\CAT(0)$ space $X$, and verified this decay criterion whenever $X$ has finite asymptotic Assouad--Nagata dimension ($\asdimAN(X)<\infty$). Combining the polynomial partition estimates of Peteranderl and Stadler \cite{PS26a} with iterative operator-norm diameter-halving, \cite{Goe26} derived polynomial-scale operator localization and introduced a quasi-isometry-invariant class $\CODH$ of metric spaces that contains all spaces of finite $\asdimAN$ and applies in settings where finiteness of $\asdimAN$ remains unknown (cf.\ \cite[Open Question~7.3]{Goe26}), and proved that every cocompact $\CAT(0)$ group acting on $X\in\CODH$ (as well as all of its finitely generated subgroups and finitely generated amenable-kernel extensions with subexponential ambient kernel growth) has zero convolution decay rate and satisfies the reduced Baum--Connes conjecture.

In particular, \cite[Theorem~6.1]{Goe26} proved $\widetilde{M}^4\in\CODH$ for every closed real-analytic Riemannian $4$-manifold $M^4$ of nonpositive sectional curvature ($K\le 0$), even when codimension-$1$ walls $Q^2\times\R$ intersect orthogonally along $2$-flats and generate nonstandard Tits boundary components outside the relatively hyperbolic regime of \cite{Hin05} (cf.\ \cite{HS98}). Extending this theorem to closed real-analytic nonpositively curved $n$-manifolds for $n\ge 5$ was posed explicitly in \cite[Open Question~7.4]{Goe26}, where two new obstacles were highlighted: codimension-$1$ walls have dimension $n-1\ge 4$, moving beyond Papasoglu and Swenson's bound $\dimAN\le 3$ for $\CAT(0)$ $3$-manifolds \cite{PS26b}, and three or more maximal walls can potentially intersect.

The purpose of this note is to resolve the rank-$2$ wall regime satisfying hypotheses \textup{(H1)--(H2)} in dimension~$5$---including all five-dimensional real-analytic blow-up manifolds equipped with the metric constructed by Abresch and Schroeder \cite[Theorem~1.1]{AS96}---and to isolate precisely where the four- and five-dimensional localization mechanism succeeds and where it breaks down starting in dimension~$6$. Throughout, $\E^k$ denotes $k$-dimensional Euclidean space, $\Stab_\Gamma(M)$ the setwise stabilizer of a submanifold $M\subset X$ in $\Gamma$, and $\pi_A:X\to A$ the nearest-point projection onto a closed convex subset $A\subset X$.

\begin{theorem}[Rank-$2$ wall real-analytic nonpositively curved $5$-manifolds]\label{thm:dim5-rank2}
Let $M^5$ be a closed real-analytic Riemannian $5$-manifold of nonpositive sectional curvature ($K\le 0$), with universal cover $X=\widetilde{M}^5$ and fundamental group $\Gamma=\pi_1(M^5)$. Assume that $X$ is irreducible of rank~$1$, and that:
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=*]
\item Every maximal higher-rank complete totally geodesic submanifold $M\subset X$ is closed ($M/\Stab_\Gamma(M)$ is compact), belongs to finitely many $\Gamma$-orbits, and is either:
  \begin{itemize}[leftmargin=1.5em]
  \item a \emph{rank-$2$ codimension-$1$ wall} $W\cong Q^3\times\R_W$, where $Q^3$ is an irreducible nonflat real-analytic $3$-dimensional Hadamard manifold (family $\cW$), or
  \item an \emph{isolated Euclidean flat} $F\cong\E^2,\E^3,$ or $\E^4$ (family $\cF_{\mathrm{iso}}$) disjoint from every wall $W\in\cW$, whose ideal boundary $\partial_\infty F$ is a connected component of the Tits boundary $\partial_T X$.
  \end{itemize}
\item Whenever two distinct walls $W_1,W_2\in\cW$ intersect, their intersection $W_1\cap W_2$ is a $3$-flat $\E^3$.
\end{enumerate}
Then the following hold automatically:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \textbf{Orthogonality and projection:} Every pair of intersecting distinct walls $W_1,W_2\in\cW$ meets orthogonally ($W_1\perp W_2$) with $\pi_{W_1}(W_2)=W_1\cap W_2$ and distinct singular $\R_W$-fiber directions inside $T_p(W_1\cap W_2)$ ($\alpha_{\min}:=\min_{W_1\neq W_2,\,W_1\cap W_2\neq\emptyset}\angle(\R_{W_1},\R_{W_2})>0$, with the convention $\alpha_{\min}:=\frac{\pi}{2}$ if no two distinct walls intersect).
\item \textbf{No triple wall intersections:} No three distinct walls in $\cW$ intersect ($W_1\cap W_2\cap W_3=\emptyset$, ruling out both transverse and co-axial triple intersections, where $W_1\cap W_2=W_1\cap W_3$).
\item \textbf{Isolated flats in every wall base:} Every $3$-dimensional wall base $Q^3$ has the isolated flats property \cite{HK05} and all $2$-flats in $Q^3$ are pairwise disjoint (in particular, $Q^3$ covers a closed orientable $3$-manifold, and no Seifert-fibered JSJ piece over a hyperbolic $2$-orbifold occurs in any closed orientable $3$-manifold quotient of $Q^3$).
\item \textbf{$\CODH$, zero decay, and reduced Baum--Connes:} $X\in\CODH$. Consequently, $\Gamma$ has zero exponential convolution decay rate ($\lim_{R\to\infty} R^{-1}\log C_w(R)=0$), and $\Gamma$---as well as every finitely generated subgroup $H\le\Gamma$ and every finitely generated amenable-kernel extension $1\to N\to E\to H\to 1$ satisfying $\log|N\cap B_E(R)|=o(R)$ for word-length balls $B_E(R)$ of $E$---satisfies the reduced Baum--Connes conjecture with trivial complex coefficients.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:dim5-rank2} applies unconditionally to every five-dimensional blow-up manifold equipped with the Abresch--Schroeder metric from \cite[Theorem~1.1]{AS96}, establishing $\widetilde{M}^5\in\CODH$ for irreducible rank-$1$, non-product $5$-manifolds (with intersecting codimension-$1$ walls in the arithmetic families below) without requiring a finite asymptotic Assouad--Nagata dimension bound (cf.\ \cite[Open Question~7.3]{Goe26}).

\begin{theorem}[Abresch--Schroeder dimension-$5$ blow-ups]\label{thm:as96-dim5}
Let $(M^5,g)$ be any closed real-analytic nonpositively curved $5$-manifold obtained from a compact hyperbolic $5$-manifold $H^5/\Gamma'$ by blowing up a conjugation-closed family of codimension-$2$ fixed-point submanifolds $\bar V_1,\dots,\bar V_N$ of finite-order rotations (intersecting pairwise orthogonally in codimension~$4$) and equipping the blow-up with the real-analytic metric $g$ constructed by Abresch--Schroeder \cite[Theorem~1.1]{AS96}. Then $(M^5,g)$ satisfies hypotheses \textup{(H1)--(H2)} of Theorem~\ref{thm:dim5-rank2} (with $\cF_{\mathrm{iso}}=\emptyset$ and $\alpha_{\min}=\frac{\pi}{2}$), so $\widetilde{M}^5\in\CODH$, $\lim_{R\to\infty} R^{-1}\log C_w(R)=0$, and $\pi_1(M^5)$ satisfies the reduced Baum--Connes conjecture with trivial complex coefficients. Moreover, by \cite[Theorem~1.2]{AS96} (also verified directly in Section~\ref{sec:as96-dim5} for deep congruence levels), for the diagonal quadratic form $q(x)=x_1^2+\dots+x_5^2-\sqrt{2}\,x_6^2$ over $\Z[\sqrt{2}]$, explicit arithmetic lattices in the orthochronous orthogonal group $\Or^+(q;\Z[\sqrt{2}])$ (preserving the upper sheet $H^5=\{q=-1,\,x_6>0\}$ and conjugate in $\mathrm{GL}_6(\R)$ into $\Or^+(5,1)$) yield infinite families of pairwise non-homeomorphic such irreducible rank-$1$ $5$-manifolds with intersecting codimension-$1$ walls.
\end{theorem}

\begin{remark}[Why five-dimensional Abresch--Schroeder blow-ups do not expose the higher-dimensional obstruction]
A subtle topological point arises in verifying irreducibility of each $3$-dimensional wall base $Q^3=\widetilde{\bar V_i^*}$ in Theorem~\ref{thm:as96-dim5}: by \cite[Theorem~1.1, Proposition~3.4, and Theorem~3.7(iii)]{AS96}, blowing up a codimension-$2$ closed geodesic in $\bar V_i$ introduces a M\"obius twist in its normal bundle, making $\bar V_i^*$ non-orientable so that ordinary integer degree-$1$ simplicial volume comparisons on $\bar V_i^*\to\bar V_i$ fail. We resolve this cleanly in Section~\ref{sec:as96-dim5} by passing to a finite cover of $\bar V_i^*$ (the orientation double cover of its pullback to the orientation cover $\bar V_i^+$) diffeomorphic to the orientable double $D(M_0^+)$ of the geodesic-link complement $M_0^+=\bar V_i^+\setminus\bigsqcup\mathring{N}(\gamma_r^+)$ along its incompressible boundary tori. More broadly, Theorem~\ref{thm:as96-dim5} shows that Abresch--Schroeder dim-$5$ manifolds still inherit $W_1\cap W_2\cap W_3=\emptyset$ ($2+2+2=6>5$) and isolated-flat $3$-dimensional bases, whereas the genuine higher-dimensional obstructions to \cite[Open Question~7.4]{Goe26} begin with non-$\R$-splitting walls $Q_1^2\times Q_2^2$ or rank-$3$ walls $Q^2\times\R^2$ in general dim~$5$, and with triple wall intersections $W_1\cap W_2\cap W_3\cong\E^3$ and codimension-$2$ strata $W_1\cap W_2\cong Q_{12}^2\times\R^2$ whose asymptotic cones $(Q_{12}^2)_\omega\times\R^2$ fail to be locally compact in Abresch--Schroeder dim~$6$.
\end{remark}

Our third main result analyzes Abresch--Schroeder blow-ups in all dimensions $n\ge 4$ and pinpoints both what survives and what breaks in dimension~$6$.

\begin{theorem}[Higher-dimensional Abresch--Schroeder chamber reduction, hierarchical multiplicity-$1$ overlap bound, and the $\Hy^3$ locking obstruction]\label{thm:higher-dim-as96}
Let $(M^n,g)$ ($n\ge 4$) be any closed real-analytic nonpositively curved $n$-manifold equipped with the metric $g$ constructed by Abresch--Schroeder \cite[Theorem~1.1]{AS96}, with blown-up totally geodesic hypersurfaces $\widehat{V}_1,\dots,\widehat{V}_N$, universal cover $X^n=\widetilde{M}^n$, fundamental group $\Gamma=\pi_1(M^n)$, and wall lift families $\cW=\bigsqcup_{j=1}^N\cW_j$ (where $\cW_j$ consists of the connected components of the preimage of $\widehat{V}_j$).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \textbf{$N$-fold chamber reduction (all $n\ge 4$).} Sequential cutting along the $N$ lift families $\cW_1,\dots,\cW_N$ (each consisting of pairwise disjoint walls) and $N$-fold application of the $\CAT(0)$ tree-of-spaces closure theorem \cite[Theorem~4.4(1)]{Goe26} reduce $X^n\in\CODH$ to membership $C\in\CODH$ for each closed convex chamber $C=\overline{\text{component of }X^n\setminus\bigcup\cW}$, which has $K<0$ strictly on $\intr(C)$ and finitely many $\Gamma$-orbits.
\item \textbf{Exponential naive overlap trap and hierarchical multiplicity-$1$ repair (dimension~$6$).} For $n=6$ with a triple wall intersection (which exists by \cite[Theorem~1.2]{AS96} for even dimension $n=6$), in the radial-band operator-compression framework of Section~\ref{sec:prelim} (with $1$-Lipschitz map $\psi:U\to X^6$, $Y=\psi(U)$, basepoint $p\in Y$, scale $R\ge R_0$, and $2R$-neighborhoods $N_{2R}^U$), there exist constants $c_1,c>0$ such that the naive codimension-$2$ stratum neighborhoods $N_{2R}^U(\psi^{-1}(S_{W_1\cap W_2}^{\mathrm{naive}}))$ (defined in Section~\ref{sec:higher-dim} without single-wall exclusion) exhibit exponential indexed overlap multiplicity $\ge c_1\exp(cR)$ at an explicit bad radial point $x\in B_m(Y;p)$ along a pure-$\R_{W_1}$ geodesic (where $W_1\cong Q_{W_1}^4\times\R_{W_1}$). Conversely, there exist sufficiently small hierarchical alignment thresholds $\epsilon_1\in(0,1]$ and $\epsilon_2\in(0,\frac{1}{8}\epsilon_1]$ (assigning a bad point to a codimension-$2$ stratum $W_1\cap W_2$ only if not already captured by a single wall at threshold $\epsilon_1$) restoring uniform overlap multiplicity~$\le 1$ at each codimension (total multiplicity~$\le 2$, controlling overlap multiplicity only without establishing a covering theorem for $B_m(Y;p)$), without invoking curvature estimates beyond \cite[Theorem~1.1]{AS96}.
\item \textbf{Failure of supporting-wall geodesic locking in convex chambers.} Already in the upper half-space model of $\Hy^3$, for the convex right-angled chamber $C=\{x\ge 0,\,y\ge 0,\,z>0\}\subset\Hy^3$ bounded by orthogonal totally geodesic walls $W_1=\{y=0\}$ and $W_2=\{x=0\}$, there exists an explicit sequence of complete geodesics $\alpha_k\subset C$ satisfying $\sup_{t\in\R} d_{\Hy^3}(\alpha_k(t),\partial C)\to 0$ yet attaining pointwise distances $d_{\Hy^3}(\alpha_k(t),W_2)\ge\operatorname{arsinh}(1)$ along the negative tail $t\to-\infty$ and $d_{\Hy^3}(\alpha_k(t),W_1)\ge\operatorname{arsinh}(1)$ along the positive tail $t\to+\infty$ (diverging to $+\infty$ at both ends). In Abresch--Schroeder dimension~$6$, when triple wall intersections occur, this combines with loss of crossing-stratum separation ($\epsilon_0=0$, where $\epsilon_0:=\inf d_X(W_1\cap W_2,W_3)$ over distinct walls with $W_1\cap W_2\neq\emptyset$) and non-local-compactness of the $\CAT(0)$ asymptotic cone $(W_1\cap W_2)_\omega\cong(Q_{12}^2)_\omega\times\R^2$ of crossing strata to break the hypotheses of Steps~2 and~3 of the four- and five-dimensional rectangle-unicoherence localization argument (Remark~\ref{rem:dim6-breakdown}).
\end{enumerate}
\end{theorem}

\medskip\noindent\textbf{Relation to prior work.} This paper builds directly on \cite{Goe26} (as well as \cite{MTY26,PS26a,PS26b,AS96}). Specifically, we use the operator diameter-halving class $\CODH$, radial-band partition, and permanence theorems of \cite{Goe26}, and Section~\ref{sec:proof-thm1} explicitly adapts the four-dimensional radial-band localization and $6$-step Gate Lemma architecture of \cite[Section~6 and Appendix~C]{Goe26} (Lemmas~C.1--C.2 and Proposition~6.3) to five-dimensional rank-$2$ wall manifolds. Our new contributions are: (i) the five-dimensional structural geometry of Propositions~\ref{prop:wall-ortho-no-triple} and~\ref{prop:q3-isolated-flats} (automatic wall orthogonality, absence of triple wall intersections, and isolated pairwise-disjoint $2$-flats in every $3$-dimensional wall base $Q^3$), together with the five-dimensional singular-fiber identification, $Q^3$-projected exit-slope bound, $\R^3$-packing upgrade, and wall compression via \cite{PS26b} in Section~\ref{sec:proof-thm1}; (ii) the orientable-double irreducibility proof and explicit infinite arithmetic families for five-dimensional Abresch--Schroeder blow-ups in Section~\ref{sec:as96-dim5}; and (iii) the higher-dimensional chamber reduction, six-dimensional naive overlap trap and hierarchical multiplicity-$1$ repair, and $\Hy^3$ convex-chamber counterexample in Section~\ref{sec:higher-dim}.

\medskip\noindent\textbf{Organization.} After a brief proof sketch below, Section~\ref{sec:prelim} recalls the exact definitions and closure tools from \cite{Goe26,PS26b} together with a constant-distance corollary of the Sandwich Lemma. Section~\ref{sec:structure} proves parts~\textup{(a)--(c)} of Theorem~\ref{thm:dim5-rank2}. Section~\ref{sec:proof-thm1} proves Theorem~\ref{thm:dim5-rank2}\textup{(d)} by adapting the radial-band localization and $6$-step Gate Lemma framework of \cite[Section~6 and Appendix~C]{Goe26} to dimension~$5$. Section~\ref{sec:as96-dim5} proves Theorem~\ref{thm:as96-dim5} and constructs the explicit arithmetic families. Section~\ref{sec:higher-dim} proves Theorem~\ref{thm:higher-dim-as96}.

\section*{Idea of the proof}

The proof of \textbf{Theorem~\ref{thm:dim5-rank2}} combines three geometric mechanisms. First, in Section~\ref{sec:structure}, real-analytic extension of parallel sets shows that any singular fiber $\ell=\{q\}\times\R_W$ of a codimension-$1$ wall $W=Q^3\times\R_W$ satisfies $P_X(\ell)=W$ (else $P_X(\ell)$ would contain a nonempty open set and split an $\R$-factor off the irreducible manifold $X$). Whenever two distinct walls $W_1,W_2$ meet along a $3$-flat $F$, both singular directions must lie in $T_p F$ and be distinct, and applying the Sandwich Lemma to singular lines of $W_2$ forces $W_1\perp W_2$ and $\pi_{W_1}(W_2)=F$. If three distinct walls met at a point, their three mutually orthogonal normals would force their pairwise $3$-flat intersections to contain a common $2$-flat $F^2$ whose parallel set $P_X(F^2)$ has nonempty interior, splitting an $\E^2$-factor off $X$ and giving a contradiction. Second, for each wall base $Q^3$, Eberlein's theorem extracts a closed orientable $3$-manifold quotient $N^{3,+}$, while real-analyticity makes every $2$-flat $E\subset Q^3$ have thin parallel sets $P_{Q^3}(\gamma)=E$; hence all $2$-flats in $Q^3$ are pairwise disjoint and Hruska--Kleiner's isolated flats property holds, forcing every parallel set in the asymptotic cone $(Q^3)_\omega$ to be at most $\R^2$. Third, in Section~\ref{sec:proof-thm1}, we transfer the radial-band localization and $6$-step Gate Lemma of \cite[Section~6 and Appendix~C]{Goe26} to dimension~$5$: any bad radial band produces an unbounded bundle of parallel geodesics in $X_\omega$ whose interpolating strips adhere uniformly to $\bigcup\cW$ (excluding $\cF_{\mathrm{iso}}$ by strong contraction and local compactness of flats). Along any wall $W'$, non-singular directions have parallel sets in $(W')_\omega$ isometric to at most $\R^3$ (locally compact), driving singular-fiber identification; no perpendicular flat half-strip in $Q^3$ supplies a uniform $Q^3$-projected exit slope; and upgrading the rectangle-unicoherence packing contradiction from $\R^2$ to $\R^3$ along crossing $3$-flats completes localization, assigning each bad point to a unique singularly aligned wall $W^*\cong Q^3\times\R_{W^*}$ where Papasoglu--Swenson's bound $\dimAN(Q^3)\le 3$ \cite{PS26b} compresses the operator.

For \textbf{Theorem~\ref{thm:as96-dim5}} (Section~\ref{sec:as96-dim5}), strict negative curvature off $\bigcup\cW$ forces every maximal higher-rank submanifold to lie in $\cW$ ($\cF_{\mathrm{iso}}=\emptyset$), and $2+2+2=6>5$ ensures that the blown-up closed geodesics in each hyperbolic $3$-dimensional stratum $\bar V_i$ are pairwise disjoint. Because real codimension-$2$ blow-up introduces a M\"obius twist making $\bar V_i^*$ non-orientable, we pass to a finite cover diffeomorphic to the orientable double $D(M_0^+)$ of the geodesic-link complement $M_0^+$ along its boundary tori, verify $\pi_1$-injectivity of those tori via Hatcher's Loop Theorem, and exclude any reducible splitting $Q^3\cong Q^2\times\R$ by isotoping the tori to vertical Seifert tori and obtaining a Seifert--van Kampen Dehn-filling contradiction with $H_3(\bar V^+;\Z)\cong\Z$. Explicit infinite pairwise non-homeomorphic arithmetic families arise from commuting order-$2$ and order-$4$ rotations in $\Or^+(q;\Z[\sqrt{2}])$, deep congruence levels, and a $\Z/2$-degree-$1$ straight-simplex volume bound.

For \textbf{Theorem~\ref{thm:higher-dim-as96}} (Section~\ref{sec:higher-dim}), cutting sequentially along the $N$ pairwise disjoint wall-lift families $\cW_1,\dots,\cW_N$ applies the $\CAT(0)$ tree-of-spaces closure theorem $N$ times to reduce $X^n\in\CODH$ to closed convex chambers $C$. In dimension~$6$ when a triple wall intersection occurs, exponential orbit growth of the word-hyperbolic fundamental group of the blown-up surface $\bar V_{13}^*$ produces $c_1\exp(cR)$ distinct crossing strata $W_{12}^{(k)}$ within distance $R$ of an explicit pure-$\R_{W_1}$ bad radial point, causing exponential naive overlap. Proving each $4$-dimensional wall base $Q_W^4$ is irreducible of rank~$1$ (via Chern--Gauss--Bonnet on $\bar V$ and Euler characteristic additivity giving $\chi(\bar V^*)>0$, unimodular $2$-dimensional Lie groups, and Margulis's Normal Subgroup Theorem) gives asymptotic collapse along full-support flat directions, so excluding single-wall captures for sufficiently small hierarchical thresholds $\epsilon_1\in(0,1]$ and $\epsilon_2\in(0,\frac{1}{8}\epsilon_1]$ restores multiplicity~$\le 1$ per codimension (total $\le 2$, without claiming coverage of the bad set). Finally, an explicit semicircle family $\alpha_\delta$ in a right-angled $\Hy^3$ chamber stays within $\sqrt{\delta}$ of $\partial C$ while diverging from each wall at opposite ends, illustrating how loss of crossing-stratum separation ($\epsilon_0=0$) at triple intersections and non-local-compactness of $(Q_{12}^2)_\omega$ obstruct the $4$D/$5$D localization hypotheses in dimension~$6$.

\section{Preliminaries}\label{sec:prelim}

We recall the operator diameter-halving framework of \cite{Goe26}. For a finitely generated group $\Gamma$ with word-length ball $B_\Gamma(R)$, the convolution decay function is $C_w(R):=\sup\{\|\lambda(f)\|_{C^*_r(\Gamma)}/\|f\|_{\ell^2(\Gamma)} : f\in\C[\Gamma]\setminus\{0\},\,\operatorname{supp}(f)\subseteq B_\Gamma(R)\}$ \cite{MTY26,Goe26}. For any subset $Z$ of a pseudometric space $(U,d_U)$ and $r\ge 0$, we write $N_r^U(Z):=\{u\in U : d_U(u,Z)\le r\}$ for the closed $r$-neighborhood of $Z$. Fix the slowly growing scale functions $D(R):=(\log\log R)^{1/4}$ and $\varepsilon(R):=(\log R)^{-2}$ for $R\ge 16$, and set $M_0(R):=\exp(R/(\log R)^2)$.

\begin{definition}[Operator diameter-halving class $\CODH$; \cite{Goe26}, Definition~2.2]\label{def:codh}
A metric space $(X,d_X)$ belongs to $\CODH$ if for every $\beta\ge 1$, $C_1\ge 1$, and $C_{\mathrm{card}}\ge 1$, there exist $C_2>0$, $D_0\ge 1$, and $R_0\ge 16$ such that for all $R\ge R_0$, every $\Delta\in[D_0 D(R)R, C_1 R^\beta]$, every finite nonempty pseudometric space $(U,d_U)$ with $|U|\le\exp(C_{\mathrm{card}} R^\beta)$, every $1$-Lipschitz map $\psi:U\to X$ with $\diam_X(\psi(U))\le\Delta$, and every entrywise nonnegative operator $T$ on $\ell^2(U)$ of $d_U$-propagation $\le R$ (meaning $T_{u,v}=0$ whenever $d_U(u,v)>R$), there exists a nonempty subset $U'\subset U$ satisfying
\[
  \diam_X\bigl(\psi(U')\bigr)\;\le\;\frac{\Delta}{3}
  \qquad\text{and}\qquad
  \|P_{U'} T P_{U'}\|\;\ge\;\exp\!\left(-\frac{C_2 R}{(\log R)^2}\right)\|P_U T P_U\|.
\]
A family $\{X_i\}_{i\in I}$ belongs \emph{uniformly} to $\CODH$ if $(C_2,D_0,R_0)$ can be chosen independent of $i\in I$. We also recall the measure-halving subclass $\CMH\subseteq\CODH$ of \cite[Definition~2.2(1)]{Goe26}, in which for every $\beta\ge 1$ and $C_1\ge 1$ there exist $C_2>0$, $D_0\ge 1$, and $R_0\ge 16$ such that for all $R\ge R_0$ and every $\Delta\in[D_0 D(R)R, C_1 R^\beta]$, every probability measure $\pi$ on a finite nonempty $Y\subset X$ with $\diam_X(Y)\le\Delta$ admits $Y'\subset Y$ with $\pi(Y')>0$, $\diam_X(Y')\le\frac{\Delta}{4}$, and $\pi(N_{2R}^X(Y')\cap Y)\le\exp(C_2 R/(\log R)^2)\pi(Y')$.
\end{definition}

We use the following results established in \cite{Goe26} and \cite{PS26b}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \textbf{Decay vanishing, reduced Baum--Connes, and subgroup/extension transfer (\cite[Theorem~2.5 and Corollary~2.6]{Goe26}):} If $\Gamma$ acts properly and cocompactly by isometries on a proper $\CAT(0)$ space $X\in\CODH$, then $\lim_{R\to\infty} R^{-1}\log C_w(R)=0$ and $\Gamma$---as well as every finitely generated subgroup $H\le\Gamma$ and every finitely generated amenable-kernel extension $1\to N\to E\to H\to 1$ with $\log|N\cap B_E(R)|=o(R)$---satisfies the reduced Baum--Connes conjecture with trivial complex coefficients.
\item \textbf{Quasi-isometric embeddings, finite $\asdimAN$, products, and $\CAT(0)$ trees of spaces (\cite[Proposition~2.4, Theorem~4.1, and Theorem~4.4(1)]{Goe26}):} $\CODH$ is inherited by quasi-isometrically embedded subspaces, contains all spaces with $\asdimAN<\infty$, is closed under finite metric products, and is closed under unbounded-degree $\CAT(0)$ trees of spaces when the ambient space $X=\bigcup_{v\in V(\cT)} X_v$ is proper $\CAT(0)$ and its closed convex vertex spaces $\{X_v\}$ belong uniformly to $\CODH$ and satisfy $[x,y]_X\cap X_v\neq\emptyset$ whenever $x\in X_u$, $y\in X_w$, and $v\in[u,w]_{\cT}$.
\item \textbf{Radial-band partition (\cite[Proposition~3.1(1) and Lemma~2.3]{Goe26}):} Let $X$ be a proper $\CAT(0)$ space of uniform exponential packing constant $C_X$ (meaning every $1$-separated subset of any closed ball of radius $r\ge 0$ in $X$ has cardinality $\le\exp(C_X(r+1))$, automatically satisfied by cocompact Hadamard manifolds). Fix $\beta\ge 1$, $C_1\ge 1$, $C_{\mathrm{card}}\ge 1$, $D_0\ge 1$, sufficiently large $R\ge R_0$, $\Delta\in[D_0 D(R)R, C_1 R^\beta]$, a finite nonempty pseudometric space $(U,d_U)$ with $|U|\le\exp(C_{\mathrm{card}} R^\beta)$, a $1$-Lipschitz map $\psi:U\to X$ with $Y:=\psi(U)$ and $\diam_X(Y)\le\Delta$, a basepoint $p\in Y$, and an entrywise nonnegative operator $T$ on $\ell^2(U)$ of $d_U$-propagation $\le R$ with $\|P_U T P_U\|>0$. With radial bands $A_m:=\{x\in Y : mR\le d_X(p,x)<(m+1)R\}$ ($L_m:=mR$), let $\mathcal{N}_r(A)$ denote the minimal number of closed $r$-balls in $X$ needed to cover $A\subset X$, and define the globally $1$-Lipschitz inward geodesic projection $\Pi^p_t(x):=[p,x](\min(t,d_X(p,x)))$ ($t\ge 0$, where $[p,x]$ is parametrized at unit speed). Setting $A_{\mathrm{small}}:=\bigcup_{L_m<\Delta/10} A_m$ and partitioning each $A_m$ with $L_m\ge\frac{\Delta}{10}$ (using $u_m:=L_m-0.08\Delta>0$) into
\[
  G_m(Y;p):=\Bigl\{x\in A_m : \mathcal{N}_{\varepsilon R}\bigl(\Pi^p_{u_m}(B_X(x,4R)\cap Y)\bigr)\le M_0(R)\Bigr\},
  \qquad B_m(Y;p):=A_m\setminus G_m(Y;p)
\]
gives $N_{\mathrm{lay}}\le 3C_1 R^{\beta-1}+3$ layers. Let $v\in\ell^2(U)$ be a nonnegative unit top eigenvector of $(P_U T P_U)^*(P_U T P_U)$ and $\pi_U(u):=|v(u)|^2$ the associated Perron probability measure on $U$ (with pushforward $\pi:=\psi_*\pi_U$ on $Y=\psi(U)$). On $A_{\mathrm{small}}$ or any good layer $G_m(Y;p)$ carrying $\pi$-mass $\ge N_{\mathrm{lay}}^{-1}$, the proof of \cite[Proposition~3.1(1) and Lemma~2.3]{Goe26} immediately produces $U'\subset U$ with $\diam_X(\psi(U'))\le\frac{\Delta}{3}$ and $\|P_{U'} T P_{U'}\|\ge\exp(-(C_X+2)R/(\log R)^2)\|P_U T P_U\|$ for all sufficiently large $R$.
\item \textbf{Three-dimensional $\CAT(0)$ manifolds (\cite[Theorem~4.4]{PS26b}):} Every proper $\CAT(0)$ topological $3$-manifold $Q^3$ has $\dimAN(Q^3)\le 3$. Hence $Q^3\in\CODH$ by \cite[Proposition~2.4(2)]{Goe26}, and $Q^3\times\R\in\CODH$ by \cite[Theorem~4.1]{Goe26}.
\end{enumerate}

For any closed convex subset $A$ of a proper $\CAT(0)$ space $X$, $\pi_A:X\to A$ denotes the $1$-Lipschitz nearest-point projection \cite[Proposition~II.2.4]{BH99}. For a nonprincipal ultrafilter $\omega$ on $\mathbb{N}$, basepoints $p_n\in X$, and scaling factors $s_n\to+\infty$, $\Cone_\omega(X,p_n,s_n^{-1})$ denotes the $\CAT(0)$ asymptotic cone. For a wall $W=Q^3\times\R_W$, we write $\pi_W(x)=(q_W(x),z_W(x))\in Q^3\times\R_W$, and denote the two antipodal endpoints of its singular $\R_W$-fibers $\{q\}\times\R_W$ by $w(\pm\infty)\in\partial_\infty W$ (the \emph{poles} of $W$).

We will repeatedly use the following immediate corollary of the Sandwich Lemma \cite[Exercise~II.2.12(2)]{BH99}: whenever a nonempty closed convex subset $C_1$ of a \emph{complete} $\CAT(0)$ space $X$ lies at constant distance $d\ge 0$ from a nonempty closed convex subset $C_2$, the nearest-point projection $\pi_{C_2}|_{C_1}:C_1\to C_2$ (which exists and is unique by completeness \cite[Proposition~II.2.4]{BH99}) is an isometric embedding onto a closed convex subset $C'_2:=\pi_{C_2}(C_1)\subseteq C_2$ at mutual constant distance $d$ from $C_1$, and $\conv(C_1\cup C'_2)$ is isometric to $C_1\times[0,d]$ with transverse segments $[x,\pi_{C_2}(x)]$ meeting $C_2$ orthogonally (trivially $C'_2=C_1\subseteq C_2$ when $d=0$). Indeed, assuming $d>0$, for any distinct $x,y\in C_1$ with $x'=\pi_{C_2}(x)$ and $y'=\pi_{C_2}(y)$, we have $x'\neq y'$ (otherwise $x,y\in C_1$ would both minimize distance from $x'=y'$ to $C_1$, contradicting uniqueness of $\pi_{C_1}(x')$); parametrizing $[x,y]$ and $[x',y']$ proportionally on $[0,1]$, convexity of $s\mapsto d_X([x,y](s),[x',y'](s))$ together with $d_X([x,y](s),C_2)\equiv d$ gives $d_X([x,y](s),[x',y'](s))\equiv d$. Thus $x'$ and $y'$ minimize distance from $x,y$ to $[x',y']$ while $x$ and $y$ minimize distance from $x',y'$ to $[x,y]$, so all four angles of the geodesic quadrilateral $(x,y,y',x')$ are $\ge\frac{\pi}{2}$ by \cite[Proposition~II.2.4(3)]{BH99}. By the Flat Quadrilateral Theorem \cite[Theorem~II.2.11]{BH99}, $(x,y,y',x')$ bounds an isometric Euclidean rectangle, whence $d_X(x',y')=d_X(x,y)$ and $[x',y'](s)=\pi_{C_2}([x,y](s))\in C'_2$; completeness of $C_1$ makes its isometric image $C'_2$ complete and hence closed in $X$, and applying \cite[Exercise~II.2.12(2)]{BH99} to $C_1$ and $C'_2$ yields the isometric product $C_1\times[0,d]$.

We also record the direct real-analytic extension property used throughout: if a real-analytic Hadamard manifold $X$ contains an isometrically embedded $k$-dimensional Euclidean flat region ($k\ge 2$) with nonempty relative interior---in particular, a flat strip $[0,a]\times\R$ ($a>0$), flat half-strip $(-\infty,0]\times[0,a]$, flat quarter-plane $[0,\infty)^2$, or $3$-dimensional slab $F^*\times[0,a]$---then picking a relative interior point $p$ with tangent $k$-plane $V\subset T_p X$, the real-analytic exponential map $\exp_p|_V:V\to X$ pulls back the metric to the flat Euclidean metric and has vanishing second fundamental form on a nonempty open subset of $V$; by the real-analytic identity principle, both identities hold throughout $V$, so the flat region extends to a complete totally geodesic $k$-flat $\exp_p(V)\subset X$. Consequently, if the parallel set $P_X(\ell)\cong Y\times\R_\ell$ \cite[Theorem~II.2.14]{BH99} of a geodesic line $\ell$ in a real-analytic Hadamard manifold $X$ contains a nonempty open subset $U\subset X$, then $P_X(\ell)=X$: indeed, for any $p\in U$ and any $q\in X$ with geodesic $\sigma=[p,q]$, either $\dot\sigma(0)$ is parallel to the fiber direction $V_\ell(p)$ (so $q\in P_X(\ell)$) or $V:=\operatorname{span}(\dot\sigma(0),V_\ell(p))$ maps via $\exp_p|_V$ to a small flat rectangle inside $U\subset Y\times\R_\ell$ (with nonempty relative interior) and hence extends to a complete $2$-flat $\exp_p(V)\subseteq P_X(\ell)$ containing $q$. Similarly, for any flat $F^k\subset X$, if $P_X(F^k)$ contains a nonempty open subset $U\subset X$ then $P_X(F^k)=X$ (applying the preceding line argument to every geodesic line $\ell\subset F^k$ gives $P_X(\ell)=X$, whence $P_X(F^k)=\bigcap_{\ell\subset F^k} P_X(\ell)=X$ splits isometrically as $Y\times F^k$ by applying \cite[Theorem~II.2.14]{BH99} successively to orthogonal coordinate lines of the flat).

\section{Structural Geometry of Rank-$2$ Wall Real-Analytic $5$-Manifolds}\label{sec:structure}

Throughout this section, let $M^5$ and $X=\widetilde{M}^5$ satisfy hypotheses \textup{(H1)--(H2)} of Theorem~\ref{thm:dim5-rank2}. Fix a compact fundamental domain $K_0\subset X$ for $\Gamma=\pi_1(M^5)$. Because $\cW\cup\cF_{\mathrm{iso}}$ consists of finitely many $\Gamma$-orbits of closed cocompact submanifolds ($M/\Stab_\Gamma(M)$ compact), properness of $\Gamma\curvearrowright X$ implies that $\cW\cup\cF_{\mathrm{iso}}$ is \emph{locally finite}: every bounded ball in $X$ meets only finitely many members of $\cW\cup\cF_{\mathrm{iso}}$. In particular, translating an intersection point of any intersecting pair $(W_1,W_2)$ into $K_0$ shows that there are only finitely many $\Gamma$-orbits of intersecting pairs $(W_1,W_2)\in\cW\times\cW$.

\begin{proposition}[Automatic wall orthogonality and absence of triple intersections]\label{prop:wall-ortho-no-triple}
Under hypotheses \textup{(H1)--(H2)} of Theorem~\ref{thm:dim5-rank2}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item For every wall $W=Q^3\times\R_W\in\cW$ and any singular line $\ell=\{q\}\times\R_W\subset W$, its parallel set in $X$ satisfies $P_X(\ell)=W$.
\item Whenever two distinct walls $W_1,W_2\in\cW$ intersect along the $3$-flat $F=W_1\cap W_2$, both singular directions $\R_{W_1}$ and $\R_{W_2}$ lie in $T_p F$ ($p\in F$) and are distinct ($\alpha_F:=\angle(\R_{W_1},\R_{W_2})\in(0,\frac{\pi}{2}]$), the walls meet orthogonally ($W_1\perp W_2$), and $\pi_{W_1}(W_2)=F$. Moreover, $\alpha_{\min}:=\min_{W_1\neq W_2,\,W_1\cap W_2\neq\emptyset}\alpha_{W_1\cap W_2}>0$ (with the convention $\alpha_{\min}:=\frac{\pi}{2}$ when no two distinct walls intersect).
\item No three distinct walls in $\cW$ intersect: $W_1\cap W_2\cap W_3=\emptyset$ for all distinct $W_1,W_2,W_3\in\cW$. Consequently (with the convention $\inf\emptyset:=+\infty$),
\[
  d_{\min}^{\mathrm{disj}}(\cW)\;:=\;\inf_{\substack{W_1,W_2\in\cW\\ W_1\cap W_2=\emptyset}} d_X(W_1,W_2)\;>\;0,
  \qquad
  \epsilon_0\;:=\;\inf_{\substack{W_1,W_2,W_3\in\cW\text{ distinct}\\ W_1\cap W_2\neq\emptyset}} d_X(W_1\cap W_2,W_3)\;>\;0.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} Clearly $W\subseteq P_X(\ell)\cong Y\times\R_W$ \cite[Theorem~II.2.14]{BH99}. If there existed $x\in P_X(\ell)\setminus W$, convexity of $P_X(\ell)$ would place the geodesic cone from $x$ to a small $4$-ball in the hypersurface $W$ inside $P_X(\ell)$, giving $P_X(\ell)$ nonempty interior in $X$; by our real-analytic parallel-set property in Section~\ref{sec:prelim} (cf.\ \cite[\S2]{AS96}, \cite[\S2.3]{Xie04}, \cite[\S2]{Hin05}), this forces $P_X(\ell)=X$ to split an $\R$-factor, contradicting irreducibility of $X$.

\textup{(2)} Fix $p\in F=W_1\cap W_2\cong\E^3$, and let $e_i\in T_p W_i$ be a unit vector spanning $\R_{W_i}$ ($i=1,2$). If $e_1\notin T_p F$, then projecting the $3$-flat $F\subset W_1=Q_1^3\times\R_{W_1}$ onto $Q_1^3$ yields a complete totally geodesic $3$-flat in $Q_1^3$ (since $R_{W_1}=\pr_1^* R_{Q_1^3}$ on the Riemannian product $Q_1^3\times\R_{W_1}$), forcing $Q_1^3\cong\E^3$ and contradicting nonflatness of $Q_1^3$. Thus $e_1\in T_p F$, and symmetrically $e_2\in T_p F$. If $e_1=\pm e_2$, then the parallel set $P_X(p+\R e_1)$ contains both distinct walls $W_1$ and $W_2$, contradicting $P_X(p+\R e_1)=W_1$ from~\textup{(1)}. Thus $\alpha_F=\angle(\R_{W_1},\R_{W_2})\in(0,\frac{\pi}{2}]$, and finiteness of $\Gamma$-orbits of intersecting wall pairs gives $\alpha_{\min}>0$.

Now take any $x\in W_2$. If $x\in F=W_1\cap W_2$, then $\pi_{W_1}(x)=x\in F$ immediately. Assume $d_X(x,W_1)>0$. The singular line $\ell_x=\{q_{W_2}(x)\}\times\R_{W_2}\subset W_2$ is parallel to $p+\R e_2\subset F\subset W_1$, so $t\mapsto d_X(\ell_x(t),W_1)$ is a bounded convex function on $\R$ and therefore constant (equal to $d_X(x,W_1)>0$). By our constant-distance corollary of the Sandwich Lemma in Section~\ref{sec:prelim} (in the complete $\CAT(0)$ space $X$), $\ell_x$ and its isometric projection $\pi_{W_1}(\ell_x)\subset W_1$ bound an isometric Euclidean flat strip $\R\times[0,d_X(x,W_1)]$ whose transverse geodesic segment $[\pi_{W_1}(x),x]$ meets $W_1$ orthogonally at $\pi_{W_1}(x)$ and lies in $P_X(\ell_x)=W_2$ by~\textup{(1)}. Hence $\pi_{W_1}(x)\in W_1\cap W_2=F$ (proving $\pi_{W_1}(W_2)=F$). In particular, for any $p\in F$ and unit vector $v_2\in T_p W_2\cap(T_p F)^\perp$, taking $x=\exp_p(v_2)\in W_2\setminus F$ gives $\pi_{W_1}(x)\in F$, hence $\pi_{W_1}(x)=\pi_F(x)=p$, so $v_2\perp T_p W_1$; thus $W_1\perp W_2$ at every point of $F$.

\textup{(3)} Suppose for contradiction that $p\in W_1\cap W_2\cap W_3$ for three distinct walls $W_1,W_2,W_3\in\cW$, and let $\nu_1,\nu_2,\nu_3\in T_p X$ be unit normals to $W_1,W_2,W_3$ at $p$. By~\textup{(2)}, $W_i\perp W_j$ for all $1\le i<j\le 3$, so $\nu_1,\nu_2,\nu_3$ are pairwise orthogonal and in particular linearly independent. (Notice this immediately rules out co-axial triple intersections where $W_1\cap W_2=W_1\cap W_3$ has a $2$-dimensional normal space.) Consequently, $F^2:=W_1\cap W_2\cap W_3$ is a complete totally geodesic $2$-flat with tangent space $T_p F^2=\{\nu_1,\nu_2,\nu_3\}^\perp$, while the three pairwise $3$-flats $F_{ij}:=W_i\cap W_j$ ($1\le i<j\le 3$) all contain $F^2$ and have tangent spaces $T_p F_{12}=T_p F^2\oplus\R\nu_3$, $T_p F_{13}=T_p F^2\oplus\R\nu_2$, and $T_p F_{23}=T_p F^2\oplus\R\nu_1$. Because each $3$-flat $F_{ij}$ splits isometrically as $F^2\times\R$, all three lie in the closed convex parallel set $P_X(F^2)$, whose convex hull $\conv(F_{12}\cup F_{13}\cup F_{23})$ contains a nonempty open subset of $X$ near $p$ (indeed, inside $W_1$, $F_{12}$ and $F_{13}$ meet transversely along $F^2$ with $T_p F_{12}+T_p F_{13}=T_p W_1$, so $\conv(F_{12}\cup F_{13})\subseteq W_1\cap P_X(F^2)$ contains a nonempty open $4$-ball in $W_1$ near $p$, and taking the geodesic cone from a point of $F_{23}\setminus W_1$ yields a nonempty open subset of $X$). By our real-analytic parallel-set property in Section~\ref{sec:prelim}, this forces $P_X(F^2)=X$, so $X$ splits an $\E^2$-factor, contradicting irreducibility of $X$. Positivity of $d_{\min}^{\mathrm{disj}}(\cW)$ and $\epsilon_0$ follows immediately from local finiteness of $\cW$ and cocompactness of $\Gamma\curvearrowright X$ by translating near-realizers into $K_0$.
\end{proof}

\begin{proposition}[Isolated pairwise-disjoint $2$-flats in every $3$-dimensional wall base]\label{prop:q3-isolated-flats}
Let $W=Q^3\times\R_W\in\cW$ be any wall under hypothesis \textup{(H1)} of Theorem~\ref{thm:dim5-rank2}. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item There exists a closed, orientable, real-analytic nonpositively curved $3$-manifold $N^{3,+}$ with universal cover isometric to $Q^3$.
\item All $2$-flats in $Q^3$ are pairwise disjoint, and no $2$-flat $E\subset Q^3$ bounds an isometric Euclidean half-strip $(-\infty,0]\times[0,d]$ ($d>0$) leaving $E$ perpendicularly.
\item $\pi_1(N^{3,+})$ is (strongly) hyperbolic relative to its maximal virtually-$\Z^2$ flat-stabilizer subgroups (being word-hyperbolic when $Q^3$ contains no $2$-flats), and $Q^3$ has the isolated flats property \cite{HK05}. In particular, every asymptotic cone $(Q^3)_\omega$ is either an $\R$-tree (when $Q^3$ contains no $2$-flats) or tree-graded with respect to its ultralimits of $2$-flats (each isometric to $\R^2$), and in either case, for every complete geodesic line $\beta_\omega\subset(Q^3)_\omega$, the parallel set $P_{(Q^3)_\omega}(\beta_\omega)$ is isometric to either $\R$ or $\R^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} By~\textup{(H1)}, $W/\Stab_\Gamma(W)$ is a closed real-analytic nonpositively curved $4$-manifold whose universal cover is $Q^3\times\R_W$, where $Q^3$ is irreducible and nonflat, so its Euclidean de Rham factor $\R_W$ has dimension~$1$. By Eberlein \cite[Main Theorem]{Ebe83}, the unique maximal abelian normal subgroup $A\trianglelefteq\Stab_\Gamma(W)$ is infinite cyclic ($A\cong\Z$). Because $A$ is normal in $\Stab_\Gamma(W)$, its nonempty closed convex minset $\Min_W(A)$ \cite[Theorem~II.7.1]{BH99} is $\Stab_\Gamma(W)$-invariant, so cocompactness of $\Stab_\Gamma(W)\curvearrowright W$ forces $d_W(\cdot,\Min_W(A))$ to be bounded on $W$; in a geodesically complete Hadamard manifold, extending a geodesic from a nearest point through any exterior point gives unbounded distance from a closed convex set, forcing $\Min_W(A)=W$. By the Flat Torus Theorem \cite[Theorem~II.7.1(4)--(5)]{BH99}, the translation factor of $\Min_W(A)=W$ must be the unique Euclidean de Rham factor $\R_W$, and $\Stab_\Gamma(W)$ has a finite-index subgroup $\Gamma_0=\Lambda\times A$ preserving the splitting $Q^3\times\R_W$ as $(\pr_1(\gamma),\pr_2(\gamma))$ with $A$ acting trivially on $Q^3$ and cocompactly by translations on $\R_W$. Then $\pr_1(\Lambda)\le\Isom(Q^3)$ acts \emph{cocompactly} on $Q^3$ (projecting a compact fundamental set of $\Gamma_0$), \emph{properly} on $Q^3$ (adjusting elements by $A$ into a compact fundamental interval $I\subset\R_W$), and \emph{freely} on $Q^3$ (if $\pr_1(\lambda)(q)=q$ for some $\lambda\in\Lambda$, properness forces $\pr_1(\lambda^k)=\mathrm{id}_{Q^3}$ for some $k\ge 1$; then $\lambda^k\in\ker(\pr_1|_{\Gamma_0})$, which contains $A$ with finite index $m$, so $\lambda^{km}\in A\cap\Lambda=\{1\}$, forcing $\lambda=1$ as $\Gamma_0\le\pi_1(M^5)$ is torsion-free). Thus $N^3:=Q^3/\pr_1(\Lambda)$ is a closed real-analytic nonpositively curved $3$-manifold with universal cover isometric to $Q^3$, and its orientation double cover $N^{3,+}$ (if $N^3$ is non-orientable) is a closed, orientable, real-analytic nonpositively curved $3$-manifold with the same universal cover $Q^3$.

\textup{(2)} Suppose two distinct $2$-flats $E_1,E_2\subset Q^3$ intersect at a point $p$. Since $\dim Q^3=3$, $\dim(T_p E_1\cap T_p E_2)\ge 2+2-3=1$, so $E_1\cap E_2$ contains a complete geodesic line $\ell$ through $p$. The closed convex parallel set $P_{Q^3}(\ell)$ contains both $E_1$ and $E_2$ (hence properly contains the hypersurface $E_1$, so its convex hull contains a nonempty open subset of $Q^3$), whence our real-analytic parallel-set property in Section~\ref{sec:prelim} forces $P_{Q^3}(\ell)=Q^3$ and an isometric splitting $Q^3\cong Q^2\times\R$, contradicting irreducibility of $Q^3$. Thus all $2$-flats in $Q^3$ are pairwise disjoint. If a $2$-flat $E\subset Q^3$ bounded a perpendicular flat half-strip $(-\infty,0]\times[0,d]$ ($d>0$) along a ray $\eta_-\subset E$, then our real-analytic flat-extension property in Section~\ref{sec:prelim} would extend this flat half-strip to a complete totally geodesic $2$-flat $E'\perp E$ intersecting $E$ along the line extending $\eta_-$, contradicting pairwise disjointness.

\textup{(3)} By~\textup{(1)}, $\pi_1(N^{3,+})$ acts geometrically on $Q^3$. Because $Q^3$ is $3$-dimensional and nonflat, every flat in $Q^3$ is a $2$-flat and hence maximal. For any $2$-flat $E\subset Q^3$ and any geodesic line $\gamma\subset E$, the parallel set $P_{Q^3}(\gamma)$ is closed and convex and contains the hypersurface $E$; if $P_{Q^3}(\gamma)\neq E$, then convexity gives $P_{Q^3}(\gamma)$ nonempty interior in $Q^3$, so our real-analytic parallel-set property in Section~\ref{sec:prelim} forces $P_{Q^3}(\gamma)=Q^3$ to split an $\R$-factor, contradicting irreducibility of $Q^3$. Hence $P_{Q^3}(\gamma)=E$. Thus $Q^3$ has thin parallel sets. By Hruska and Kleiner \cite[Theorem~1.2.3 and Proposition~5.1.5]{HK05}, $Q^3$ has the isolated flats property with respect to the family $\cF$ of all $2$-flats in $Q^3$ (indeed, the inductive construction in the proof of \cite[Proposition~5.1.5, Lemma~5.1.6, and Propositions~5.1.7--5.1.8]{HK05} begins at the maximal flat dimension $m=2$ with $\cF_2=\operatorname{Flat}_2(Q^3)$ and terminates there, since any two $2$-flats at finite Hausdorff distance in $Q^3$ share parallel lines and hence coincide by $P_{Q^3}(\gamma)=E$; moreover, $\cF$ lies in finitely many $\pi_1(N^{3,+})$-orbits and each $E\in\cF$ is $\pi_1(N^{3,+})$-periodic by \cite[Corollary~5.1.2]{HK05}). If $\cF=\emptyset$, then $Q^3$ is Gromov hyperbolic by the Flat Plane Theorem \cite[Theorem~III.H.1.5]{BH99}, so $\pi_1(N^{3,+})$ is word-hyperbolic and every asymptotic cone $(Q^3)_\omega$ is an $\R$-tree (giving $P_{(Q^3)_\omega}(\beta_\omega)=\beta_\omega\cong\R$). If $\cF\neq\emptyset$, then by \cite[Theorem~3.3.6, Theorem~1.2.1, and Corollary~3.1.3]{HK05}, every asymptotic cone $(Q^3)_\omega$ is tree-graded with respect to the family $\cF_\omega$ of ultralimits of $2$-flats (each isometric to $\R^2$), and $\pi_1(N^{3,+})$ is (strongly) hyperbolic relative to its maximal virtually-$\Z^2$ flat-stabilizer subgroups. (In particular, no Seifert-fibered JSJ piece over a hyperbolic $2$-orbifold can occur in $N^{3,+}$: its fundamental group contains a finite-index subgroup containing $F_2\times\Z=\langle a,b\rangle\times\langle z\rangle$; by the Flat Torus Theorem \cite[Theorem~II.7.1]{BH99}, the subgroups $\langle a,z\rangle\cong\Z^2$ and $\langle b,z\rangle\cong\Z^2$ preserve $2$-flats $E_1,E_2\subset Q^3$ containing parallel axes of $z$, so the parallel-set identity $P_{Q^3}(\ell)=E_1$ along an axis $\ell\subset E_1$ of $z$ forces $E_1=E_2$, making $F_2\times\Z$ act freely and properly by isometries on the single $2$-flat $E_1\cong\E^2$, contradicting that $\Isom(\E^2)$ is solvable (and every discrete subgroup of $\Isom(\E^2)$ is virtually abelian by Bieberbach's theorem).) Moreover, in $(Q^3)_\omega$, any isometric Euclidean strip $[0,a]\times\R$ ($a>0$) is covered by embedded rectangular loops, each lying in a single flat $P\in\cF_\omega$ by \cite[Lemma~3.3.5]{HK05} (see also \cite[Lemma~2.15]{DS05}); since distinct flats in $\cF_\omega$ meet in at most one point \cite[Lemma~3.3.1]{HK05}, every line parallel to $\beta_\omega$ at positive distance lies in the same unique flat $P\cong\R^2$, giving $P_{(Q^3)_\omega}(\beta_\omega)\cong\R$ or $\R^2$.
\end{proof}

\section{Proof of Theorem~\ref{thm:dim5-rank2}\textup{(d)} via Five-Dimensional Localization}\label{sec:proof-thm1}

In this section we prove Theorem~\ref{thm:dim5-rank2}\textup{(d)} by adapting the radial-band localization and $6$-step Gate Lemma architecture of \cite[Section~6 and Appendix~C]{Goe26} from dimension~$4$ to dimension~$5$. Explicitly, the overall contradiction layout, scale choices, constants, and case organization of Lemmas~\ref{lem:5man-basic}--\ref{lem:5man-loc} and Proposition~\ref{prop:5man-gate} follow \cite[Proposition~6.3 and Lemmas~C.1--C.2]{Goe26}; the genuinely new five-dimensional ingredients are the automatic wall structure and isolated-flat $3$-dimensional wall bases of Propositions~\ref{prop:wall-ortho-no-triple} and~\ref{prop:q3-isolated-flats}, the singular-fiber identification in Step~1 of Lemma~\ref{lem:5man-loc}, the $Q^3$-projected uniform exit-slope argument in Step~2, the upgrade of asymptotic-cone packing contradictions from $\R^2$ to $\R^3$ along crossing $3$-flats $W_1\cap W_2\cong\E^3$ in Steps~2--3, and wall compression via \cite[Theorem~4.4]{PS26b} ($\dimAN(Q^3)\le 3$). We treat the wall-free, disjoint-wall, and intersecting-wall cases within a single unified localization framework. If $\cW\neq\emptyset$ and no two distinct walls intersect, we set $\alpha_{\min}:=\frac{\pi}{2}$ and $\epsilon_0:=+\infty$ (with $d_{\min}^{\mathrm{disj}}(\cW)>0$ by local finiteness of $\cW$); if $\cW$ has intersecting pairs, Proposition~\ref{prop:wall-ortho-no-triple} supplies $\alpha_{\min}>0$, $d_{\min}^{\mathrm{disj}}(\cW)>0$ (taking $+\infty$ if every two walls intersect), and $\epsilon_0>0$. Whenever $\cW\neq\emptyset$, set
\[
  \delta\;:=\;\frac{1}{8}\min\bigl(\epsilon_0,\,d_{\min}^{\mathrm{disj}}(\cW),\,1\bigr)\;>\;0.
\]
For each $W=Q^3\times\R_W\in\cW$, let $\cF(W):=\{W\cap W' : W'\in\cW\setminus\{W\},\;W'\cap W\neq\emptyset\}$ denote its family of crossing $3$-flats (empty if walls are disjoint, and pairwise separated by $\ge\epsilon_0\ge 8\delta$ in general). Note that every $F\in\cF(W)$ splits inside $W=Q^3\times\R_W$ as $F=E_F\times\R_W$ for a $2$-flat $E_F\subset Q^3$ (by Proposition~\ref{prop:wall-ortho-no-triple}\textup{(2)}). (When $\cW=\emptyset$, Lemma~\ref{lem:5man-basic}\textup{(3)} and Step~0 of Lemma~\ref{lem:5man-loc} below immediately imply that no bad geodesic bundle exists, so $B_m(Y;p)=\emptyset$ for all large $R$ and $X\in\CMH\subseteq\CODH$ directly from \cite[Proposition~3.1(1) and Lemma~2.3]{Goe26}.)

\begin{lemma}[Geometric obstructions, parallel-line collapse, strong contraction of $\cF_{\mathrm{iso}}$, and multiplicity-$1$ uniqueness]\label{lem:5man-basic}
In the setting above:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \textbf{No perpendicular flat half-planes along singular directions.} Let $W=Q^3\times\R_W\in\cW$ and let $\eta\subset W$ be a complete geodesic line whose absolute $\R_W$-slope in $W$ is $\ge\cos(\frac{\alpha_{\min}}{3})$. Then $\eta$ bounds no Euclidean flat half-plane $\R\times[0,\infty)$ leaving $W$ perpendicularly. In particular, there is no complete geodesic line $\gamma\subset X\setminus W$ staying at constant positive distance $d>0$ from $W$ with $\frac{d}{dt}b_{\xi^+}(\gamma(t))\equiv -1$ for a pole $\xi^+$ of $W$.
\item \textbf{Asymptotic singular-wall collapse.} Let $\gamma_n:[-A_n,A_n]\to X$ be unit-speed geodesic segments and $W_n\in\cW$ walls with poles $\xi_n^+\in\partial_\infty W_n$ such that $d_X(\gamma_n(t),W_n)\le S_n$ for all $t\in[-A_n,A_n]$ (with $S_n/A_n\to 0$) and $\sup_{t\in[-A_n,A_n]}\bigl|\frac{d^+}{dt}b_{\xi_n^+}(\gamma_n(t))+1\bigr|\to 0$. Then $d_X(\gamma_n(0),W_n)\to 0$.
\item \textbf{Uniform strong contraction of $\cF_{\mathrm{iso}}$.} There exists $D_1=D_1(M^5)>0$ such that for every $F\in\cF_{\mathrm{iso}}$ and every geodesic segment $[p,q]$ disjoint from $N_{D_1}(F)$, we have $d_X(\pi_F(p),\pi_F(q))\le D_1$. Consequently, every $F\in\cF_{\mathrm{iso}}$ is $D_{\mathrm{iso}}$-strongly contracting with $D_{\mathrm{iso}}:=4D_1$.
\item \textbf{Multiplicity-$1$ uniqueness of singularly aligned walls.} For every $M\ge 1$, there exist $\epsilon_*=\epsilon_*(M^5,M)>0$, $L_0=L_0(M^5,M)<\infty$, and $R_0\ge 16$ such that for all $R\ge R_0$ and every geodesic segment $\gamma:[0,h]\to X$ with $h\ge L_0 R$, at most one wall $W\in\cW$ satisfies
\[
  d_X(\gamma(0),W)\;\le\; MR,\qquad d_X(\gamma(h),W)\;\le\; MR,\qquad \bigl|z_W(\gamma(h))-z_W(\gamma(0))\bigr|\;\ge\;(1-\epsilon_*)h.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} Suppose $\eta\subset W$ bounds an isometric Euclidean flat half-plane $\R\times[0,\infty)$ leaving $W$ perpendicularly. By our real-analytic flat-extension property in Section~\ref{sec:prelim}, this flat half-plane extends to a complete totally geodesic $2$-flat $F\subset X$ containing $\eta$ and perpendicular to $W$. Let $M_{\max}\in\cF_{\mathrm{iso}}\cup\cW$ be a maximal higher-rank submanifold containing $F$. Since $F\cap W\supset\eta$ and $F\perp W$, we have $M_{\max}\neq W$ and $M_{\max}\notin\cF_{\mathrm{iso}}$ (by~\textup{(H1)}). Hence $M_{\max}=W'=Q'^3\times\R_{W'}\in\cW$ meets $W$ orthogonally along the $3$-flat $F_0:=W\cap W'=E'\times\R_{W'}$ ($E'\subset Q'^3$ a $2$-flat), with $\eta\subset F\cap W\subset F_0$. Since $\angle(\R_W,\R_{W'})=\alpha_{F_0}\ge\alpha_{\min}$, $\eta$ makes angle $\ge\frac{2}{3}\alpha_{\min}>0$ with $\R_{W'}$, so $\eta$ projects to a complete geodesic line $\bar{\eta}\subset E'\subset Q'^3$. By Proposition~\ref{prop:q3-isolated-flats}\textup{(2)}, no $2$-flat or perpendicular flat half-strip in $Q'^3$ leaves $E'$, so $P_{Q'^3}(\bar{\eta})=E'$ and hence $P_{W'}(\eta)=P_{Q'^3}(\bar{\eta})\times\R_{W'}=E'\times\R_{W'}=F_0\subseteq W$. This forces $F\subseteq P_{W'}(\eta)\subseteq W$, contradicting $F\perp W$. The final claim follows from our constant-distance Sandwich Lemma and real-analytic flat-extension corollaries in Section~\ref{sec:prelim}.

\textup{(2)} Suppose along a subsequence that $D_n:=d_X(\gamma_n(0),W_n)\ge\eta_0>0$.
\begin{itemize}[leftmargin=*]
\item \emph{Bounded $D_n\in[\eta_0,M_0]$:} Putting $L_n:=(A_n/S_n)^{1/2}\to\infty$ (note $L_n\le A_n$ for large $n$ since $S_n\ge D_n\ge\eta_0$ forces $A_n S_n\to\infty$), convexity of $d_X(\gamma_n(\cdot),W_n)$ on $[-A_n,A_n]$ gives $|d_X(\gamma_n(t),W_n)-D_n|\to 0$ uniformly on $[-L_n,L_n]$. Translating $\gamma_n(0)$ into $K_0$ and stabilizing $\overline{W}$ and its pole $\bar{\xi}^+$ by local finiteness of $\cW$ yields a complete geodesic line at constant positive distance $\lim D_n\ge\eta_0$ from $\overline{W}$ with $\frac{d}{dt}b_{\bar{\xi}^+}\equiv -1$, contradicting~\textup{(1)}.
\item \emph{Unbounded $D_n\to+\infty$ ($D_n\le S_n\ll A_n$):} Set $p_n:=\gamma_n(0)$, $w_n:=\pi_{W_n}(p_n)$, and let $u_n:\R\to W_n$ be the singular $\R_{W_n}$-fiber through $w_n=u_n(0)$ oriented toward $\xi_n^+$. In $\Cone_\omega(X,w_n,D_n^{-1})$, the limit line $\gamma_\omega$ stays at constant distance~$1$ from $(W_n)_\omega$, spanning an isometric Euclidean strip $\R\times[0,1]$ with $q_\omega:=\pi_{(W_n)_\omega}(\gamma_\omega)$, and the rescaled Busemann limit forces $q_\omega\equiv u_\omega$. Hence $d_X(p_n,u_n(\pm D_n))=\sqrt{2}\,D_n(1+o(1))$, giving $\tilde{\angle}_{w_n}(p_n,u_n(\pm D_n))\to\frac{\pi}{2}$. By convexity of $W_n$ and $\CAT(0)$ angle monotonicity \cite[Proposition~II.1.7(4)]{BH99}, translating $w_n$ into $K_0$ and stabilizing $\overline{W}$ yields a perpendicular ray and singular fiber $u_\infty\subset\overline{W}$ with comparison angles identically $\frac{\pi}{2}$; the Flat Triangle Lemma \cite[Proposition~II.2.9]{BH99} spans a perpendicular flat half-plane $[0,\infty)\times\R$ leaving $\overline{W}$ along $u_\infty$, contradicting~\textup{(1)}.
\end{itemize}

\textup{(3)} This follows by the Tits-boundary argument of \cite[Proposition~3.3 and Lemma~3.5]{Hin05} (reproduced in \cite[Lemma~C.1(3)]{Goe26}), which uses only that $\cF_{\mathrm{iso}}$ has finitely many $\Gamma$-orbits of closed cocompact flats and that $\partial_\infty F$ is a connected component of $\partial_T X$ for every $F\in\cF_{\mathrm{iso}}$ (given directly by~\textup{(H1)}).

\textup{(4)} Suppose along $R_n\to\infty$, $h_n/R_n\to\infty$, and $\epsilon_n\to 0$, two distinct walls $W_{1,n}\neq W_{2,n}\in\cW$ satisfy the bounds for $\gamma_n:[0,h_n]\to X$ with poles $\xi_{i,n}^+$ chosen so $z_{W_{i,n}}(\gamma_n(h_n))-z_{W_{i,n}}(\gamma_n(0))\ge(1-\epsilon_n)h_n$. As in \cite[Lemma~C.1(4)]{Goe26}, convexity and $1$-Lipschitzness of $\phi_i(t):=b_{\xi_{i,n}^+}(\gamma_n(t))$ yield $\phi'_{i,+}(t)\to -1$ uniformly on $[0,\frac{1}{2}h_n]$ ($i=1,2$). Applying~\textup{(2)} at $t_0:=\frac{1}{4}h_n$ and $t_0\pm L$ (for every fixed $L>0$), translating $\gamma_n(t_0)$ into $K_0$, and stabilizing $\overline{W}_1\neq\overline{W}_2$ and $\bar{\xi}_1^+,\bar{\xi}_2^+$ by local finiteness yields a complete line $\bar{\gamma}\subset\overline{W}_1\cap\overline{W}_2$ with $\bar{\xi}_1^+=\bar{\gamma}(+\infty)=\bar{\xi}_2^+$, contradicting $\alpha_{\min}>0$ from Proposition~\ref{prop:wall-ortho-no-triple}\textup{(2)}.
\end{proof}

\begin{lemma}[Two-sided wall and singular-direction localization in dimension~$5$]\label{lem:5man-loc}
Let $\sigma_{0,n},\dots,\sigma_{N_n,n}:[-T_n^-,T_n^+]\to X$ be unit-speed geodesic segments with $s_n\to\infty$, $N_n\to\infty$, and $T_n^\pm/s_n\to\infty$, such that for all $t\in[-T_n^-,T_n^+]$ and all $i\neq j$,
\[
  d_X\bigl(\sigma_{i,n}(t),\sigma_{0,n}(t)\bigr)\;\le\;2s_n,
  \qquad
  d_X\bigl(\sigma_{i,n}(t),\sigma_{j,n}(t)\bigr)\;\ge\;\frac{s_n}{4},
\]
and there exists a $1$-Lipschitz function $b_n:X\to\R$ with $b_n(\sigma_{i,n}(t))=t$ for all $i,t$. Then along any subsequence there exists a wall $W_n\in\cW$ with a pole $\xi_n^+\in\partial_\infty W_n$ such that
\[
  d_X\bigl(\sigma_{0,n}(0),\,W_n\bigr)\;\longrightarrow\;0
  \qquad\text{and}\qquad
  \frac{d}{dt}b_{\xi_n^+}\bigl(\sigma_{0,n}(t)\bigr)\Big|_{t=0}\;\longrightarrow\;-1.
\]
\end{lemma}

\begin{proof}
Suppose for contradiction that the conclusion fails along a subsequence (still indexed by $n$), meaning that
\[
  e_n\;:=\;\inf_{W\in\cW,\;\xi^+\in\partial_\infty W\text{ pole}}\left(d_X\bigl(\sigma_{0,n}(0),W\bigr)+\left|1+\frac{d}{dt}b_{\xi^+}\bigl(\sigma_{0,n}(t)\bigr)\Big|_{t=0}\right|\right)\;\ge\;e\;>\;0
\]
for a fixed constant $e>0$ and all $n$ along this subsequence (any further subsequence extraction preserves $e_n\ge e>0$; in particular, when $\cW=\emptyset$ this holds vacuously with $e_n=+\infty$, and Step~0 alone reaches a contradiction). In $X_\omega=\Cone_\omega(X,\sigma_{0,n}(0),s_n^{-1})$, the segments $\sigma_{i,n}$ converge to parallel geodesic lines $\gamma_i(\tau)=(\tau,y_i^\omega)\in P(\gamma_0)\cong\R\times Y_\omega$ with $\{y_i^\omega\}_{i\ge 0}$ an infinite $\frac{1}{4}$-separated subset of $\overline{B}_{Y_\omega}(y_0^\omega,2)$. For $i,j\in\{0,\dots,N_n\}$, $u\in[0,1]$, and $t\in[-T_n^-,T_n^+]$, let $\Sigma_{i,j,n}(u,t)$ denote the proportional-speed geodesic interpolation from $\sigma_{i,n}(t)$ ($u=0$) to $\sigma_{j,n}(t)$ ($u=1$).

\emph{Step 0 (Uniform wall-adherence and exclusion of $\cF_{\mathrm{iso}}$).} We claim that
\[
  \tilde{\epsilon}_n\;:=\;\sup_{i,j\in\{0,\dots,N_n\}}\;\sup_{u\in[0,1]}\;\sup_{t\in[-\frac{1}{2}T_n^-,\frac{1}{2}T_n^+]}\; d_X\!\left(\Sigma_{i,j,n}(u,t),\,\bigcup_{W\in\cW} W\right)\;\longrightarrow\;0.
\]
Suppose to the contrary that $d_X(x_n,\bigcup_{W\in\cW} W)\ge\eta_0>0$ for $x_n=\Sigma_{i_n,j_n,n}(u_n,t_n)$ along a subsequence. By the exact Case~0a/0b $\CAT(0)$ angle-monotonicity and real-analytic flat-half-plane extension argument of \cite[Lemma~C.2, Step~0]{Goe26} (which uses only $\CAT(0)$ comparison geometry and real-analyticity of $X$), translating $x_n$ (or $A_n:=\sigma_{i_n,n}(t_n)$) into $K_0$ produces a complete totally geodesic $2$-flat $F_\infty$ through $x_\infty=\lim g_n(x_n)$ lying in a maximal higher-rank submanifold $M_\infty\in\cF_{\mathrm{iso}}$ (since $d_X(x_n,\bigcup\cW)\ge\eta_0$). Putting $M_n:=g_n^{-1}M_\infty\in\cF_{\mathrm{iso}}$ and repeating the two exit subcases of \cite[Lemma~C.2, Step~0]{Goe26} using Lemma~\ref{lem:5man-basic}\textup{(3)} ($D_{\mathrm{iso}}$-strong contraction of $\cF_{\mathrm{iso}}$, ruling out $\gamma_{i_n}\subset(M_n)_\omega$ since $(M_n)_\omega\cong\R^2,\R^3,$ or $\R^4$ is locally compact!) yields a limit flat $M^*\in\cF_{\mathrm{iso}}$ and a complete $2$-flat $F^*\subset X$ containing a point $q_\infty$ with $d_X(q_\infty,M^*)=2D_1>0$ and a ray in $N_{2D_1}(M^*)$, so $\partial_\infty F^*\cap\partial_\infty M^*\neq\emptyset$. Because $\partial_\infty M^*$ is a connected component of $\partial_T X$ by~\textup{(H1)}, we obtain $\partial_\infty F^*\subseteq\partial_\infty M^*$. Hence $d_X(\cdot,M^*)$ is bounded and convex on $F^*$, therefore constant ($=2D_1>0$). By the Sandwich Lemma \cite[Exercise~II.2.12(2)]{BH99} and real-analyticity of $X$, $F^*\times[0,2D_1]$ extends to a complete totally geodesic $3$-flat $E^3\supset F^*$ meeting $M^*$ at $y_0:=\pi_{M^*}(q_\infty)$ with $\partial_\infty E^3\cap\partial_\infty M^*\neq\emptyset$, forcing $\partial_\infty E^3\subseteq\partial_\infty M^*$. Since $M^*$ is closed and convex and contains $y_0$, every geodesic ray from $y_0$ in $E^3$ (having ideal endpoint in $\partial_\infty M^*$) lies inside $M^*$, forcing $F^*\subset E^3\subseteq M^*$ and contradicting $d_X(q_\infty,M^*)=2D_1>0$. Thus $\tilde{\epsilon}_n\to 0$.

\emph{Step 1 (Single-wall bounded-distance case).} Suppose there exist walls $W'_n\in\cW$, $C\ge 1$, and $A_n\le\frac{1}{2}\min(T_n^-,T_n^+)$ with $A_n/s_n\to\infty$ and $\sup_{|t|\le A_n} d_X(\sigma_{0,n}(t),W'_n)\le Cs_n$. As in \cite[Lemma~C.2, Step~1]{Goe26}, convexity and $1$-Lipschitzness of $b_{\xi'_n{}^\pm}$ yield a limiting angle $\theta\in[0,\pi]$ such that $\frac{d^+}{dt}b_{\xi'_n{}^\pm}(\sigma_{i,n}(t))\to\mp\cos\theta$ uniformly over all $i\in\{0,\dots,N_n\}$ and all $t\in[-\frac{1}{4}A_n,\frac{1}{4}A_n]$.
\begin{itemize}[leftmargin=*]
\item \emph{If $|\cos\theta|=1$:} Taking $W^*_n:=W'_n$ and $\tilde{B}_n:=\frac{1}{4}A_n$ gives uniform singular alignment on $[-\tilde{B}_n,\tilde{B}_n]$, and Lemma~\ref{lem:5man-basic}\textup{(2)} gives $d_X(\sigma_{0,n}(0),W^*_n)\to 0$.
\item \emph{If $|\cos\theta|<1$ ($\sin\theta>0$):} Inside $(W'_n)_\omega=(Q'_n)_\omega\times\R_{W'_n}$, any line of $\R_{W'_n}$-slope $\cos\theta$ projects to a line moving at speed $\sin\theta>0$ in $(Q'_n)_\omega$. By Proposition~\ref{prop:q3-isolated-flats}\textup{(3)}, its parallel set in $(Q'_n)_\omega$ is at most $\R^2$, so its parallel set in $(W'_n)_\omega$ is at most $\R^2\times\R=\R^3$ (locally compact!). Since $\{y_i^\omega\}$ is an infinite $\frac{1}{4}$-separated subset of $\overline{B}_{Y_\omega}(y_0^\omega,2)$, some parallel line $\gamma_{i_0}$ stays at constant positive distance $\rho_0>0$ from $(W'_n)_\omega$; passing to a subsequence we have ordinary convergence $d_X(\sigma_{i_0,n}(0),W'_n)/s_n\to\rho_0>0$ (and hence $d_X(\sigma_{i_0,n}(t),W'_n)/s_n\to\rho_0$ uniformly on $[-B_n,B_n]$ by convexity, where $B_n:=\sqrt{A_n s_n}\ll A_n$). Setting $w_n(t):=\pi_{W'_n}(\sigma_{i_0,n}(t))$, for any $t_n\in[-B_n,B_n]$ the exact $D_n^{-1}$-rescaled asymptotic-cone argument of \cite[Lemma~C.2, Step~1]{Goe26} translates $w_n(t_n)$ into $K_0$, stabilizes $W'^\dagger$, and produces an isometric flat quarter-plane leaving $W'^\dagger$ perpendicularly along a ray $\eta^\dagger_+\subset W'^\dagger$ of $\R_{W'^\dagger}$-slope $\cos\theta$. By our real-analytic flat-extension property in Section~\ref{sec:prelim}, this extends to a complete $2$-flat $F^\dagger\perp W'^\dagger$ containing the line extension $\eta^\dagger\supset\eta^\dagger_+$ and lying in a crossing wall $W''^\dagger\perp W'^\dagger$ along $F_0^\dagger:=W'^\dagger\cap W''^\dagger\cong\E^3$. Then the closed convex parallel set $P_{W''^\dagger}(\eta^\dagger)$ contains both the hypersurface $3$-flat $F_0^\dagger\subset W''^\dagger$ and the transverse $2$-flat $F^\dagger\subset W''^\dagger$ (which meets $F_0^\dagger$ orthogonally along $\eta^\dagger$), so $P_{W''^\dagger}(\eta^\dagger)$ contains a nonempty open subset of $W''^\dagger$, forcing $P_{W''^\dagger}(\eta^\dagger)=W''^\dagger$ by Section~\ref{sec:prelim}. Because $Q''^\dagger$ is irreducible (no Euclidean $\R$-factor), the only geodesic lines in $W''^\dagger=Q''^\dagger\times\R_{W''^\dagger}$ whose parallel set is all of $W''^\dagger$ are the singular fibers $\{q''\}\times\R_{W''^\dagger}$; thus $\eta^\dagger$ is a singular $\R_{W''^\dagger}$-fiber of $W''^\dagger$! By $\epsilon_0$-separation of $\cF(W'_n)$ (Proposition~\ref{prop:wall-ortho-no-triple}\textup{(3)}) and continuity of $t\mapsto w_n(t)$ on $[-B_n,B_n]$, $w_n([-B_n,B_n])$ is locked within $\delta_n\to 0$ of a single crossing $3$-flat $F''_n=W'_n\cap W''_n\in\cF(W'_n)$. Promoting the compact-scale tangent convergence to a growing-scale Euclidean chord displacement bound on the Euclidean $3$-flat $F''_n\cong\E^3$ (comparing fixed-length chords along $w_n$ against the unit-speed limit tangent direction in $\R_{W''^\dagger}$) verbatim as in \cite[Lemma~C.2, Step~1]{Goe26} yields $W^*_n:=W''_n$ (with poles $\xi_n^\pm$) and $\tilde{B}_n:=\frac{1}{4}B_n\gg s_n$ satisfying $\sup_{|t|\le\tilde{B}_n} d_X(\sigma_{0,n}(t),W^*_n)\le(C+5)s_n$ and uniform singular Busemann derivative convergence $\frac{d^+}{dt}b_{\xi_n^\pm}(\sigma_{i,n}(t))\to\mp 1$ on $[-\tilde{B}_n,\tilde{B}_n]$ for all $i\in\{0,\dots,N_n\}$ (and hence Lemma~\ref{lem:5man-loc} at $t=0$ by Lemma~\ref{lem:5man-basic}\textup{(2)}).
\end{itemize}

\emph{Step 2 (Exclusion of one-sided bounded distance).} Continuing under our contradiction hypothesis $e_n\ge e>0$, we claim $d_{X_\omega}(\gamma_0(\tau),(W_n)_\omega)$ is unbounded on both $[0,+\infty)$ and $(-\infty,0]$ for every sequence $W_n\in\cW$. Suppose instead that $d_{X_\omega}(\gamma_0(\tau),(W_n)_\omega)\le C$ for all $\tau\le 0$. By diagonal extraction as in \cite[Lemma~C.2, Step~2]{Goe26}, there exist $A_n\le\frac{1}{2}T_n^-$ with $A_n/s_n\to\infty$ such that $\sup_{t\in[-A_n,0]} d_X(\sigma_{0,n}(t),W_n)\le (C+1)s_n$ along a subsequence. Applying Step~1 on $[-A_n,0]$ centered at $t_-:=-\frac{1}{2}A_n$ yields a wall $W^*_n\in\cW$ with poles $\xi_n^\pm$ and a growing subwindow $[t_--\tilde{B}_n,t_-+\tilde{B}_n]$ ($\tilde{B}_n/s_n\to\infty$) on which $\frac{d^+}{dt}b_{\xi_n^-}(\sigma_{i,n}(t))\to +1$ uniformly for all $i$ (hence also on $[t_-,\frac{1}{2}T_n^+]$ by convexity and $1$-Lipschitzness of $b_{\xi_n^-}$); applying Lemma~\ref{lem:5man-basic}\textup{(2)} at $t_-$ and at $t'_+:=t_-+\frac{1}{4}\tilde{B}_n$ collapses $\max_i d_X(\sigma_{i,n}(t_-),W^*_n)\to 0$ and $\max_i d_X(\sigma_{i,n}(t'_+),W^*_n)\to 0$ simultaneously, ensuring that every exit time $r_i^+:=\sup\{t\in[t_-,\frac{1}{2}T_n^+] : d_X(\sigma_{i,n}(t),W^*_n)\le\delta\}$ satisfies $r_i^+-t_-\ge\frac{1}{4}\tilde{B}_n\to\infty$. Furthermore, $r_0^+\le C's_n$ along a subsequence (else Step~1 violates $e_n\ge e>0$). Notice that if no two distinct walls intersect, then $\sigma_{0,n}(r_0^+)$ lies at distance $\delta<d_{\min}^{\mathrm{disj}}(\cW)$ from $W^*_n$ and within $\tilde\epsilon_n\to 0$ of some wall $W^{**}_n\neq W^*_n$ by Step~0, an immediate contradiction; we may therefore assume walls intersect.

We verify a uniform positive exit slope $c_*=c_*(M^5,\delta)>0$. For any sequence of indices $i_n$ with $r_{i_n}^+\le\frac{3}{8}T_n^+$, Step~0 and $\epsilon_0\ge 8\delta$-separation lock $\sigma_{i_n,n}([r_{i_n}^+-\frac{\delta}{2},r_{i_n}^++\frac{\delta}{2}])$ within $\tilde{\epsilon}_n\to 0$ of a single crossing wall $W^{**}_{i_n,n}\perp W^*_n$. Translating $\sigma_{i_n,n}(r_{i_n}^+)$ into $K_0$ and stabilizing $(W^*_\infty,W^{**}_\infty,\xi_\infty^-)$ yields a complete limit line $\gamma^+_\infty\subset W^{**}_\infty=Q^{**3}_\infty\times\R_{W^{**}_\infty}$ with $\gamma^+_\infty(-\infty)=\xi_\infty^-$ (a pole of $W^*_\infty$). Writing $W^*_\infty\cap W^{**}_\infty=E\times\R_{W^{**}_\infty}$ for a crossing $2$-flat $E\subset Q^{**3}_\infty$, since $\angle(\xi_\infty^-,\R_{W^{**}_\infty})=\alpha_F\ge\alpha_{\min}>0$, we have $\gamma^+_\infty(t)=(\alpha(t\sin\alpha_F),t\cos\alpha_F+z_0)$, where $\alpha\subset Q^{**3}_\infty$ is a unit-speed geodesic with $d_{Q^{**3}_\infty}(\alpha(s),E)\le\delta$ for all $s\le 0$ and $d_{Q^{**3}_\infty}(\alpha(0),E)=\delta$, and $d_X(\gamma^+_\infty(t),W^*_\infty)=d_{Q^{**3}_\infty}(\alpha(t\sin\alpha_F),E)$. Because there are finitely many $\Gamma$-orbits of intersecting pairs $(W^*,W^{**})$ and $E/\Stab(E)$ is compact, we claim $m_\delta:=\inf\frac{d^+}{ds}d_{Q^{**3}}(\alpha(s),E)|_{s=0}>0$ over all such limiting geodesics. Otherwise, translating $\pi_E(\alpha_k(0))$ into a compact fundamental domain of $E$ produces a geodesic line $\alpha_\infty\subset Q^{**3}$ with $d_{Q^{**3}}(\alpha_\infty(s),E)\le\delta$ for $s\le 0$, $d_{Q^{**3}}(\alpha_\infty(0),E)=\delta$, and derivative~$0$ at $s=0$; by convexity, $d_{Q^{**3}}(\alpha_\infty(s),E)\equiv\delta$ on $(-\infty,0]$, so our constant-distance Sandwich Lemma corollary in Section~\ref{sec:prelim} produces a perpendicular flat half-strip $(-\infty,0]\times[0,\delta]\subset Q^{**3}$ leaving $E$, contradicting Proposition~\ref{prop:q3-isolated-flats}\textup{(2)}. Setting $c_*:=\frac{1}{2}m_\delta\sin\alpha_{\min}>0$ yields $\frac{d}{dt}d_X(\sigma_{i,n}(t),W^*_n)|_{t=r_i^+}\ge c_*$ for every $i$ with $r_i^+\le\frac{3}{8}T_n^+$ and all sufficiently large $n$ (indeed, if $\frac{d}{dt}d_X(\sigma_{i_n,n}(t),W^*_n)|_{t=r_{i_n}^+}<c_*$ along a subsequence, then since $d_X(\cdot,W^*_\infty)$ is smooth on $\{d_X(\cdot,W^*_\infty)>0\}$ and $g_n W^*_n=W^*_\infty$ stabilizes at distance $\delta>0$, the derivatives converge directly to $\frac{d}{dt}d_X(\gamma^+_\infty(t),W^*_\infty)|_{t=0}\ge m_\delta\sin\alpha_{\min}=2c_*$, a contradiction). To deduce this for \emph{all} $i\in\{0,\dots,N_n\}$, apply it first to strand~$0$ (since $r_0^+\le C's_n\le\frac{3}{8}T_n^+$ for large $n$) and set $T_n^*:=r_0^++\frac{10s_n}{c_*}$. For all large $n$, $T_n^*\le\frac{3}{8}T_n^+$ and convexity gives $d_X(\sigma_{0,n}(T_n^*),W^*_n)\ge\delta+c_*(T_n^*-r_0^+)=\delta+10s_n$. Since $d_X(\sigma_{i,n}(T_n^*),\sigma_{0,n}(T_n^*))\le 2s_n$, every strand~$i$ has $d_X(\sigma_{i,n}(T_n^*),W^*_n)\ge\delta+8s_n>\delta$, hence $r_i^+<T_n^*\le\frac{3}{8}T_n^+$. Consequently, the slope bound $\ge c_*$ holds at $t=r_i^+$ for every $i$; if $r_i^+<r_0^+$, convexity gives $\delta+2s_n\ge d_X(\sigma_{i,n}(r_0^+),W^*_n)\ge\delta+c_*(r_0^+-r_i^+)$, proving $|r_i^+-r_0^+|\le\frac{10s_n}{c_*}$ for all $i\in\{0,\dots,N_n\}$.

Applying rectangle unicoherence separation (see \cite[Lemma~C.2, Step~2]{Goe26}) to $f_j(u,t):=d_X(\Sigma_{0,j,n}(u,t),W^*_n)$ on $R=[0,1]\times[t_-,r_0^++\frac{10s_n}{c_*}]$ at threshold $\delta$ yields a connected separator $\Gamma_j\subseteq f_j^{-1}(\delta)$ joining $(0,r_0^+)$ to $(1,r_j^+)$. By Step~0 and $\epsilon_0$-separation of $\cF(W^*_n)$, $\pi_{W^*_n}(\Sigma_{0,j,n}(\Gamma_j))$ is locked within $\tilde{\epsilon}_n$ of a single crossing $3$-flat $F^{**}_n:=W^{**}_{0,n}\cap W^*_n\cong\E^3$, giving $d_X(\sigma_{j,n}(r_j^+),F^{**}_n)\le 2\delta$ for every $j\in\{0,\dots,N_n\}$. Passing to $\Cone_\omega(X,\sigma_{0,n}(r_0^+),s_n^{-1})$ (where calibration by $b_n(\sigma_{j,n}(t))=t$ removes the time offsets $r_j^+-r_0^+$ in the parallel-set splitting, preserving $\frac{1}{4}$-separation of the transverse coordinates of $\sigma_{j,n}(r_j^+)$) places infinitely many pairwise $\frac{1}{4}$-separated points inside the ball of radius $\frac{10}{c_*}+2$ in the Euclidean $3$-flat $(F^{**}_n)_\omega\cong\R^3$, a contradiction.

\emph{Step 3 ($3$-wall contradiction via $\R^3$ packing).} We show that for any sequence $W_n\in\cW$ with $d_X(\sigma_{0,n}(0),W_n)\le\tilde{\epsilon}_n$, letting $-r^-<0<r^+$ be the unique times where $d_X(\sigma_{0,n}(t),W_n)=\delta$, a single crossing wall $W'_n\perp W_n$ satisfies $d_X(\sigma_{0,n}(\pm r^\pm),W'_n)\le\tilde{\epsilon}_n$. By Step~2, there exist fixed $\tau_+,\tau_->0$ such that the $\omega$-large sets $\{n : d_X(\sigma_{0,n}(+\tau_+ s_n),W_n)>3s_n\}$ and $\{n : d_X(\sigma_{0,n}(-\tau_- s_n),W_n)>3s_n\}$ have infinite intersection; restricting to this simultaneous subsequence (still preserving $e_n\ge e>0$ and reindexed as $n$), both $d_X(\sigma_{0,n}(+\tau_+ s_n),W_n)>3s_n$ and $d_X(\sigma_{0,n}(-\tau_- s_n),W_n)>3s_n$ hold for all $n$. By Step~0, $\sigma_{0,n}(+r^+)$ lies within $\tilde{\epsilon}_n$ of a unique wall $W^+_n\neq W_n$ (already impossible if walls are disjoint, since $d_X(W_n,W^+_n)\le\delta+\tilde{\epsilon}_n<d_{\min}^{\mathrm{disj}}(\cW)$, so $W^+_n\perp W_n$) and $\sigma_{0,n}(-r^-)$ within $\tilde{\epsilon}_n$ of a unique wall $W^-_n\perp W_n$.
\begin{itemize}[leftmargin=*]
\item For every $j$ with $d_X(\sigma_{j,n}(0),W_n)\le\delta$, rectangle unicoherence separation on $R^+=[0,1]\times[0,\tau_+ s_n]$ at threshold $2\delta\le\frac{1}{4}\epsilon_0$ locks all $\sigma_{j,n}(\tilde{r}_j^+)$ within $3\delta$ of a single crossing $3$-flat $\widetilde{F}^+_n\in\cF(W_n)$. In $\Cone_\omega(X,\sigma_{0,n}(0),s_n^{-1})$ with basepoint $o_\omega:=\lim_\omega\sigma_{0,n}(0)$, every limit point $x_j^\omega:=\lim_\omega\sigma_{j,n}(\tilde{r}_j^+)\in(\widetilde{F}^+_n)_\omega\cong\R^3$ satisfies $d_{X_\omega}(x_j^\omega,o_\omega)\le\tau_++2$, so $1$-Lipschitzness of $\pi_{(\widetilde{F}^+_n)_\omega}$ places all $x_j^\omega$ inside the ball of radius $\tau_++3$ in $(\widetilde{F}^+_n)_\omega\cong\R^3$ centered at $\pi_{(\widetilde{F}^+_n)_\omega}(o_\omega)$; since they are pairwise $\frac{1}{4}$-separated (by $b_n$-calibration), Euclidean volume packing in $\R^3$ (disjoint balls of radius $\frac{1}{8}$ inside radius $\tau_++4$) gives at most $M_1(\tau_+):=\lceil (8(\tau_++4))^3\rceil$ indices $j$ satisfying $d_X(\sigma_{j,n}(0),W_n)\le\delta$ for all large $n$.
\item For $j$ with $d_X(\sigma_{j,n}(0),W_n)>\delta$, applying the Case~R1/R2 dichotomy of \cite[Lemma~C.2, Step~3]{Goe26} on $R^+$ and $R^-$ at threshold $\delta$: Case~R1 on $R^\pm$ locks $\sigma_{j,n}(r_j^\pm)$ within $2\delta$ of the $3$-flat $W^\pm_n\cap W_n$, eliminating at most $M_1(\tau_+)+M_1(\tau_-)$ indices by $\R^3$ volume packing. Since $N_n\to\infty$, some index $j$ falls in Case~R2 on both $R^+$ and $R^-$, giving $p_j=\Sigma_{0,j,n}(u_j^*,0)$ with $d_X(p_j,W_n)=\delta$ and $d_X(p_j,W^\pm_n)\le\tilde{\epsilon}_n$. By $\epsilon_0$-separation of $\cF(W_n)$ and $W_1\cap W_2\cap W_3=\emptyset$ (Proposition~\ref{prop:wall-ortho-no-triple}\textup{(3)}), $W^+_n=W^-_n=:W'_n$.
\end{itemize}
Applying this claim twice starting from $W_{0,n}\in\cW$ ($d_X(\sigma_{0,n}(0),W_{0,n})\le\tilde{\epsilon}_n$) produces three pairwise distinct walls $W_{0,n},W_{1,n},W_{2,n}\in\cW$ all within $\tilde{\epsilon}_n$ of $\sigma_{0,n}(0)$ (with $W_{2,n}\neq W_{0,n}$ because $r_1^+>r_0^+$ gives $d_X(\sigma_{0,n}(r_1^+),W_{0,n})>\delta>\tilde{\epsilon}_n\ge d_X(\sigma_{0,n}(r_1^+),W_{2,n})$). Since $\pi_{W_{0,n}}(W_{1,n})=W_{0,n}\cap W_{1,n}$ by Proposition~\ref{prop:wall-ortho-no-triple}\textup{(2)}, this yields $d_X(W_{0,n}\cap W_{1,n},W_{2,n})\le 3\tilde{\epsilon}_n\to 0$, contradicting $\epsilon_0>0$.
\end{proof}

\begin{proposition}[$6$-step Gate Lemma in dimension~$5$]\label{prop:5man-gate}
For every $\epsilon_*>0$, there exists $R_0=R_0(M^5,\beta,C_1,\epsilon_*)\ge 16$ such that for all $R\ge R_0$, every $\Delta\in[D(R)R,C_1 R^\beta]$, every finite nonempty $Y\subset X$ with $\diam_X(Y)\le\Delta$, every $p\in Y$, every radial band $A_m$ with $L_m=mR\ge\frac{\Delta}{10}$ (setting $h_R:=\sqrt{D(R)}R$, $r_a:=L_m-0.04\Delta$, and $r_b:=L_m-0.01\Delta$), and every $x\in B_m(Y;p)$, there exists a wall $W\in\cW$ such that:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item $d_X(x,W)\le 2h_R$, and
\item $d_X(\Pi^p_{r_a}(x),W)\le 5R$, $d_X(\Pi^p_{r_b}(x),W)\le 5R$, and $|z_W(\Pi^p_{r_b}(x))-z_W(\Pi^p_{r_a}(x))|\ge(1-\frac{\epsilon_*}{2})(r_b-r_a)$.
\end{enumerate}
\end{proposition}

\begin{proof}
The $6$-step proof of \cite[Proposition~6.3]{Goe26} (Appendix~C, pp.~43--45) depends only on $\CAT(0)$ comparison geometry, cocompactness of $\Gamma\curvearrowright X$, smooth Hadamard geometry, local finiteness of $\cW$, $d_{\min}^{\mathrm{disj}}(\cW)>0$, $\alpha_{\min}>0$, $\pi_{W_1}(W_2)=W_1\cap W_2$, Lemma~\ref{lem:5man-basic}\textup{(1)--(2)}, and Lemma~\ref{lem:5man-loc}. We summarize the explicit scales and steps to make the transfer transparent:
\begin{itemize}[leftmargin=*]
\item \emph{Step~1 (Dyadic cluster extraction and two-sided window):} Since $x\in B_m(Y;p)$, a maximal $\varepsilon(R)R$-separated subset of $\Pi^p_{u_m}(B_X(x,4R)\cap Y)$ has cardinality $>M_0(R)=\exp(R/(\log R)^2)$. Dyadic pigeonholing over radii $r(k):=2^{-k}\cdot 8R$ ($O(\log\log R)$ levels) extracts a cluster $C_1\subset B_X(x,4R)\cap Y$ with $|C_1|\ge\exp(c_1 R/((\log R)^2\log\log R))\to\infty$ at scale $s_1\ge\frac{1}{2}\varepsilon(R)R\to\infty$, centered at $r_1:=L_m-h_R$ with window lengths $T_1^+\ge\frac{\sqrt{D(R)}}{16}s_1\gg s_1$ and $T_1^-:=\frac{1}{4}T_1^+\gg s_1$ and $1$-Lipschitz calibration $b_n(q):=d_X(p,q)-r_1$. Applying Lemma~\ref{lem:5man-loc} yields a wall $W_{\mathrm{end}}\in\cW$ and poles $\xi^\pm\in\partial_\infty W_{\mathrm{end}}$ with $d_X(\sigma_{y_0}(r_1),W_{\mathrm{end}})\to 0$ and $\frac{d^+}{dt}b_{\xi^+}(\sigma_{y_0}(t))|_{t=r_1}\to -1$.
\item \emph{Steps~2--4 (Monotonicity, entry/exit exclusion, and collapse):} Convexity of $b_{\xi^+}$ propagates singular Busemann alignment back along $[0,r_1-\frac{1}{8}T_1^-]$ (and symmetrically $b_{\xi^-}$ forward along $[r_1,r_1+T_1^+]$) (Step~2). Lemma~\ref{lem:5man-loc} together with $\alpha_{\min}>0$ (Proposition~\ref{prop:wall-ortho-no-triple}\textup{(2)}) rules out entering or exiting $N_\delta(W_{\mathrm{end}})$ on $[r_1-\frac{1}{2}T_1^-,r_1+\frac{1}{2}T_1^+]$ (Step~3). Applying Lemma~\ref{lem:5man-basic}\textup{(2)} with $S_n:=2s_1+\delta$ and $A_n:=\frac{1}{8}T_1^-$ ($S_n/A_n\to 0$) collapses $\max_{y\in C_1} d_X(\sigma_y(r'_1),W_{\mathrm{end}})\to 0$ at $r'_1:=r_1-\frac{1}{4}T_1^-$ (Step~4).
\item \emph{Steps~5--6 (Negative entry slope, second cluster extraction, and final bounds):} By compactness and Lemma~\ref{lem:5man-basic}\textup{(1)}, any strand entering $N_\delta(W_{\mathrm{end}})$ at $r_{\mathrm{enter}}(y)\in[L_m-0.05\Delta,r'_1]$ (where $r_{\mathrm{enter}}(y)>0$ since $L_m\ge 0.10\Delta$) has uniform negative entry slope $\frac{d^-}{dt}d_X(\sigma_y(t),W_{\mathrm{end}})|_{t=r_{\mathrm{enter}}(y)}\le -\mu_0<0$ (Step~5), which confines all entry times $r_{\mathrm{enter}}(y)$ ($y\in C_1$) to an interval of length $O(R)$ whenever $r_{\mathrm{enter}}(y_0)>r_a=L_m-0.04\Delta$. Under $r_{\mathrm{enter}}(y_0)>r_a$, partitioning that $O(R)$-interval into shells of width $\frac{\delta}{4}$ loses only a polynomial factor in $|C_1|$ and a second dyadic extraction yields an unbounded subcluster at a growing separation scale; Lemma~\ref{lem:5man-loc} at the common entry shell produces a crossing wall $W_2^\infty\perp W_{\mathrm{end}}^\infty$ along a $3$-flat $F^\infty\supset\R_{W_2^\infty}$, forcing any singular line of $W_2^\infty$ to stay at constant bounded distance from $W_{\mathrm{end}}^\infty$ and contradicting the negative slope $-\mu_0<0$ (Step~6). Thus $r_{\mathrm{enter}}(y_0)\le r_a$, whence $d_X(\Pi^p_{r_a}(x),W_{\mathrm{end}}),d_X(\Pi^p_{r_b}(x),W_{\mathrm{end}})\le 4R+\delta\le 5R$, $d_X(x,W_{\mathrm{end}})\le h_R+8R+\delta\le 2h_R$, and the singular Busemann slope gives~\textup{(2)}. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dim5-rank2}]
Parts~\textup{(a)--(c)} were proved in Propositions~\ref{prop:wall-ortho-no-triple} and~\ref{prop:q3-isolated-flats}. For~\textup{(d)}, fix $(\beta,C_1,C_{\mathrm{card}})$. If $\cW=\emptyset$, then Step~1 of Proposition~\ref{prop:5man-gate} together with Step~0 of Lemma~\ref{lem:5man-loc} shows that $B_m(Y;p)=\emptyset$ for all sufficiently large $R$, so $X\in\CMH\subseteq\CODH$ immediately by \cite[Proposition~3.1(1) and Lemma~2.3]{Goe26}. Assume now $\cW\neq\emptyset$. Since $\cW$ consists of finitely many $\Gamma$-orbits of proper $\CAT(0)$ $4$-manifolds $W=Q^3\times\R_W$, Papasoglu--Swenson \cite[Theorem~4.4]{PS26b} gives $\dimAN(Q^3)\le 3$, so \cite[Proposition~2.4(2) and Theorem~4.1]{Goe26} imply that $\cW$ belongs \emph{uniformly} to $\CODH$ with constants $(C_2^{\cW},D_0^{\cW},R_0^{\cW})$ for $(\beta,C_1,C_{\mathrm{card}})$. Set $D_0:=4D_0^{\cW}$, and let $\epsilon_*:=\epsilon_*(M^5,7)>0$ and $L_0:=L_0(M^5,7)<\infty$ be given by Lemma~\ref{lem:5man-basic}\textup{(4)}.

Given finite nonempty $(U,d_U)$ with $|U|\le\exp(C_{\mathrm{card}} R^\beta)$, $1$-Lipschitz $\psi:U\to X$ with $\diam_X(\psi(U))\le\Delta\in[D_0 D(R)R, C_1 R^\beta]$, and nonnegative $T$ of $d_U$-propagation $\le R$ (assuming $\|P_U T P_U\|>0$ with Perron measure $\pi_U$ and $\pi:=\psi_*\pi_U$ on $Y:=\psi(U)$), fix $p\in Y$ and partition $Y$ into $A_{\mathrm{small}}$, $\{G_m(Y;p)\}$, and $\{B_m(Y;p)\}$ ($N_{\mathrm{lay}}\le 3C_1 R^{\beta-1}+3$ layers). If $A_{\mathrm{small}}$ or some $G_m(Y;p)$ has $\pi$-mass $\ge N_{\mathrm{lay}}^{-1}$, \cite[Proposition~3.1(1) and Lemma~2.3]{Goe26} immediately yield $U'\subset U$ with $\diam_X(\psi(U'))\le\frac{\Delta}{3}$ and norm loss $\le\exp((C_X+2)R/(\log R)^2)$.

Otherwise, some $B_m(Y;p)$ has $\pi$-mass $\ge N_{\mathrm{lay}}^{-1}$. For each $W\in\cW$, let $S_W\subseteq B_m(Y;p)$ be the set of points satisfying Proposition~\ref{prop:5man-gate}\textup{(1)--(2)} for $W$. For every $y\in N_{2R}^U(\psi^{-1}(S_W))$, $1$-Lipschitzness gives $d_X(p,\psi(y))\ge L_m-2R>r_b$ for large $R$, $d_X(\Pi^p_{r_a}(\psi(y)),W)\le 7R$, $d_X(\Pi^p_{r_b}(\psi(y)),W)\le 7R$, and $|z_W(\Pi^p_{r_b}(\psi(y)))-z_W(\Pi^p_{r_a}(\psi(y)))|\ge(1-\epsilon_*)(0.03\Delta)$ for large $R$. By Lemma~\ref{lem:5man-basic}\textup{(4)}, at most one wall $W\in\cW$ contains $y$ in $N_{2R}^U(\psi^{-1}(S_W))$ (multiplicity~$1$). Pigeonholing over $\{W\in\cW : \pi_U(\psi^{-1}(S_W))>0\}$ produces $W^*\in\cW$ with $Z:=\psi^{-1}(S_{W^*})$ satisfying $\pi_U(Z)>0$ and $\pi_U(N_{2R}^U(Z)\cap U)\le N_{\mathrm{lay}}\pi_U(Z)$. Setting $U_{\mathrm{mid}}:=N_{3R}^U(Z)\cap U$ yields
\[
  \|P_{U_{\mathrm{mid}}} T P_{U_{\mathrm{mid}}}\|\;\ge\; N_{\mathrm{lay}}^{-1/2}\|P_U T P_U\|
  \qquad\text{and}\qquad
  d_X\bigl(\psi(x),W^*\bigr)\;\le\; 2h_R+3R\;\le\; 3h_R\quad(\forall x\in U_{\mathrm{mid}}).
\]
Now $\psi^*:=\pi_{W^*}\circ\psi:(U_{\mathrm{mid}},d_U)\to W^*$ is $1$-Lipschitz with $\diam_{W^*}(\psi^*(U_{\mathrm{mid}}))\le\Delta$. Applying $W^*\in\CODH$ at most twice at scale $R$ (a single application sufficing if $\diam_{W^*}(\psi^*(U_1))\le D_0^{\cW} D(R)R\le\frac{\Delta}{4}$) produces $U'\subset U_{\mathrm{mid}}$ with $\diam_{W^*}(\psi^*(U'))\le\frac{\Delta}{4}$ and
\[
  \|P_{U'} T P_{U'}\|\;\ge\; N_{\mathrm{lay}}^{-1/2}\exp\!\left(-\frac{2C_2^{\cW} R}{(\log R)^2}\right)\|P_U T P_U\|
  \;\ge\;\exp\!\left(-\frac{(2C_2^{\cW}+1)R}{(\log R)^2}\right)\|P_U T P_U\|
\]
for all sufficiently large $R$. Finally, $\diam_X(\psi(U'))\le\diam_{W^*}(\psi^*(U'))+6h_R\le\frac{\Delta}{4}+6\sqrt{D(R)}R\le\frac{\Delta}{3}$ for large $R$ (since $\Delta\ge D_0 D(R)R$ and $\sqrt{D(R)}/D(R)\to 0$). Hence $X\in\CODH$, and \cite[Theorem~2.5 and Corollary~2.6]{Goe26} complete the proof.
\end{proof}

\section{Abresch--Schroeder Dimension-$5$ Blow-Ups (Proof of Theorem~\ref{thm:as96-dim5})}\label{sec:as96-dim5}

\begin{lemma}[Irreducibility of blown-up $3$-dimensional hyperbolic bases via the orientable double]\label{lem:as96-q3-irred}
Let $\bar V$ be a closed hyperbolic $3$-manifold, let $L=\gamma_1\sqcup\dots\sqcup\gamma_m\subset\bar V$ ($m\ge 0$) be a finite disjoint union of simple closed geodesics, and let $\bar V^*$ be the smooth $3$-manifold obtained by real codimension-$2$ blow-up of $\bar V$ along $L$. Then for every complete Riemannian metric of nonpositive curvature on $\bar V^*$, its universal cover $Q^3=\widetilde{\bar V^*}$ is irreducible and nonflat.
\end{lemma}

\begin{proof}
If $m=0$, then $\bar V^*=\bar V$ is closed hyperbolic, so $Q^3$ cannot be flat or split a line (else $\pi_1(\bar V)$ would contain a nontrivial abelian normal subgroup by \cite[Main Theorem]{Ebe83}, impossible for a closed hyperbolic $3$-manifold).

Assume now $m\ge 1$. Passing first to the orientation double cover $\bar V^+\to\bar V$ if $\bar V$ is non-orientable (which pulls back the blow-up $\bar V^*$ to a finite cover $(\bar V^*)^{\mathrm{pull}}$ with the same universal cover $Q^3$), we may assume $\bar V^+$ is a closed \emph{orientable} hyperbolic $3$-manifold and $L^+=\gamma_1^+\sqcup\dots\sqcup\gamma_{m'}^+$ is a finite disjoint union of simple closed geodesics in $\bar V^+$. Because $\bar V^+$ is orientable, each embedded circle $\gamma_r^+$ has trivial normal $2$-plane bundle $N(\gamma_r^+)\cong S^1\times\D^2$. Set $M_0^+:=\bar V^+\setminus\bigsqcup_{r=1}^{m'}\mathring{N}(\gamma_r^+)$, a compact orientable $3$-manifold whose boundary is the disjoint union of tori $\partial M_0^+=\bigsqcup_{r=1}^{m'} T_r$. Blowing up $L^+$ replaces each $N(\gamma_r^+)$ by $K_r:=S^1\times\Bl_0(\D^2)$ (the product of $S^1$ with a closed M\"obius band; see \cite[Theorem~1.1 and \S3]{AS96}), glued along $\partial K_r=T_r$.

Let $N^{3,+}\to(\bar V^*)^{\mathrm{pull}}$ be the orientation double cover of $(\bar V^*)^{\mathrm{pull}}=M_0^+\cup_{\partial M_0^+}\bigsqcup K_r$. Over the orientable manifold $M_0^+$, this double cover splits into two copies $M_0^+\sqcup(-M_0^+)$; over each non-orientable piece $K_r=S^1\times\Bl_0(\D^2)$, the orientation double cover is connected and diffeomorphic to $S^1\times(S^1\times[-1,1])=T_r\times[-1,1]$ with deck involution $(s,e^{i\theta},t)\mapsto(s,e^{i(\theta+\pi)},-t)$. Because the meridian half-turn $(s,e^{i\theta})\mapsto(s,e^{i(\theta+\pi)})$ is isotopic to $\mathrm{id}_{T_r}$, the orientation double cover $N^{3,+}$ is diffeomorphic to the closed orientable \emph{double}
\[
  N^{3,+}\;\cong\; D(M_0^+)\;=\; M_0^+\cup_{\partial M_0^+}(-M_0^+),
\]
and has the same universal cover $Q^3$.

We check that every boundary torus $T_r\subset\partial M_0^+$ is incompressible and $\pi_1$-injective in $M_0^+$ (and hence in $D(M_0^+)$, since $D(M_0^+)$ retracts onto $M_0^+$). If $\pi_1(T_r)\to\pi_1(M_0^+)$ failed to be injective, deleting the remaining boundary components $\bigsqcup_{s\neq r} T_s$ from $M_0^+$ produces a $3$-manifold-with-boundary $M'$ with $\partial M'=T_r$ and a null-homotopy $f:(D^2,\partial D^2)\to(M',T_r)$ with $f|_{\partial D^2}$ nontrivial in $T_r$; by the Loop Theorem \cite[Theorem~3.1]{Hat23} (or equivalently by pushing $T_r$ to a parallel interior collar copy $T_r^{\mathrm{int}}\subset\intr(M_0^+)$ and applying \cite[Corollary~3.3]{Hat23}), there would exist a properly embedded compressing disk $D\subset M_0^+$ whose boundary $\alpha:=\partial D\subset T_r$ is an essential simple closed curve in $T_r$. Then either: (i) $\alpha$ is a meridian of $\gamma_r^+$, in which case capping $D$ with a meridian disk of $N(\gamma_r^+)$ produces an embedded $2$-sphere in $\bar V^+$ intersecting $\gamma_r^+$ transversely in a single point (hence having nonzero mod-$2$ intersection number with $\gamma_r^+$), contradicting $\pi_2(\bar V^+)=0$ (a null-homotopic $2$-sphere has mod-$2$ intersection number~$0$ with every closed curve); or (ii) $\alpha$ wraps $k\neq 0$ times longitudinally around $\gamma_r^+$, in which case $D$ null-homotopes $[\gamma_r^+]^k$ in $\bar V^+$, contradicting that every closed geodesic in a hyperbolic manifold has infinite order in $\pi_1(\bar V^+)$.

Now suppose for contradiction that $Q^3$ is reducible ($\E^3$ or $Q^2\times\R$), so its Euclidean de Rham factor has dimension $k\in\{1,3\}$. By Eberlein \cite[Main Theorem]{Ebe83}, the unique maximal abelian normal subgroup $A\trianglelefteq\pi_1(D(M_0^+))$ has rank~$k$. Since $\partial M_0^+$ is $\pi_1$-injective in $M_0^+$ (and $D(M_0^+)$ retracts onto $M_0^+$), Seifert--van Kampen gives an injection $\pi_1(M_0^+)\hookrightarrow\pi_1(D(M_0^+))$, while attaching $2$-handles along the meridians $\mu_r$ and $3$-balls gives a surjection $\pi_1(M_0^+)\twoheadrightarrow\pi_1(\bar V^+)$ onto the closed hyperbolic $3$-manifold group $\pi_1(\bar V^+)$. Hence $k=3$ is impossible (as $\pi_1(D(M_0^+))$ would be virtually $\Z^3$, making $\pi_1(\bar V^+)$ virtually abelian). Thus $k=1$, so $Q^3\cong Q^2\times\R$ ($Q^2$ nonflat) and $A\cong\Z$ is an infinite cyclic normal subgroup of $\pi_1(D(M_0^+))$; as in Proposition~\ref{prop:q3-isolated-flats}\textup{(1)}, normality and cocompactness force $\Min_{Q^3}(A)=Q^3$, so $A$ acts trivially on $Q^2$ and cocompactly by translations on $\R$ \cite[Theorem~II.7.1(4)--(5)]{BH99}. Because every deck transformation in $\Gamma_D:=\pi_1(D(M_0^+))$ preserves the de Rham splitting $Q^2\times\R$, adjusting by $A$ shows that the effective projected image $\overline{\Gamma}_D:=\pr_1(\Gamma_D)\le\Isom(Q^2)$ acts properly and cocompactly on $Q^2$ (note $\ker(\pr_1|_{\Gamma_D})\supseteq A$ is infinite, so properness holds for the quotient $\overline{\Gamma}_D$, not for $\Gamma_D$ itself), so $Q^2/\overline{\Gamma}_D$ is a compact $2$-orbifold; moreover, no deck transformation fixing a point $q\in Q^2$ can act by a reflection on $\R$ (which would fix a point on $\{q\}\times\R$, contradicting free deck action), and because $D(M_0^+)$ is orientable, every such element acts by a translation on $\R$ and therefore by an orientation-preserving rotation on $Q^2$; thus each orbifold point stabilizer in $\overline{\Gamma}_D$ is finite cyclic in $\SO(T_q Q^2)$, with its preimage in $\Gamma_D$ acting freely on $\{q\}\times\R$ by translations. Hence the vertical $\R$-foliation of $Q^2\times\R$ descends directly to a Seifert fibration on the closed orientable $3$-manifold $D(M_0^+)$ (even when the base $2$-orbifold is non-orientable; cf.\ also \cite[Theorem~VI.24]{Jac80}).

Because $D(M_0^+)$ has universal cover $Q^3\cong\R^3$, $D(M_0^+)$ is irreducible by \cite[Proposition~1.6]{Hat23}. We apply Hatcher \cite[Proposition~1.12]{Hat23} inductively to the disjoint incompressible tori $T_1,\dots,T_{m'}$ in $D(M_0^+)$. If $T_1$ were isotopic to a horizontal torus, cutting $D(M_0^+)$ along $T_1$ would yield either $T^2\times I$ or two copies of the twisted $I$-bundle $K\tilde{\times} I$ over the Klein bottle; since the interior of $M_0^+$ embeds in one component of $D(M_0^+)\setminus T_1$ with $\pi_1(M_0^+)\hookrightarrow\pi_1(D(M_0^+))$, $\pi_1(M_0^+)$ would be virtually abelian, contradicting $\pi_1(M_0^+)\twoheadrightarrow\pi_1(\bar V^+)$. Thus $T_1$ is isotopic to a vertical torus. Cutting $D(M_0^+)$ along $T_1$ leaves one or two compact irreducible Seifert-fibered $3$-manifolds with nonempty boundary; at each subsequent step, any remaining torus $T_r$ lies in a single component $C$ with $\partial C\neq\emptyset$. If $T_r$ is boundary-parallel in $C$, a collar isotopy moves it to a parallel vertical boundary copy; otherwise $T_r$ is essential in $C$ and cannot be horizontal (a closed horizontal surface covers the entire base orbifold, impossible when the base has nonempty boundary), so \cite[Proposition~1.12]{Hat23} isotopes $T_r$ to a vertical torus. Inductively, $T_1,\dots,T_{m'}$ are simultaneously isotopic to vertical tori, so $M_0^+$ inherits a Seifert fibration over a compact $2$-orbifold $\mathcal{O}$ with $m'\ge 1$ boundary circles $c_1,\dots,c_{m'}$ (each lifted to a section curve, also denoted $c_r$, on $T_r$) and cone points of orders $p_1,\dots,p_k$; let $h_r$ denote the regular fiber slope on $T_r$.

Finally, $\bar V^+$ is recovered from $M_0^+$ by Dehn filling each $T_r$ along its meridian $\mu_r=a_r c_r+b_r h_r$.
\begin{itemize}[leftmargin=*]
\item \emph{Case 1 ($a_r\neq 0$ for all $r$):} The Seifert fibration extends across every attached solid torus, so $\bar V^+$ is a closed orientable Seifert-fibered $3$-manifold and its regular fiber generates a normal cyclic subgroup $\langle h\rangle\trianglelefteq\pi_1(\bar V^+)$. Since $\pi_1(\bar V^+)$ is a torsion-free cocompact lattice in $\Isom^+(\Hy^3)$, $h\neq 1$ is impossible (all of $\pi_1(\bar V^+)$ would preserve the unique axis of $h$ in $\Hy^3$), while $h=1$ identifies $\pi_1(\bar V^+)$ with a torsion-free closed $2$-orbifold group (trivial or a closed surface group), contradicting $H_3(\pi_1(\bar V^+);\Z)\cong H_3(\bar V^+;\Z)\cong\Z$.
\item \emph{Case 2 ($a_{r_0}=0$, i.e.\ $\mu_{r_0}=\pm h_{r_0}$, for some $r_0$):} By Seifert--van Kampen, Dehn filling kills the normal closure of $\{\mu_1,\dots,\mu_{m'}\}$ in the standard Seifert presentation of $\pi_1(M_0^+)$ (with base $\mathcal{O}$ orientable or non-orientable). Setting $h=1$ (from $\mu_{r_0}$) collapses all fiber-commutation relations, turns the cone relations into $x_j^{p_j}=1$ and the remaining filling relations into $c_s^{a_s}=1$ ($s\neq r_0$; any further $s\neq r_0$ with $a_s=0$ leaves $c_s$ unconstrained and contributes a free $\Z$ factor), and lets the single base-orbifold boundary relation ($\prod[u_j,v_j]\prod x_j\prod c_s=h^e$ or $\prod d_j^2\prod x_j\prod c_s=h^e$) eliminate $c_{r_0}$ cleanly. Thus $\pi_1(\bar V^+)$ is presented as a free product of cyclic groups ($\Z$ factors and finite cyclic groups $\Z_{p_j},\Z_{|a_s|}$ for $a_s\neq 0$). Since $\pi_1(\bar V^+)$ is torsion-free, it must be a free group, again contradicting $H_3(\pi_1(\bar V^+);\Z)\cong\Z$.
\end{itemize}
Hence $Q^3$ is irreducible and nonflat.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:as96-dim5}]
Let $M^5$ be constructed from $H^5/\Gamma'$ and rotations $\bar\gamma_1,\dots,\bar\gamma_N$ with fixed-point sets $\bar V_i=\Fix(\bar\gamma_i)$ as in \cite[Theorem~1.1]{AS96}. By \cite[Theorem~1.1]{AS96}, $M^5$ is a closed real-analytic Riemannian $5$-manifold with $K\le 0$ everywhere and $K<0$ strictly on the nonempty open set $M^5\setminus\bigcup_{i=1}^N\widehat{V}_i$; consequently, $X=\widetilde{M}^5$ cannot split as a nontrivial Riemannian product and has geometric rank~$1$ (in the sense of \cite{Bal85}, and word-metric rank $\operatorname{rank}(\pi_1(M^5))=1$ in the sense of \cite[p.~4]{AS96}).

Let $\cW$ be the family of connected components of preimages of $\widehat{V}_1,\dots,\widehat{V}_N$ in $X$. Because each $\widehat{V}_i$ is a compact totally geodesic hypersurface, $\cW$ consists of finitely many $\Gamma$-orbits of closed convex totally geodesic hypersurfaces, and is locally finite. Let $N\subset X$ be any connected maximal higher-rank totally geodesic submanifold. Every point of $N$ lies on a $2$-flat in $N$, and since $K<0$ strictly outside $\bigcup_{W\in\cW} W$, no $2$-flat can meet the open complement $X\setminus\bigcup_{W\in\cW} W$; hence $N\subseteq\bigcup_{W\in\cW} W$. By the Baire Category Theorem and local finiteness of $\cW$, some $W\in\cW$ contains a nonempty open subset of $N$, whence $N\subseteq W$ by completeness and total geodesicity. Once each $W\in\cW$ is shown below to split as $Q^3\times\R_W$ (hence to have higher rank), maximality forces $N=W$; thus every maximal higher-rank totally geodesic submanifold of $X$ belongs to $\cW$, and $\cF_{\mathrm{iso}}=\emptyset$.

By \cite[Theorem~1.1, Proposition~3.4, and Theorem~3.7(iii)]{AS96}, each $\widehat{V}_i\to\bar V_i^*$ is a flat Riemannian submersion with totally geodesic $\R P^1$-fibers onto the closed nonpositively curved $3$-manifold $\bar V_i^*$ obtained by real codimension-$2$ blow-up of $\bar V_i$ (passing to the connected component covered by a given wall $W\in\cW$, a closed hyperbolic $3$-manifold) along the finite disjoint union of simple closed geodesics $\bigcup_{j\neq i}(\bar V_i\cap\bar V_j)$ (disjoint because three pairwise orthogonal normal $2$-planes cannot fit in $\R^5$, as $2+2+2=6>5$). Because the submersion is flat with totally geodesic fibers and $\widehat{V}_i$ is real-analytic, the induced metric on $\bar V_i^*$ is locally isometric to horizontal slices of $\widehat{V}_i$, hence real-analytic, and lifting to universal covers yields an isometric splitting $W\cong Q^3\times\R_W$ with $Q^3=\widetilde{\bar V_i^*}$. By Lemma~\ref{lem:as96-q3-irred}, $Q^3$ is irreducible and nonflat, verifying~\textup{(H1)}.

For~\textup{(H2)}, distinct lifts of the same embedded hypersurface $\widehat{V}_i$ are pairwise disjoint. Whenever two lifts $W_1,W_2\in\cW$ of $\widehat{V}_{i_1},\widehat{V}_{i_2}$ ($i_1\neq i_2$) intersect, \cite[Theorem~1.1]{AS96} states that $\widehat{V}_{i_1}\cap\widehat{V}_{i_2}$ is a flat $(\R P^1)^2$-bundle over the $1$-dimensional closed geodesic $\bar V_{i_1}\cap\bar V_{i_2}$ with totally geodesic fibers isometric to a square flat $2$-torus $\R P^1\times\R P^1$; its lift $W_1\cap W_2$ is therefore an isometric $3$-flat $\E^3$, verifying~\textup{(H2)} directly from \cite[Theorem~1.1]{AS96}. (Moreover, since each projection $\pi|_{\widehat{V}_{i_a}}$ factors through $\hat\pi_{(\{i_a\})}:\widehat{V}_{i_a}\to\bar V_{i_a}^*$ by \cite[Theorem~1.1]{AS96}, each individual $\R P^1$-fiber $F_a(x)$ through $x\in\widehat{V}_{i_1}\cap\widehat{V}_{i_2}$ maps to the single point $\pi(x)\in\bar V_{i_1}\cap\bar V_{i_2}$ and therefore lies inside the square flat $2$-torus fiber $\pi^{-1}(\pi(x))\cong(\R/L\Z)^2$; in \cite[Theorem~1.1]{AS96} (which states directly that fibers over $\bar V_{i_1}\cap\bar V_{i_2}$ are $\#I$-fold products of $\R P^1$'s of equal lengths, constructed explicitly via Poincar\'e series in \cite[Theorem~3.7(iii), \S7~(7.3), and Lemma~7.6]{AS96}), every $\R P^1$-fiber of $\widehat{V}_{i_a}$ has the same constant length $L$ as the $\R P^1$-factors of $\widehat{V}_{i_1}\cap\widehat{V}_{i_2}$, and since the only closed geodesics of minimal length $L$ in a square flat $2$-torus $(\R/L\Z)^2$ are the two orthogonal coordinate circles, $F_1(x)$ and $F_2(x)$ (which are distinct since $P_X(\R_{W_1})=W_1\neq W_2$) are necessarily the two orthogonal $\R P^1$-factors, giving $W_1\cap W_2=\R\times\R_{W_1}\times\R_{W_2}$ with $\alpha_F=\frac{\pi}{2}$---note that Theorem~\ref{thm:dim5-rank2} itself only requires $W_1\cap W_2\cong\E^3$, from which Proposition~\ref{prop:wall-ortho-no-triple} automatically forces $\alpha_{\min}>0$.) Applying Theorem~\ref{thm:dim5-rank2} yields $X\in\CODH$, zero convolution decay rate, and the reduced Baum--Connes conjecture for $\pi_1(M^5)$.

Finally, to exhibit explicit non-vacuous infinite families with intersecting walls via \cite[Theorem~1.2]{AS96}, consider the diagonal quadratic form $q(x)=x_1^2+x_2^2+x_3^2+x_4^2+x_5^2-\sqrt{2}\,x_6^2$ over the ring of integers $\mathcal{O}=\Z[\sqrt{2}]$ of $\mathbb{Q}(\sqrt{2})$. Since the Galois conjugate form $x_1^2+\dots+x_5^2+\sqrt{2}\,x_6^2$ is positive definite, $q$ is anisotropic over $\mathbb{Q}(\sqrt{2})$, so by the standard Borel--Harish-Chandra / Godement compactness criterion for arithmetic orthogonal groups (e.g.\ \cite[Chapter~IX]{Mar91}), the arithmetic group $\Gamma:=\Or^+(q;\mathcal{O})$ (conjugate in $\mathrm{GL}_6(\R)$ into $\Or^+(5,1)$) is a cocompact discrete group of isometries of $H^5=\{x\in\R^6 : q(x)=-1,\;x_6>0\}$. The commuting elements
\[
  \gamma_1\;:=\;\operatorname{diag}(-1,-1,1,1,1,1),
  \qquad
  \gamma_2\;:=\;\operatorname{diag}\!\left(I_2,\;\begin{pmatrix}0&-1\\ 1&0\end{pmatrix},\;I_2\right)
\]
belong to $\Gamma$, have orders~$2$ and~$4$ respectively (at most one has order~$2$), and fix the codimension-$2$ hyperbolic $3$-planes $H^3_1=\{x_1=x_2=0\}\cap H^5$ and $H^3_2=\{x_3=x_4=0\}\cap H^5$, which intersect orthogonally along the geodesic $\{x_1=x_2=x_3=x_4=0\}\cap H^5\cong H^1$ passing through $(0,0,0,0,0,2^{-1/4})\in H^5$. By Selberg's Lemma, $\Gamma$ contains a torsion-free finite-index subgroup, and taking its normal core yields a torsion-free finite-index normal subgroup $\Gamma'_1\trianglelefteq\Gamma$; intersecting $\Gamma'_1$ with the principal congruence kernels $\Gamma(k!\,\mathcal{O}):=\ker(\Gamma\to\mathrm{GL}_6(\mathcal{O}/k!\,\mathcal{O}))$ produces a nested tower of torsion-free finite-index normal subgroups $\Gamma'_k\trianglelefteq\Gamma$ with $\bigcap_{k\ge 1}\Gamma'_k=\{1\}$ and hence $[\Gamma:\Gamma'_k]\to\infty$. Because each $\Gamma'_k$ is torsion-free and normal in $\Gamma$, $\gamma_1$ and $\gamma_2$ induce nontrivial commuting rotations $\bar\gamma_1,\bar\gamma_2$ of orders~$2$ and~$4$ on $H^5/\Gamma'_k$ whose fixed-point sets intersect orthogonally at the image of $(0,0,0,0,0,2^{-1/4})$, so \cite[Theorems~1.1 and~1.2]{AS96} (and for all sufficiently large $k$, independently without quoting the external source of \cite[Theorem~1.2]{AS96}, because any lift of $\bar\gamma_1$ or $\bar\gamma_2$ fixing a point has finite order dividing $2$ or $4$, hence at deep congruence level shares the exact characteristic polynomial of $\gamma_1$ or $\gamma_2$, forcing codimension-$2$ fixed loci whose local lifts commute (with orthogonal moving $2$-planes once $\gamma_1\gamma_2^{-2}\notin\Gamma'_k$) whenever they meet) produce closed real-analytic nonpositively curved $5$-manifolds $(M^5_k,g_k)$ with intersecting codimension-$1$ walls satisfying Theorem~\ref{thm:as96-dim5}. Moreover, the blow-down map $\pi_k:M^5_k\to H^5/\Gamma'_k$ is a diffeomorphism off the exceptional preimage of the codimension-$2$ centers in $H^5/\Gamma'_k$ (so every regular point outside those codimension-$2$ centers has a unique preimage) and therefore has $\Z/2$-degree~$1$. For any fixed closed $5$-manifold $M$, a finite $\Z/2$-fundamental cycle with $K$ singular $5$-simplices pushes forward under any $\Z/2$-degree-$1$ map $M\to H^5/\Gamma'_k$ and geodesically straightens to cover $H^5/\Gamma'_k$ (else the straightened cycle would be supported in $(H^5/\Gamma'_k)\setminus\{y\}$, where $H_5(-;\Z/2)=0$) by $K$ straight hyperbolic $5$-simplices of volume $\le v_5$ (the finite maximal volume of a regular ideal hyperbolic $5$-simplex, by the Haagerup--Munkholm / Gromov straight-simplex bound), forcing $\operatorname{Vol}(H^5/\Gamma'_k)\le K v_5$. Since $\operatorname{Vol}(H^5/\Gamma'_k)=[\Gamma'_1:\Gamma'_k]\operatorname{Vol}(H^5/\Gamma'_1)\to\infty$, the sequence $\{M^5_k\}$ realizes infinitely many pairwise non-homeomorphic closed $5$-manifolds.
\end{proof}

\section{Higher-Dimensional Chamber Reduction, Hierarchical Multiplicity-$1$, and Obstructions}\label{sec:higher-dim}

In this section we prove Theorem~\ref{thm:higher-dim-as96}, analyzing Abresch--Schroeder blow-ups \cite[Theorem~1.1]{AS96} in dimensions $n\ge 4$ and isolating both what carries over to higher dimensions and the exact mechanisms that obstruct the hypotheses of the four- and five-dimensional localization proof starting in dimension~$6$.

Throughout, let $M^n$ ($n\ge 4$) be a closed real-analytic nonpositively curved $n$-manifold constructed as in \cite[Theorem~1.1]{AS96} by blowing up a conjugation-closed family of codimension-$2$ fixed-point submanifolds $\bar V_1,\dots,\bar V_N$ in a compact hyperbolic $n$-manifold $H^n/\Gamma'$ intersecting pairwise orthogonally in codimension~$4$. Let $X^n=\widetilde{M}^n$ be the universal cover, $\Gamma=\pi_1(M^n)$, and $p_{\mathrm{cov}}:X^n\to M^n$ the covering projection. By \cite[Theorem~1.1, Proposition~3.4, and Theorem~3.7(iii)]{AS96}, each blown-up preimage $\widehat{V}_j:=\pi^{-1}(\bar V_j)$ ($1\le j\le N$) is a closed embedded totally geodesic hypersurface of $M^n$ (since $\bar V_j=\Fix(\bar\sigma_j)$ is a closed embedded totally geodesic submanifold of $H^n/\Gamma'$), and $M^n$ has strictly negative sectional curvature $K<0$ on $M^n\setminus\bigcup_{j=1}^N \widehat{V}_j$. Partition the wall family in $X^n$ as
\[
  \cW \;=\; \bigsqcup_{j=1}^N \cW_j,
\]
where $\cW_j$ denotes the set of connected components of $p_{\mathrm{cov}}^{-1}(\widehat{V}_j)$. Because each $\widehat{V}_j$ is closed and embedded in $M^n$, the walls in each $\cW_j$ are pairwise disjoint closed convex totally geodesic hypersurfaces in $X^n$, and $\cW$ is locally finite in $X^n$.

\subsection{Proof of Theorem~\ref{thm:higher-dim-as96}\textup{(a)}: $N$-Fold Chamber Reduction (All $n\ge 4$)}

If $N=0$, then $M^n=H^n/\Gamma'$ has a single chamber $C=X^n=\Hy^n$ and the claim is vacuous. Assume $N\ge 1$. Each wall $W\in\cW$ is a closed embedded totally geodesic hypersurface in the Hadamard manifold $X^n$ and therefore separates $X^n$ into two open connected half-spaces $W^+,W^-$ whose closures $\overline{W^\pm}=W^\pm\cup W$ are closed convex subsets of $X^n$. (Indeed, if a geodesic segment $[x,y]$ with $x,y\in W^+$ met $W$, then meeting $W$ tangentially would force $[x,y]\subset W$ by total geodesicity, while crossing $W$ transversely would enter $W^-$ and require a second intersection with $W$ to return to $W^+$, contradicting convexity of $W$.)

For each $0\le j\le N$, let $\mathcal{Y}^{(j)}$ denote the collection of closures $Y=\overline{U}$ of connected components $U$ of $X^n\setminus\bigcup_{r=1}^j\bigcup_{W\in\cW_r} W$ (with $\mathcal{Y}^{(0)}=\{X^n\}$). Every $Y\in\mathcal{Y}^{(j)}$ is an intersection of closed half-spaces $\overline{W^{\varepsilon(W)}}$ ($W\in\bigcup_{r\le j}\cW_r$), hence a closed convex subset of $X^n$ and therefore a proper $\CAT(0)$ space. Moreover, around any point $q\in M^n$, the local configuration of $\bigcup_{r=1}^j \widehat{V}_r$ is diffeomorphic to a finite collection of coordinate hyperplanes in $\R^n$, whose complement in a small coordinate ball has at most $2^N$ connected components; covering the compact manifold $M^n$ by finitely many such balls shows that $M^n\setminus\bigcup_{r=1}^j \widehat{V}_r$ has finitely many connected components. Consequently, each $\mathcal{Y}^{(j)}$ consists of finitely many $\Gamma$-isometry orbits of closed convex subspaces of $X^n$. In particular, if every closed convex chamber $C\in\mathcal{Y}^{(N)}$ belongs to $\CODH$, then $\mathcal{Y}^{(N)}$ belongs \emph{uniformly} to $\CODH$.

We argue by downward induction on $j=N,N-1,\dots,1$ that $\mathcal{Y}^{(j)}\subset\CODH$ uniformly implies $\mathcal{Y}^{(j-1)}\subset\CODH$ uniformly. Fix $Y\in\mathcal{Y}^{(j-1)}$ and set
\[
  \cW_j(Y) \;:=\; \bigl\{W\in\cW_j : W\cap\intr(Y)\neq\emptyset\bigr\}.
\]
For each $W\in\cW_j(Y)$, the intersection $W\cap\intr(Y)$ is nonempty and convex, hence connected, and separates the open convex set $\intr(Y)$ into the two nonempty disjoint open convex sets $\intr(Y)\cap W^+$ and $\intr(Y)\cap W^-$. Let $\cT_j(Y)$ be the dual graph whose vertex set $V(\cT_j(Y))$ consists of the closures $Z_v=\overline{U_v}\in\mathcal{Y}^{(j)}$ of connected components $U_v$ of $\intr(Y)\setminus\bigcup_{W\in\cW_j(Y)} W$, with one edge $e_W$ for each $W\in\cW_j(Y)$ joining the two vertices lying on opposite sides of $W\cap\intr(Y)$. Because $\cW_j(Y)$ is locally finite and pairwise disjoint, every geodesic segment $[x,y]\subset Y$ meets only finitely many walls in $\cW_j(Y)$ and crosses each at most once by half-space convexity. Thus $\cT_j(Y)$ is connected, and removing any edge $e_W$ disconnects $\cT_j(Y)$ into vertices contained in $\overline{W^+}$ and vertices contained in $\overline{W^-}$; hence $\cT_j(Y)$ is a simplicial tree, and $Y=\bigcup_{v\in V(\cT_j(Y))} Z_v$ with closed convex vertex spaces $Z_v\in\mathcal{Y}^{(j)}$.

We verify the geodesic-separation hypothesis of \cite[Theorem~4.4(1)]{Goe26}: let $x\in Z_u$, $y\in Z_w$, and $v\in[u,w]_{\cT_j(Y)}$. If $v\in\{u,w\}$ then $x\in Z_v$ or $y\in Z_v$ immediately. Otherwise let $e_{W_1},e_{W_2}$ be the two distinct edges of $[u,w]_{\cT_j(Y)}$ incident to $v$, oriented so that $Z_u\subset\overline{W_1^-}$, $Z_v\subset\overline{W_1^+}\cap\overline{W_2^-}$, and $Z_w\subset\overline{W_2^+}$. Since $W_1,W_2\in\cW_j(Y)$ are disjoint, $\overline{W_1^-}\cap\overline{W_2^+}=\emptyset$. Parametrizing $\gamma=[x,y]\subset Y$ on $[0,1]$, set $t_1:=\sup\{t\in[0,1] : \gamma(t)\in\overline{W_1^-}\}$ and $t_2:=\inf\{t\in[0,1] : \gamma(t)\in\overline{W_2^+}\}$. Because $x\in\overline{W_1^-}$, $y\in\overline{W_2^+}$, and $\overline{W_1^-}\cap\overline{W_2^+}=\emptyset$, we have $0\le t_1<t_2\le 1$, $\gamma(t_1)\in W_1$, $\gamma(t_2)\in W_2$, and $\gamma((t_1,t_2))\subset W_1^+\cap W_2^-$. Now let $W_3\in\cW_j(Y)\setminus\{W_1,W_2\}$ be any third wall, and let $W_3^\varepsilon$ be the open half-space of $W_3$ containing the open chamber $U_v=\intr(Z_v)$. Because $W_1$ and $W_2$ are connected, disjoint from $W_3$, and meet $\overline{U_v}=Z_v\subset\overline{W_3^\varepsilon}$ along $W_1\cap\intr(Y)$ and $W_2\cap\intr(Y)$ (as $e_{W_1},e_{W_2}$ are incident to $v$), both $W_1$ and $W_2$ lie entirely in $W_3^\varepsilon$. In particular, the crossing points $\gamma(t_1)\in W_1$ and $\gamma(t_2)\in W_2$ both lie in $W_3^\varepsilon$; by convexity of the half-space $W_3^\varepsilon$, the entire intervening segment $\gamma([t_1,t_2])$ lies in $W_3^\varepsilon$. Hence every point $q\in\gamma((t_1,t_2))\subset Y$ belongs to the open set $W_1^+\cap W_2^-\cap\bigcap_{W_3\in\cW_j(Y)\setminus\{W_1,W_2\}} W_3^\varepsilon$ (by local finiteness of $\cW_j(Y)$, $q$ stays at positive distance from $\bigcup_{W\in\cW_j(Y)} W$). Since $Y=\overline{\intr(Y)}$, every neighborhood of $q$ meets $\intr(Y)\cap W_1^+\cap W_2^-\cap\bigcap_{W_3} W_3^\varepsilon=U_v$, so $q\in\overline{U_v}=Z_v$. Therefore $\gamma([t_1,t_2])\subset Z_v$, giving $[x,y]_Y\cap Z_v\neq\emptyset$.

By \cite[Theorem~4.4(1)]{Goe26}, $Y\in\CODH$. Because $\mathcal{Y}^{(j-1)}$ has finitely many $\Gamma$-orbits, $\mathcal{Y}^{(j-1)}$ belongs uniformly to $\CODH$. After $N$ steps, $\mathcal{Y}^{(0)}=\{X^n\}\subset\CODH$, proving Theorem~\ref{thm:higher-dim-as96}\textup{(a)}. \qed

\subsection{Proof of Theorem~\ref{thm:higher-dim-as96}\textup{(b)}: Exponential Naive Overlap Trap and Hierarchical Multiplicity-$1$ Bound in Dimension~$6$}

Now set $n=6$. By \cite[Theorem~1.1]{AS96} (with the explicit Poincar\'e-series construction in \cite[\S7~(7.3) and Lemma~7.6]{AS96}), each wall $W\in\cW$ lifts a flat $\R P^1$-bundle $\widehat{V}_j\to\bar V_j^*$ and therefore splits isometrically as $W\cong Q_W^4\times\R_W$, where $Q_W^4=\widetilde{\bar V_j^*}$ is the universal cover of the closed real-analytic nonpositively curved $4$-manifold $\bar V_j^*$. Write $\cW^{(1)}:=\cW$ for the codimension-$1$ walls and
\[
  \cW^{(2)} \;:=\; \bigl\{W_I:=W_1\cap W_2 : I=\{W_1,W_2\}\subset\cW^{(1)},\; W_1\neq W_2,\; W_1\cap W_2\neq\emptyset\bigr\}
\]
for the codimension-$2$ wall intersections. By \cite[Theorem~1.1]{AS96}, each $W_I=W_1\cap W_2\in\cW^{(2)}$ lifts a flat $(\R P^1)^2$-bundle over the closed real-analytic nonpositively curved surface $\bar V_{i_1 i_2}^*$ (the real blow-up of the closed hyperbolic surface $\Sigma_{i_1 i_2}=\bar V_{i_1}\cap\bar V_{i_2}$ at the finite set of triple intersection points $\Sigma_{i_1 i_2}\cap\bigcup_{k\neq i_1,i_2}\bar V_k$) whose fiber over every regular point of $\bar V_{i_1 i_2}^*$ is a square flat $2$-torus $\pi^{-1}(q)\cong(\R/L\Z)^2$. Since $\pi|_{\widehat{V}_{i_a}}$ factors through $\hat\pi_{(\{i_a\})}$, each individual wall fiber $F_a(x)\cong\R P^1$ ($a=1,2$) maps to $\{\pi(x)\}$ and therefore lies inside the flat $2$-torus fiber (over the dense open set of regular points, hence everywhere by continuity); in \cite[Theorem~1.1]{AS96} (where fibers are $\#I$-fold products of $\R P^1$'s of equal lengths, constructed explicitly via Poincar\'e series in \cite[Theorem~3.7(iii), \S7~(7.3), and Lemma~7.6]{AS96}), every $\R P^1$-fiber of $\widehat{V}_{i_a}$ has the same constant length $L$ as the $\R P^1$-factors of $\widehat{V}_{i_1}\cap\widehat{V}_{i_2}$, so $F_1(x)$ and $F_2(x)$ (distinct since $P_{X^6}(\R_{W_1})=W_1\neq W_2$ as $K<0$ off $\bigcup\cW$) are distinct closed geodesics of minimal length $L$ in the square flat $2$-torus $(\R/L\Z)^2$ and are therefore its two orthogonal coordinate circles. Lifting to $X^6$ yields the isometric splitting
\[
  W_I \;\cong\; Q_I^2\times\R_I^2, \qquad \R_I^2 \;=\; \R_{W_1}\oplus\R_{W_2}\quad(\text{orthogonal}),
\]
where $Q_I^2=\widetilde{\bar V_{i_1 i_2}^*}$ is a nonflat real-analytic Hadamard surface (since every closed hyperbolic surface $\Sigma_{i_1 i_2}$, orientable or non-orientable, satisfies $\chi(\Sigma_{i_1 i_2})\le -1$, so $\chi(\bar V_{i_1 i_2}^*)=\chi(\Sigma_{i_1 i_2})-|\text{blown-up points}|<0$). Because $K<0$ on the nonempty open set $X^6\setminus\bigcup\cW$, no $\R$-factor splits off $X^6$; hence $P_{X^6}(\R_W)=W$ for every $W\in\cW^{(1)}$ (as $\dim W=5$), and the exact same Sandwich-Lemma argument as in Proposition~\ref{prop:wall-ortho-no-triple}\textup{(2)} gives $W_1\perp W_2$ and $\pi_{W_1}(W_2)=W_1\cap W_2$ for all intersecting $W_1,W_2\in\cW^{(1)}$. Whenever three distinct walls $W_1,W_2,W_3\in\cW^{(1)}$ intersect, their intersection is a $3$-flat $W_1\cap W_2\cap W_3\cong\R_{W_1}\times\R_{W_2}\times\R_{W_3}$ with mutually orthogonal singular lines $\R_{W_a}$ and unit wall normals $\nu_a$ ($a=1,2,3$), giving the orthogonal decomposition
\begin{equation}\label{eq:dim6-tangent-decomp}
  T_p X^6 \;=\; \R_{W_1}\oplus\R_{W_2}\oplus\R_{W_3}\oplus\R\nu_1\oplus\R\nu_2\oplus\R\nu_3 \qquad (p\in W_1\cap W_2\cap W_3).
\end{equation}
No four distinct walls in $\cW^{(1)}$ intersect, because lifts in the same $\cW_j$ are disjoint and four pairwise orthogonal codimension-$2$ fixed-point sets in $H^6/\Gamma'$ would require $4\cdot 2=8>6$ normal dimensions.

To state both the naive overlap failure and its hierarchical repair precisely, let $(U,d_U)$ be a finite nonempty pseudometric space with $|U|\le\exp(C_{\mathrm{card}} R^\beta)$, $\psi:U\to X^6$ a $1$-Lipschitz map with $Y:=\psi(U)$ and $\diam_{X^6}(Y)\le\Delta\in[D(R)R, C_1 R^\beta]$, $p\in Y$, and $A_m$ a radial band with $L_m=mR\ge\frac{\Delta}{10}$, $u_m:=L_m-0.08\Delta$, $r_a:=L_m-0.04\Delta$, $r_b:=L_m-0.01\Delta$, and $h:=r_b-r_a=0.03\Delta$. For each wall $W\in\cW^{(1)}$ let $z_W:=\pr_{\R_W}\circ\pi_W:X^6\to\R_W$, and for each codimension-$2$ stratum $W_I=W_1\cap W_2\in\cW^{(2)}$ choose the additive normalization of $\mathbf{z}_{W_I}:=(\pr_{\R_{W_1}},\pr_{\R_{W_2}})\circ\pi_{W_I}:X^6\to\R_I^2$ compatibly with $(z_{W_1},z_{W_2})$ so that $(\mathbf{z}_{W_I}(w))_a=z_{W_a}(w)$ ($a=1,2$) for every $w\in W_I$. Given threshold parameters $0<\epsilon_2\le\frac{1}{8}\epsilon_1\le\frac{1}{8}$, define for each codimension-$1$ wall $W\in\cW^{(1)}$ the set
\begin{align*}
  S_W \;:=\; \Bigl\{x\in B_m(Y;p) :\;& d_{X^6}(\Pi^p_{r_a}(x),W)\le 5R,\; d_{X^6}(\Pi^p_{r_b}(x),W)\le 5R,\\
  &\;|z_W(\Pi^p_{r_b}(x))-z_W(\Pi^p_{r_a}(x))|\ge\bigl(1-\tfrac{\epsilon_1}{2}\bigr)h\Bigr\},
\end{align*}
for each codimension-$2$ stratum $W_I\in\cW^{(2)}$ define the \emph{naive} stratum set (dropping single-wall exclusion)
\begin{align*}
  S_{W_I}^{\mathrm{naive}} \;:=\; \Bigl\{x\in B_m(Y;p) :\;& d_{X^6}(\Pi^p_{r_a}(x),W_I)\le 5R,\; d_{X^6}(\Pi^p_{r_b}(x),W_I)\le 5R,\\
  &\;\|\mathbf{z}_{W_I}(\Pi^p_{r_b}(x))-\mathbf{z}_{W_I}(\Pi^p_{r_a}(x))\|\ge\bigl(1-\tfrac{\epsilon_2}{2}\bigr)h\Bigr\},
\end{align*}
and define the \emph{hierarchically excluded} codimension-$2$ stratum set
\[
  S_{W_I} \;:=\; S_{W_I}^{\mathrm{naive}}\setminus\bigcup_{W\in\cW^{(1)}} S_W.
\]

\medskip\noindent\textbf{Part 1: Explicit $\exp(cR)$ naive overlap trap at a bad radial point in dimension~$6$.}
Suppose $M^6$ contains a triple wall intersection $p_0\in W_1\cap W_2\cap W_3$ (such manifolds exist by \cite[Theorem~1.2]{AS96} for $n=2k=6$). Consider the codimension-$2$ stratum $W_{13}:=W_1\cap W_3\cong Q_{13}^2\times\R_{W_1}\times\R_{W_3}$, and write $p_0=(q_0,0,0)$. The triple intersection $W_1\cap W_2\cap W_3$ meets $W_{13}$ in $c_2\times\R_{W_1}\times\R_{W_3}$, where $c_2\subset Q_{13}^2$ is a complete geodesic covering an embedded exceptional circle $\R P^1\subset\bar V_{13}^*$. Because $\bar V_{13}^*$ is a closed real-analytic nonpositively curved surface with $\chi(\bar V_{13}^*)\le\chi(\Sigma_{13})-1\le -2<0$, the finite-index subgroup $\Stab_\Gamma^0(W_{13}):=\Stab_\Gamma(W_1)\cap\Stab_\Gamma(W_3)\le\Stab_\Gamma(W_{13})$ induces a discrete cocompact group $\bar\Gamma_{13}\le\Isom(Q_{13}^2)$ (adjusting by its full-rank translation lattice in $\R_{W_1}\oplus\R_{W_3}$ exactly as in Proposition~\ref{prop:q3-isolated-flats}\textup{(1)}) that is non-elementary word-hyperbolic with exponential orbit growth: there exist $c_0,h_0>0$ such that $\#\{g\in\bar\Gamma_{13} : d_{Q_{13}^2}(q_0,gq_0)\le R\}\ge c_0 e^{h_0 R}$ for all $R\ge 1$. On the other hand, $H:=\Stab_{\bar\Gamma_{13}}(c_2)\cong\Z$ acts on $c_2$ by translations of minimal positive step $L_2>0$, so each left coset $gH$ contains at most $\frac{2R}{L_2}+1$ elements with $d_{Q_{13}^2}(q_0,gq_0)\le R$. Hence at least
\[
  M(R) \;\ge\; \frac{c_0 e^{h_0 R}}{(2R/L_2)+1} \;\ge\; c_1 e^{cR} \qquad \bigl(c:=\tfrac{1}{2}h_0>0\bigr)
\]
distinct geodesics $g_k c_2$ ($k=1,\dots,M(R)$, $g_k\in\Stab_\Gamma^0(W_{13})$) meet the closed ball $\overline{B}_{Q_{13}^2}(q_0,R)$. Each yields a distinct crossing wall $W_2^{(k)}:=g_k W_2$ and a distinct codimension-$2$ stratum $W_{12}^{(k)}:=W_1\cap W_2^{(k)}\in\cW^{(2)}$ (distinguished by $W_{12}^{(k)}\cap W_3=(g_k c_2)\times\R_{W_1}\times\R_{W_3}$).

We now realize an explicit admissible finite subset $Y\subset W_{13}\subset X^6$ (with parameters $\beta=2$, $C_1=1$, $C_{\mathrm{card}}=1$, $U=Y$, $d_U=d_{X^6}|_Y$, and $\psi=\mathrm{id}_Y$) and a bad radial point $x\in B_m(Y;p)$ that belongs simultaneously to $S_{W_{12}^{(k)}}^{\mathrm{naive}}$ for all $k=1,\dots,M(R)$. For all sufficiently large $R$, set $m:=\lceil D(R)\rceil$, $L:=mR$, and $\Delta:=2L\in[D(R)R, R^2]$; then $L_m=L=\frac{1}{2}\Delta\ge\frac{1}{10}\Delta$, $u_m=L-0.08\Delta=0.84L$, $r_a=0.92L$, and $r_b=0.98L$. Put
\[
  p \;:=\; (q_0,0,0), \qquad x \;:=\; (q_0,L,0) \;\in\; W_{13},
\]
so $d_{X^6}(p,x)=L=mR$ ($x\in A_m$) and the radial geodesic $[p,x]$ is the pure-$\R_{W_1}$ segment $\gamma(t)=(q_0,t,0)$ ($t\in[0,L]$). By proper cocompact action of $\bar\Gamma_{13}$ on $Q_{13}^2$, there exists $C_Q\ge 1$ such that every closed ball of radius $2\varepsilon(R)R$ in $Q_{13}^2$ contains at most $\exp(C_Q(2\varepsilon(R)R+1))$ points of the orbit $\bar\Gamma_{13}\cdot q_0$. Choosing a maximal $(2\varepsilon(R)R)$-separated subset of $((\bar\Gamma_{13}\cdot q_0)\cap\overline{B}_{Q_{13}^2}(q_0,R))\setminus\{q_0\}$ yields at least
\[
  c_0\exp\!\bigl(h_0 R-C_Q(2\varepsilon(R)R+1)\bigr)-1 \;=\; c_0\exp\!\bigl(h_0 R-O(R/(\log R)^2)\bigr)-1 \;>\; M_0(R)
\]
points for all large $R$; keep $K_0:=\lfloor M_0(R)\rfloor+1$ of them, labeled $q_1,\dots,q_{K_0}$, with $0<d_i:=d_{Q_{13}^2}(q_i,q_0)\le R$ and $d_{Q_{13}^2}(q_i,q_j)>2\varepsilon(R)R$ ($i\neq j$). For each $1\le i\le K_0$, let $\sigma_i:[0,\infty)\to Q_{13}^2$ be a unit-speed geodesic ray from $q_0=\sigma_i(0)$ through $q_i=\sigma_i(d_i)$, and set (noting $u_m=0.84L>R\ge d_i>0$ for large $R$)
\[
  w_i \;:=\; \bigl(q_i,\;\sqrt{u_m^2-d_i^2},\;0\bigr),
  \qquad
  y_i \;:=\; \left(\sigma_i\!\left(\frac{L}{u_m}d_i\right),\;\frac{L}{u_m}\sqrt{u_m^2-d_i^2},\;0\right) \;\in\; W_{13}.
\]
Because $d_i>0$ and the $q_i$ are pairwise distinct, the points $p,x,y_1,\dots,y_{K_0}$ are pairwise distinct, so $Y:=\{p,x,y_1,\dots,y_{K_0}\}$ satisfies $|Y|=K_0+2\le\exp(R^2)$ for large $R$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $d_{X^6}(p,y_i)=L$ for every $i$, so $\diam_{X^6}(Y)\le 2L=\Delta$, and $\Pi^p_{u_m}(y_i)=w_i$.
\item Using $1-\sqrt{1-s}\le s$ for $s\in[0,1]$, the product metric on $W_{13}$ gives
\begin{align*}
  d_{X^6}(x,y_i)
  &\;=\; \sqrt{\left(\frac{L}{u_m}d_i\right)^2+L^2\left(1-\sqrt{1-\frac{d_i^2}{u_m^2}}\right)^2}\\
  &\;\le\; \frac{L}{u_m}\sqrt{R^2+\frac{R^4}{u_m^2}}
  \;=\; \frac{1}{0.84}\sqrt{1+\frac{R^2}{u_m^2}}\,R
  \;<\; 2R \;<\; 4R
\end{align*}
for all large $R$, so $\{y_1,\dots,y_{K_0}\}\subseteq B_{X^6}(x,4R)\cap Y$.
\item For $i\neq j$, $d_{X^6}(w_i,w_j)\ge d_{Q_{13}^2}(q_i,q_j)>2\varepsilon(R)R$, so no closed ball of radius $\varepsilon(R)R$ contains two points $w_i,w_j$; hence $\mathcal{N}_{\varepsilon(R)R}(\Pi^p_{u_m}(B_{X^6}(x,4R)\cap Y))\ge K_0>M_0(R)$, proving $x\in B_m(Y;p)$.
\item For every $k\in\{1,\dots,M(R)\}$ and every $t\in[r_a,r_b]$,
\[
  d_{X^6}\bigl(\gamma(t),\,W_{12}^{(k)}\bigr)
  \;\le\; d_{X^6}\bigl(\gamma(t),\,W_{12}^{(k)}\cap W_3\bigr)
  \;=\; d_{Q_{13}^2}(q_0,\,g_k c_2) \;\le\; R \;\le\; 5R,
\]
and because both $\gamma(t)=(q_0,t,0)$ and $W_{12}^{(k)}=(W_{12}^{(k)}\cap Q_{W_1}^4)\times\R_{W_1}$ lie in the metric product $W_1=Q_{W_1}^4\times\R_{W_1}$, nearest-point projection $\pi_{W_{12}^{(k)}}(\gamma(t))$ preserves the $\R_{W_1}$-coordinate $t$ identically while keeping the $\R_{W_2^{(k)}}$-coordinate constant, giving
\[
  \bigl\|\mathbf{z}_{W_{12}^{(k)}}(\Pi^p_{r_b}(x))-\mathbf{z}_{W_{12}^{(k)}}(\Pi^p_{r_a}(x))\bigr\|_{\R^2}
  \;=\; r_b-r_a \;=\; h.
\]
\end{enumerate}
Hence the bad point $x\in B_m(Y;p)$ belongs to $S_{W_{12}^{(k)}}^{\mathrm{naive}}$---and therefore to $N_{2R}^U(\psi^{-1}(S_{W_{12}^{(k)}}^{\mathrm{naive}}))$---for all $M(R)\ge c_1 e^{cR}$ distinct codimension-$2$ strata $W_{12}^{(k)}$, producing exponential overlap multiplicity that defeats the bounded-overlap pigeonholing step for the full indexed naive family.

\medskip\noindent\textbf{Part 2: Irreducibility of $4$-dimensional wall bases and no-perpendicular-flat-half-plane collapse (without curvature estimates beyond \cite[Theorem~1.1]{AS96}).}
To repair this trap via hierarchical thresholds without invoking any curvature estimates beyond \cite[Theorem~1.1]{AS96}, we first establish irreducibility and rank~$1$ of every $4$-dimensional wall base $Q_W^4$.

\begin{lemma}[Irreducibility and rank~$1$ of $4$-dimensional wall bases in dim~$6$]\label{lem:as96-q4-irred}
For every wall $W\cong Q_W^4\times\R_W\in\cW^{(1)}$ of a six-dimensional Abresch--Schroeder manifold $M^6$ from \cite[Theorem~1.1]{AS96}, the universal cover $Q_W^4=\widetilde{\bar V_j^*}$ is irreducible and has geometric rank~$1$.
\end{lemma}

\begin{proof}
Write $\bar V$ for the connected component of $\bar V_j\subset H^6/\Gamma'$ covered by $W$, $\bar V^*$ for its blow-up, $\pi_j:\bar V^*\to\bar V$ for the blow-down map, $\Gamma^*:=\pi_1(\bar V^*)$, and $\Lambda:=\pi_1(\bar V)\le\Isom(\Hy^4)$. If $\bar V$ meets no other $\bar V_{j'}$, then $\bar V^*=\bar V$ is a closed hyperbolic $4$-manifold, so $\Gamma^*=\Lambda$ is word-hyperbolic and $Q_W^4$ contains no $2$-flats, hence is irreducible of rank~$1$.

Assume now that $\bar V$ intersects other fixed-point submanifolds along a nonempty finite union $Z:=\bigcup_{r=1}^m\Sigma_r$ ($m\ge 1$) of closed totally geodesic hyperbolic surfaces $\Sigma_r\subset\bar V$ meeting pairwise orthogonally in finite point sets $P_{rs}=\Sigma_r\cap\Sigma_s$ with no triple intersections ($\operatorname{codim}=6>4$). Put $E:=\pi_j^{-1}(Z)=\bigcup_{r=1}^m E_r\subset\bar V^*$, where each $E_r:=\pi_j^{-1}(\Sigma_r)$ is a closed totally geodesic hypersurface of $\bar V^*$ (being the projection of $\widehat{V}_j\cap\widehat{V}_{j'}$ under the flat $\R P^1$-bundle submersion $\widehat{V}_j\to\bar V^*$) that fibers as a locally trivial $\R P^1$-bundle over the point-blow-up $\Sigma_r^*$ of $\Sigma_r$ at $\bigcup_{s\neq r} P_{rs}$.

Suppose for contradiction that $Q_W^4$ either has geometric rank $\ge 2$ or is reducible.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{No irreducible higher-rank symmetric space in dimension~$4$:} By Ballmann's Rank Rigidity Theorem \cite{Bal85}, if $Q_W^4$ were irreducible of rank $\ge 2$, it would be an irreducible Riemannian symmetric space of noncompact type of rank $\ge 2$ and dimension~$4$. No such space exists (every irreducible higher-rank symmetric space of noncompact type has dimension $\ge 5$, the smallest being $\mathrm{SL}_3(\R)/\SO(3)$). Hence $Q_W^4$ must split isometrically as a nontrivial product $A\times B$.
\item \emph{No Euclidean factor ($\chi(\bar V^*)>0$):} Because $\pi_j$ restricts to a diffeomorphism $\bar V^*\setminus E\xrightarrow{\sim}\bar V\setminus Z$ between complements of compact triangulable (smooth normal-crossing) subsets, additivity of compactly supported Euler characteristic yields $\chi(\bar V^*)-\chi(E)=\chi_c(\bar V^*\setminus E)=\chi_c(\bar V\setminus Z)=\chi(\bar V)-\chi(Z)$. Since $E_r$ is an $\R P^1$-bundle over a compact surface, $\chi(E_r)=0$; each pairwise intersection $E_r\cap E_s=\pi_j^{-1}(P_{rs})$ is a finite union of $2$-tori $(\R P^1)^2$, so $\chi(E_r\cap E_s)=0$; and triple intersections are empty, giving $\chi(E)=0$. Meanwhile, every closed hyperbolic surface (orientable or non-orientable) has $\chi(\Sigma_r)\le -1$, so $\chi(Z)=\sum_{r=1}^m\chi(\Sigma_r)-\sum_{r<s}|P_{rs}|<0$. Passing to the orientation double cover of $\bar V$ if needed, the $4$-dimensional Chern--Gauss--Bonnet theorem for constant curvature $-1$ gives $\chi(\bar V)>0$. Thus $\chi(\bar V^*)=\chi(\bar V)-\chi(Z)>0$. If $Q_W^4$ split off a Euclidean factor $\R^k$ ($k\ge 1$), then by \cite[Main Theorem]{Ebe83}, the unique maximal abelian normal subgroup $A\trianglelefteq\Gamma^*$ has rank~$k$; as in Proposition~\ref{prop:q3-isolated-flats}\textup{(1)}, normality and cocompactness force $\Min_{Q_W^4}(A)=Q_W^4$, so by the Flat Torus Theorem \cite[Theorem~II.7.1(4)--(5)]{BH99} a finite-index subgroup $\Gamma_0=H_0\times A\le\Gamma^*$ preserves $Q_W^4=Y^{4-k}\times\R^k$ with $A\cong\Z^k$ acting trivially on $Y^{4-k}$ and cocompactly by translations on $\R^k$; since $\Gamma_0$ centralizes $A$, every element of $\Gamma_0$ acts by a pure translation on $\R^k$, so the coordinate vector fields of $\R^k$ descend to $k\ge 1$ nowhere-vanishing global parallel vector fields on the finite cover $Q_W^4/\Gamma_0$, forcing $\chi(Q_W^4/\Gamma_0)=0$ and hence $\chi(\bar V^*)=0$, a contradiction.
\item \emph{Elimination of $Q_W^4=Q_1^2\times Q_2^2$ ($Q_1^2,Q_2^2$ nonflat real-analytic Hadamard surfaces):} Pass to the index-$\le 2$ subgroup $\Gamma_0^*\le\Gamma^*$ preserving the two de Rham factors, so $\Gamma_0^*\le\Isom(Q_1^2)\times\Isom(Q_2^2)$. Because $\pi_j$ is a diffeomorphism off the codimension-$2$ set $Z\subset\bar V$, $(\pi_j)_*:\Gamma^*\twoheadrightarrow\Lambda$ is surjective, so $\Lambda_0:=(\pi_j)_*(\Gamma_0^*)$ has finite index in $\Lambda$ and is a torsion-free non-elementary word-hyperbolic group. Put $G_a:=\overline{\pr_a(\Gamma_0^*)}\le\Isom(Q_a^2)$ ($a=1,2$). Since $G_1\times G_2$ acts properly on $Q_1^2\times Q_2^2$ and $\Gamma_0^*$ acts cocompactly, $\Gamma_0^*$ is a uniform lattice in $G_1\times G_2$; hence $G_1\times G_2$, $G_1$, $G_2$, and their open identity components $G_a^0$ are unimodular Lie groups, and $G_a$ acts cocompactly on $Q_a^2$. For each $a\in\{1,2\}$, $\dim G_a^0\le\dim\Isom(Q_a^2)\le 3$:
\begin{itemize}[leftmargin=1.5em]
\item If $\dim G_a^0=1$: $G_a^0\cong\SO(2)$ is impossible (its unique Cartan fixed point would be fixed by $G_a$, contradicting cocompactness), while if $G_a^0\cong\R$ with generating Killing field $X_a$, every $g\in G_a$ satisfies $g_* X_a=\chi(g)X_a$ with $|\chi(g)|=|\det\operatorname{Ad}(g)|=\Delta_{G_a}(g)^{\pm 1}=1$ by unimodularity of $G_a$; thus $\|X_a\|^2$ is $G_a$-invariant, hence bounded and convex on $Q_a^2$, hence constant, forcing $X_a$ parallel and $Q_a^2$ flat, contradiction.
\item If $\dim G_a^0=2$: if $G_a^0$ is non-abelian, then its Lie algebra is the unique non-abelian $2$-dimensional Lie algebra, which is non-unimodular, contradicting unimodularity of $G_a^0$. If $G_a^0$ is abelian, then $G_a^0$ is isomorphic to $T^2$, $S^1\times\R$, or $\R^2$. Any nontrivial compact circle subgroup $K\cong S^1\le G_a^0$ fixes a point $p_0\in Q_a^2$ by Cartan's fixed-point theorem; because the isotropy representation on the $2$-plane $T_{p_0} Q_a^2$ is faithful, $K$ acts by nontrivial rotations about $p_0$, so $p_0$ is the unique fixed point of $K$ in $Q_a^2$. Commutativity of $G_a^0$ then forces all of $G_a^0$ to fix $p_0$, embedding the connected $2$-dimensional group $G_a^0$ into the $1$-dimensional isotropy group $\SO(2)$, impossible. Thus $G_a^0\cong\R^2$ contains no nontrivial compact subgroup; since point stabilizers in $\Isom(Q_a^2)$ are compact, $G_a^0\cong\R^2$ acts freely and properly on $Q_a^2$. Hence its orbits are both open (by invariance of domain) and closed (by properness), so by connectedness $G_a^0\cong\R^2$ acts simply transitively on $Q_a^2$, making the Riemannian metric on $Q_a^2$ translation-invariant and therefore flat, contradicting nonflatness of $Q_a^2$.
\end{itemize}
Thus for each $a\in\{1,2\}$, either $\dim G_a^0=0$ ($G_a$ is discrete) or $\dim G_a^0=3$ ($Q_a^2$ has maximal isometry dimension, hence constant negative curvature, so $Q_a^2\cong\Hy^2$ up to scaling and $G_a^0\cong\mathrm{PSL}_2(\R)$). Moreover, one cannot be discrete while the other is $\mathrm{PSL}_2(\R)$: if $G_2$ is discrete, properness of $G_2\curvearrowright Q_2^2$ forces $\Gamma_1:=\ker(\pr_2)$ to act cocompactly on $Q_1^2$ as a discrete normal subgroup of $G_1$, so the connected group $G_1^0\cong\mathrm{PSL}_2(\R)$ centralizes $\Gamma_1$, forcing $\Gamma_1=\{1\}$, contradiction. This leaves two subcases:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Subcase 3a (both $G_1,G_2$ nondiscrete):} Then $Q_1^2\cong\Hy^2$, $Q_2^2\cong\Hy^2$ (up to scaling), and $\Gamma_{00}^*:=\Gamma_0^*\cap(G_1^0\times G_2^0)$ (of index $\le 4$ in $\Gamma_0^*$) has dense projections to both factors of $\mathrm{PSL}_2(\R)\times\mathrm{PSL}_2(\R)$, hence is an irreducible uniform lattice in a center-free semisimple Lie group of real rank~$2$. By Margulis's Normal Subgroup Theorem \cite[Theorem~IV.4.9]{Mar91}, every normal subgroup of $\Gamma_{00}^*$ is finite or of finite index. Since $(\pi_j)_*(\Gamma_{00}^*)$ has finite index in $\Lambda$ (hence is infinite) and $\Gamma_{00}^*$ is torsion-free, $(\pi_j)_*|_{\Gamma_{00}^*}$ is an isomorphism onto a torsion-free word-hyperbolic group, contradicting that $\Gamma_{00}^*$ acts geometrically on $\Hy^2\times\Hy^2$.
\item \emph{Subcase 3b (both $G_1,G_2$ discrete):} Then $\Gamma_1:=\ker(\pr_2)$ and $\Gamma_2:=\ker(\pr_1)$ act properly and cocompactly on $Q_1^2$ and $Q_2^2$, respectively, so $\Gamma_1\times\Gamma_2$ has finite index in $\Gamma_0^*$. Putting $\phi:=(\pi_j)_*|_{\Gamma_1\times\Gamma_2}:\Gamma_1\times\Gamma_2\twoheadrightarrow\Lambda_1$ ($[\Lambda:\Lambda_1]<\infty$), the commuting images $\phi(\Gamma_1)$ and $\phi(\Gamma_2)$ in the torsion-free non-elementary hyperbolic group $\Lambda_1$ cannot both be nontrivial (every nontrivial element of $\Lambda_1$ has cyclic centralizer); hence one factor lies in $\ker\phi$ and the other maps onto $\Lambda_1$.

Now let $U_1\subset Q_1^2\times Q_2^2$ be a connected lift of the closed totally geodesic hypersurface $E_1=\pi_j^{-1}(\Sigma_1)\subset\bar V^*$, and let $\nu=(v_1,v_2)\in T_q Q_1^2\oplus T_q Q_2^2$ be a unit normal to $U_1$ at $q\in U_1$. If both $v_1\neq 0$ and $v_2\neq 0$ on a nonempty open set $O\subset U_1$, choose at each $q\in O$ a unit vector $w_1\in T_q Q_1^2\cap v_1^\perp$ and $u:=(\|v_2\|\frac{v_1}{\|v_1\|},-\|v_1\|\frac{v_2}{\|v_2\|})\in\nu^\perp=T_q U_1$. Total geodesicity of $U_1$ forces $R(u,w_1)w_1\in\nu^\perp$, so
\[
  0 \;=\; \langle R(u,w_1)w_1,\nu\rangle \;=\; \pm K_{Q_1^2}(\pr_1(q))\,\|v_1\|\|v_2\|,
\]
giving $K_{Q_1^2}\equiv 0$ on $\pr_1(O)$. Since $\ker(d\pr_1|_{T_q U_1})=\{0\}\times v_2^\perp$ is $1$-dimensional, $d\pr_1|_{T_q U_1}$ is surjective, so $\pr_1(O)$ has nonempty interior in $Q_1^2$; real-analyticity forces $K_{Q_1^2}\equiv 0$ globally, contradicting nonflatness of $Q_1^2$. By continuity of $\nu$ on the connected hypersurface $U_1$, either $v_1\equiv 0$ or $v_2\equiv 0$, so without loss of generality $U_1=Q_1^2\times c_2$ for a complete geodesic $c_2\subset Q_2^2$.

Then $\Gamma_1\times\{1\}\le\Stab_{\Gamma^*}(U_1)$, and up to conjugation $(\pi_j)_*(\Stab_{\Gamma^*}(U_1))=(\pi_j|_{E_1})_*(\pi_1(E_1))\le\pi_1(\Sigma_1)\le\Lambda$. Since $\pi_1(\Sigma_1)$ preserves a hyperbolic $2$-plane $\Hy^2\subset\Hy^4$, it has infinite index in $\Lambda$, so $\phi(\Gamma_1)\neq\Lambda_1$; hence $\phi(\Gamma_1)=\{1\}$ and $\phi(\Gamma_2)=\Lambda_1$. Because $\Gamma_2$ is torsion-free, $\Stab_{\Gamma_2}(c_2)$ acts freely and properly by translations on $c_2\cong\R$ and is therefore cyclic. Thus $\phi(\Stab_{\Gamma_1\times\Gamma_2}(U_1))=\phi(\Gamma_1\times\Stab_{\Gamma_2}(c_2))=\phi(\Stab_{\Gamma_2}(c_2))$ is cyclic, making $(\pi_j|_{E_1})_*(\pi_1(E_1))$ virtually cyclic (as $[\Stab_{\Gamma^*}(U_1):\Stab_{\Gamma_1\times\Gamma_2}(U_1)]<\infty$). However, $\pi_j|_{E_1}:E_1\to\Sigma_1$ factors as the $\R P^1$-bundle projection $E_1\to\Sigma_1^*$ ($\pi_1$-surjective since $\R P^1$ is path-connected) followed by the point-blow-down $\Sigma_1^*\to\Sigma_1$ ($\pi_1$-surjective since the blown-up set has codimension~$2$), so $(\pi_j|_{E_1})_*(\pi_1(E_1))=\pi_1(\Sigma_1)$ is a closed hyperbolic surface group, contradiction.
\end{itemize}
\end{enumerate}
Hence $Q_W^4$ is irreducible of geometric rank~$1$.
\end{proof}

\begin{lemma}[No perpendicular flat half-planes along full-support flat directions in dim~$6$]\label{lem:dim6-no-perp}
Let $M^6$ be a six-dimensional Abresch--Schroeder manifold from \cite[Theorem~1.1]{AS96}.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item For every codimension-$1$ wall $W\cong Q_W^4\times\R_W\in\cW^{(1)}$, no singular geodesic line $\eta=\{q\}\times\R_W\subset W$ bounds a Euclidean flat half-plane $\R\times[0,\infty)$ leaving $W$ perpendicularly.
\item For every codimension-$2$ stratum $W_I=W_1\cap W_2\cong Q_I^2\times\R_I^2\in\cW^{(2)}$, every base point $v_0\in\R_I^2$, and every unit vector $v=\alpha_1 e_{W_1}+\alpha_2 e_{W_2}\in S^1(\R_I^2)$ with $\alpha_1\neq 0$ and $\alpha_2\neq 0$, no geodesic line $\eta=\{q\}\times(v_0+\R v)\subset W_I$ bounds a Euclidean flat half-plane $\R\times[0,\infty)$ leaving $W_I$ perpendicularly in a normal direction $u\in N_p W_I\setminus\{0\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
In both parts, by our real-analytic flat-extension property in Section~\ref{sec:prelim} (taking $v=e_W$ in~\textup{(1)}), any perpendicular flat half-plane along $\eta$ extends to a complete totally geodesic $2$-flat $F=\exp_p(\operatorname{span}(v,u))\subset X^6$ containing $\eta$ with $u\perp T_p W$ (resp.\ $u\perp T_p W_I$). Because $K<0$ strictly on the open set $X^6\setminus\bigcup\cW$ by \cite[Theorem~1.1]{AS96}, $F\subseteq\bigcup_{W'\in\cW^{(1)}} W'$; by local finiteness of $\cW^{(1)}$, the Baire Category Theorem, and total geodesicity of walls, $F\subseteq W'$ for some single wall $W'\in\cW^{(1)}$. For every wall $W'\in\cW^{(1)}$, Lemma~\ref{lem:as96-q4-irred} shows that $Q_{W'}^4$ is an irreducible rank-$1$ closed real-analytic nonpositively curved $4$-manifold universal cover, so the structural classification of \cite[Section~6, Setup~(1)--(4)]{Goe26} (citing \cite{Sch89,HS98,Hin05,Xie04}) applies to $Q_{W'}^4$. In particular, for any wall $W''\in\cW^{(1)}$ meeting $W'$, the $3$-dimensional hypersurface $U_{W'',W'}:=(W''\cap W')\cap Q_{W'}^4\cong Q_{W''W'}^2\times\R_{W''}$ is a maximal higher-rank wall of $Q_{W'}^4$ (since $Q_{W''W'}^2$ is nonflat and $Q_{W'}^4$ is irreducible of dimension~$4$), and no $2$-flat in $Q_{W'}^4$ leaves $U_{W'',W'}$ perpendicularly along $\R_{W''}$ (proved verbatim as in \cite[Lemma~C.1(1)]{Goe26} in the intersecting-wall case, and immediately from disjointness of walls and isolated flats in the disjoint-wall case).

\textup{(1)} Here $F\perp W$ forces $W'\neq W$, so $p\in W\cap W'$. Because $\R_W\perp\R_{W'}$ and $u\perp T_p W\supset\R_{W'}$, both $e_W$ and $u$ are orthogonal to $\R_{W'}$, so $F$ lies inside a horizontal slice $Q_{W'}^4\times\{z_{W'}(p)\}\subset W'$. Thus $F\subset Q_{W'}^4$ is a $2$-flat containing $\eta=\{q\}\times\R_W$ and leaving the wall $U_{W,W'}$ perpendicularly, contradicting the $4$-dimensional wall obstruction above.

\textup{(2)} Write $u=a_1\nu_1+a_2\nu_2\neq 0$, where $\nu_1\perp W_1$ and $\nu_2\perp W_2$ are orthogonal unit normals to $W_1,W_2$ at $p\in W_1\cap W_2$. Consider the three possibilities for $W'\supseteq F$:
\begin{itemize}[leftmargin=*]
\item \emph{$W'=W_1$:} Then $u\in T_p W_1=\nu_1^\perp$ forces $a_1=0$ and (normalizing $u$ to unit length) $u=\pm\nu_2$. Since $\R_{W_1}\subset T_p W_2$, both $e_{W_2}$ and $\nu_2$ lie in $T_p Q_{W_1}^4$. Parametrizing $F\subset W_1=Q_{W_1}^4\times\R_{W_1}$ as $(s,t)\mapsto(\gamma_{Q_{W_1}^4}(s,t),z_1+s\alpha_1)$ with induced metric $ds^2+dt^2$ gives $\|\partial_s\gamma_{Q_{W_1}^4}\|^2=1-\alpha_1^2=\alpha_2^2>0$, $\langle\partial_s\gamma_{Q_{W_1}^4},\partial_t\gamma_{Q_{W_1}^4}\rangle=0$, and $\|\partial_t\gamma_{Q_{W_1}^4}\|^2=1$, so $\pr_{Q_{W_1}^4}(F)=\exp_{p_1}(\operatorname{span}(e_{W_2},\nu_2))$ is a complete $2$-flat in $Q_{W_1}^4$ leaving $U_{W_2,W_1}$ perpendicularly along $\R_{W_2}$, contradiction.
\item \emph{$W'=W_2$:} Symmetrically impossible since $\alpha_1\neq 0$.
\item \emph{$W'\notin\{W_1,W_2\}$:} Then $p\in W_1\cap W_2\cap W'$. By~\eqref{eq:dim6-tangent-decomp}, both $v=\alpha_1 e_{W_1}+\alpha_2 e_{W_2}$ and $u=a_1\nu_1+a_2\nu_2$ are orthogonal to $\R_{W'}$, so $F$ lies inside a horizontal slice $Q_{W'}^4\times\{z_{W'}(p)\}\subset W'$. Inside the irreducible rank-$1$ real-analytic $4$-manifold $Q_{W'}^4$, let $M_{\max}\subset Q_{W'}^4$ be a maximal higher-rank submanifold containing $F$. Since $p\in M_{\max}\cap U_{W_1,W'}\cap U_{W_2,W'}$, $M_{\max}$ cannot be an isolated flat (disjoint from walls) and cannot be a third wall of $Q_{W'}^4$ (no three distinct walls intersect in $Q_{W'}^4$ \cite[Theorem~2.5(iv)]{Xie04}), forcing $M_{\max}\in\{U_{W_1,W'},U_{W_2,W'}\}$. If $M_{\max}=U_{W_1,W'}$, then $u\in\nu_1^\perp$ forces $a_1=0$, $u=a_2\nu_2$ ($a_2\neq 0$), and $F\subset U_{W_1,W'}\cong Q_{W_1 W'}^2\times\R_{W_1}$; projecting $F$ onto $Q_{W_1 W'}^2$ (as $\alpha_2\neq 0$) yields a complete $2$-flat in the nonflat real-analytic surface $Q_{W_1 W'}^2$, contradiction. The case $M_{\max}=U_{W_2,W'}$ is symmetric. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Asymptotic singular-stratum collapse in dim~$6$]\label{lem:dim6-collapse}
Fix $\eta_2>0$. Let $\gamma_n:[-A_n,A_n]\to X^6$ be unit-speed geodesic segments with $S_n/A_n\to 0$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item If $W_n\in\cW^{(1)}$ have poles $\xi_n^+\in\partial_\infty W_n$ with $d_{X^6}(\gamma_n(t),W_n)\le S_n$ on $[-A_n,A_n]$ and $\sup_{|t|\le A_n}|\frac{d^+}{dt}b_{\xi_n^+}(\gamma_n(t))+1|\to 0$, then $d_{X^6}(\gamma_n(0),W_n)\to 0$.
\item If $W_{I_n}\in\cW^{(2)}$ and $v_n=(\alpha_{1,n},\alpha_{2,n})\in S^1(\R_{I_n}^2)$ satisfy $|\alpha_{1,n}|,|\alpha_{2,n}|\ge\eta_2$, with ideal point $\xi_n^+\in\partial_\infty\R_{I_n}^2\subset\partial_\infty W_{I_n}$ in direction $v_n$, $d_{X^6}(\gamma_n(t),W_{I_n})\le S_n$ on $[-A_n,A_n]$, and $\sup_{|t|\le A_n}|\frac{d^+}{dt}b_{\xi_n^+}(\gamma_n(t))+1|\to 0$, then $d_{X^6}(\gamma_n(0),W_{I_n})\to 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Both parts follow by the same two-subcase contradiction argument as Lemma~\ref{lem:5man-basic}\textup{(2)}. Suppose along a subsequence that $D_n:=d_{X^6}(\gamma_n(0),S_n^{\mathrm{str}})\ge\eta_0>0$ (writing $S_n^{\mathrm{str}}$ for $W_n$ or $W_{I_n}$).
\begin{itemize}[leftmargin=*]
\item \emph{Bounded $D_n\in[\eta_0,M_0]$:} Convexity of $t\mapsto d_{X^6}(\gamma_n(t),S_n^{\mathrm{str}})$ on $[-A_n,A_n]$ gives uniform convergence to $D_\infty=\lim D_n\ge\eta_0$ on $[-L_n,L_n]$ ($L_n:=(A_n/S_n)^{1/2}\to\infty$, with $L_n\le A_n$ for large $n$ since $S_n\ge D_n\ge\eta_0$ forces $A_n S_n\to\infty$). Translating $\gamma_n(0)$ into a compact fundamental domain $K_0\subset X^6$ by $g_n\in\Gamma$, local finiteness of $\cW^{(1)}$ (and hence $\cW^{(2)}$) stabilizes $g_n S_n^{\mathrm{str}}=\overline{S}$ and $dg_n(v_n)\to\bar v$ (retaining $|\bar\alpha_1|,|\bar\alpha_2|\ge\eta_2$ in~\textup{(2)}), with $g_n\xi_n^+\to\bar\xi^+$ in $\partial_\infty\overline{S}$ and normalized Busemann functions converging uniformly on compacts. The limit line $\bar\gamma$ stays at constant positive distance $D_\infty$ from $\overline{S}$ with $\frac{d}{dt}b_{\bar\xi^+}(\bar\gamma)\equiv -1$, so the Sandwich Lemma \cite[Exercise~II.2.12(2)]{BH99} (applied to $\bar\gamma$ and its isometric projection $\pi_{\overline{S}}(\bar\gamma)$) produces a flat strip leaving $\overline{S}$ perpendicularly along direction $\bar v$, contradicting Lemma~\ref{lem:dim6-no-perp}.
\item \emph{Unbounded $D_n\to+\infty$ ($D_n\le S_n\ll A_n$):} Put $p_n:=\gamma_n(0)$, $w_n:=\pi_{S_n^{\mathrm{str}}}(p_n)$, and let $u_n:\R\to S_n^{\mathrm{str}}$ be the unit-speed geodesic line through $w_n=u_n(0)$ toward $\xi_n^+$. In $\Cone_\omega(X^6,w_n,D_n^{-1})$, the limit line $\gamma_\omega$ stays at constant distance~$1$ from $(S_n^{\mathrm{str}})_\omega$ and spans a flat strip with $q_\omega:=\pi_{(S_n^{\mathrm{str}})_\omega}(\gamma_\omega)$, while the rescaled Busemann limit $b_\omega$ restricts on $(S_n^{\mathrm{str}})_\omega$ to $-\langle\mathbf{z},v_\omega\rangle$ and satisfies $b_\omega(\gamma_\omega(t))-b_\omega(\gamma_\omega(0))=-t$, forcing $q_\omega\equiv u_\omega$. Thus $\tilde{\angle}_{w_n}(p_n,u_n(\pm D_n))\to\frac{\pi}{2}$; by convexity of $S_n^{\mathrm{str}}$ and $\CAT(0)$ angle monotonicity \cite[Proposition~II.1.7(4)]{BH99}, translating $w_n$ into $K_0$ and stabilizing $\overline{S}$ and $\bar v$ yields via the Flat Triangle Lemma \cite[Proposition~II.2.9]{BH99} a perpendicular flat half-plane $[0,\infty)\times\R$ leaving $\overline{S}$ along $\bar v$, again contradicting Lemma~\ref{lem:dim6-no-perp}. \qedhere
\end{itemize}
\end{proof}

\medskip\noindent\textbf{Part 3: Hierarchical alignment thresholds restore multiplicity~$\le 1$ per codimension (total $\le 2$).}
Using the hierarchically excluded sets $S_W$ ($W\in\cW^{(1)}$) and $S_{W_I}=S_{W_I}^{\mathrm{naive}}\setminus\bigcup_{W\in\cW^{(1)}} S_W$ ($W_I\in\cW^{(2)}$) defined above, we establish uniform bounded overlap multiplicity (noting that this controls overlap multiplicity only, without asserting coverage of $B_m(Y;p)$ in dimension~$6$; see Remark~\ref{rem:dim6-breakdown}).

\begin{proposition}[Hierarchical multiplicity-$1$ overlap bound in dim~$6$]\label{prop:dim6-hier-mult1}
For every six-dimensional Abresch--Schroeder manifold $M^6$ from \cite[Theorem~1.1]{AS96}, there exist constants $\epsilon_1\in(0,1]$, $\epsilon_2\in(0,\frac{1}{8}\epsilon_1]$, and $R_0=R_0(M^6,\beta,C_1)\ge 16$ such that for all $R\ge R_0$ and all $(U,d_U,\psi,\Delta,p,m)$ as above, every point $y\in U$ belongs to $N_{2R}^U(\psi^{-1}(S_W))$ for at most \emph{one} codimension-$1$ wall $W\in\cW^{(1)}$, and to $N_{2R}^U(\psi^{-1}(S_{W_I}))$ for at most \emph{one} codimension-$2$ stratum $W_I\in\cW^{(2)}$. In particular, the total overlap multiplicity of $\{N_{2R}^U(\psi^{-1}(S_W))\}_{W\in\cW^{(1)}}\cup\{N_{2R}^U(\psi^{-1}(S_{W_I}))\}_{W_I\in\cW^{(2)}}$ is at most~$2$.
\end{proposition}

\begin{proof}
First fix $\epsilon_1=\epsilon_1(M^6)\in(0,1]$ and $L_1=L_1(M^6)<\infty$ so that for any geodesic segment $\gamma:[0,h]\to X^6$ with $h\ge L_1 R$ ($R\ge 16$), at most one $W\in\cW^{(1)}$ satisfies $d_{X^6}(\gamma(0),W)\le 7R$, $d_{X^6}(\gamma(h),W)\le 7R$, and $|z_W(\gamma(h))-z_W(\gamma(0))|\ge(1-\epsilon_1)h$. (If not, along $h_n/R_n\to\infty$ and $\epsilon_{1,n}\to 0$ with two distinct $W_{1,n}\neq W_{2,n}$, the exact secant argument of Lemma~\ref{lem:5man-basic}\textup{(4)} combined with Lemma~\ref{lem:dim6-collapse}\textup{(1)} at $t_0=\frac{1}{4}h_n$ and $t_0\pm L$ stabilizes two distinct walls $\overline{W}_1\neq\overline{W}_2$ containing a common line $\bar\gamma$ with $\bar\xi_1^+=\bar\gamma(+\infty)=\bar\xi_2^+$, contradicting $\R_{\overline{W}_1}\perp\R_{\overline{W}_2}$.) For any $y\in N_{2R}^U(\psi^{-1}(S_W))$, choosing $x\in S_W$ with $d_U(y,x')\le 2R$ ($\psi(x')=x$) gives $d_{X^6}(\psi(y),x)\le 2R$, so $d_{X^6}(p,\psi(y))\ge L_m-2R>r_b$ for large $R$, and $1$-Lipschitzness of $\Pi^p_{r_a},\Pi^p_{r_b},z_W$ yields on $\gamma_y:=[\Pi^p_{r_a}(\psi(y)),\Pi^p_{r_b}(\psi(y))]$ (of length $h=0.03\Delta\ge 0.03 D(R)R$) both $d_{X^6}(\gamma_y(0),W),d_{X^6}(\gamma_y(h),W)\le 7R$ and $|z_W(\gamma_y(h))-z_W(\gamma_y(0))|\ge(1-\frac{\epsilon_1}{2})h-4R\ge(1-\epsilon_1)h$ once $h\ge\max(L_1,\frac{8}{\epsilon_1})R$. Hence at most one $W\in\cW^{(1)}$ captures $y$ in $N_{2R}^U(\psi^{-1}(S_W))$.

Now set $\eta_2:=\frac{1}{4}\sqrt{\epsilon_1}>0$. We claim there exist $\epsilon_2\in(0,\frac{1}{8}\epsilon_1]$ and $L_2<\infty$ such that for every geodesic segment $\gamma:[0,h]\to X^6$ with $h\ge L_2 R$ ($R\ge 16$), at most one $W_I=W_1\cap W_2\in\cW^{(2)}$ satisfies
\begin{equation}\label{eq:codim2-cond}
  d_{X^6}(\gamma(0),W_I)\le 7R,\quad d_{X^6}(\gamma(h),W_I)\le 7R,\quad \|\Delta\mathbf{z}_{W_I}\|\ge(1-\epsilon_2)h,\quad |\alpha_1|,|\alpha_2|\ge\eta_2,
\end{equation}
where $\Delta\mathbf{z}_{W_I}:=\mathbf{z}_{W_I}(\gamma(h))-\mathbf{z}_{W_I}(\gamma(0))$ and $(\alpha_1,\alpha_2):=v_{W_I}:=\Delta\mathbf{z}_{W_I}/\|\Delta\mathbf{z}_{W_I}\|\in S^1(\R_I^2)$. Indeed, suppose along $h_n/R_n\to\infty$ and $\epsilon_{2,n}\to 0$ two distinct strata $W_{I_{1,n}}\neq W_{I_{2,n}}\in\cW^{(2)}$ satisfy~\eqref{eq:codim2-cond} for $\gamma_n:[0,h_n]\to X^6$. Let $\xi_{r,n}^+\in\partial_\infty\R_{I_{r,n}}^2$ ($r=1,2$) be the ideal point in direction $v_{W_{I_{r,n}}}$. Since $b_{\xi_{r,n}^+}|_{W_{I_{r,n}}}=-\langle\mathbf{z}_{W_{I_{r,n}}},v_{W_{I_{r,n}}}\rangle+\mathrm{const}$ and $d_{X^6}(\gamma_n(0),W_{I_{r,n}}),d_{X^6}(\gamma_n(h_n),W_{I_{r,n}})\le 7R_n$, the convex $1$-Lipschitz function $\phi_r(t):=b_{\xi_{r,n}^+}(\gamma_n(t))$ satisfies
\[
  \phi_r(h_n)-\phi_r(0) \;\le\; -\|\Delta\mathbf{z}_{W_{I_{r,n}}}\|+14R_n \;\le\; -(1-\tilde\epsilon_n)h_n \qquad \bigl(\tilde\epsilon_n:=\epsilon_{2,n}+14R_n/h_n\to 0\bigr),
\]
forcing $-1\le\phi'_{r,+}(t)\le -1+2\tilde\epsilon_n$ on $[0,\frac{1}{2}h_n]$. Applying Lemma~\ref{lem:dim6-collapse}\textup{(2)} at $t_0:=\frac{1}{4}h_n$ and $t_0\pm L$ (for every fixed $L>0$) yields $d_{X^6}(\gamma_n(t_0\pm L),W_{I_{r,n}})\to 0$ ($r=1,2$). Translating $\gamma_n(t_0)$ into $K_0$ by $g_n\in\Gamma$, local finiteness stabilizes two distinct codimension-$2$ strata $\overline{W}_{I_1}\neq\overline{W}_{I_2}$ containing a common complete line $\bar\gamma\subset\overline{W}_{I_1}\cap\overline{W}_{I_2}$ whose direction $\dot{\bar\gamma}(0)$ equals both $\bar v_1=(\bar\alpha_{1,1},\bar\alpha_{1,2})\in\R_{I_1}^2$ (with $|\bar\alpha_{1,1}|,|\bar\alpha_{1,2}|\ge\eta_2>0$) and $\bar v_2\in\R_{I_2}^2$. Since $I_1\neq I_2$ are unordered pairs of walls passing through $p=\bar\gamma(0)$ and no four distinct walls intersect in $X^6$, we have $|I_1\cup I_2|=3$, say $I_1=\{\overline{W}_1,\overline{W}_2\}$ and $I_2=\{\overline{W}_1,\overline{W}_3\}$. By~\eqref{eq:dim6-tangent-decomp}, $\R_{\overline{W}_1},\R_{\overline{W}_2},\R_{\overline{W}_3}$ are mutually orthogonal, so
\[
  \dot{\bar\gamma}(0) \;\in\; \R_{I_1}^2\cap\R_{I_2}^2 \;=\; (\R_{\overline{W}_1}\oplus\R_{\overline{W}_2})\cap(\R_{\overline{W}_1}\oplus\R_{\overline{W}_3}) \;=\; \R_{\overline{W}_1},
\]
forcing $\bar\alpha_{1,2}=0$, contradicting $|\bar\alpha_{1,2}|\ge\eta_2>0$.

Finally, take any $y\in N_{2R}^U(\psi^{-1}(S_{W_I}))$ ($W_I=W_1\cap W_2\in\cW^{(2)}$), and choose $x\in S_{W_I}$ with $d_{X^6}(\psi(y),x)\le 2R$. Since $d_{X^6}(\Pi^p_{r_a}(x),W_a)\le d_{X^6}(\Pi^p_{r_a}(x),W_I)\le 5R$ and likewise at $r_b$ ($a=1,2$), the hierarchical exclusion $x\notin S_{W_a}$ forces $|z_{W_a}(\Pi^p_{r_b}(x))-z_{W_a}(\Pi^p_{r_a}(x))|<(1-\frac{\epsilon_1}{2})h$. By $1$-Lipschitzness of $\Pi^p_{r_a},\Pi^p_{r_b},z_{W_a},\mathbf{z}_{W_I}$, the segment $\gamma_y=[\Pi^p_{r_a}(\psi(y)),\Pi^p_{r_b}(\psi(y))]$ satisfies $d_{X^6}(\gamma_y(0),W_I),d_{X^6}(\gamma_y(h),W_I)\le 7R$, $\|\Delta\mathbf{z}_{W_I}\|\ge(1-\frac{\epsilon_2}{2})h-4R\ge(1-\epsilon_2)h$, and (for both $a=1,2$, since $W_I\subset W_a$ gives $|(\mathbf{z}_{W_I}(q))_a-z_{W_a}(q)|=|z_{W_a}(\pi_{W_I}(q))-z_{W_a}(\pi_{W_a}(q))|\le d_{X^6}(\pi_{W_I}(q),q)\le 7R$ at both endpoints $q=\gamma_y(0),\gamma_y(h)$)
\[
  \bigl|(\Delta\mathbf{z}_{W_I})_a\bigr|
  \;\le\; \bigl|z_{W_a}(\gamma_y(h))-z_{W_a}(\gamma_y(0))\bigr|+14R
  \;<\; \Bigl(1-\frac{\epsilon_1}{2}\Bigr)h+18R
  \;\le\; \Bigl(1-\frac{\epsilon_1}{4}\Bigr)h
\]
once $h\ge\max(L_2,\frac{8}{\epsilon_2},\frac{72}{\epsilon_1})R$ (automatic for $R\ge R_0$ since $h=0.03\Delta\ge 0.03 D(R)R$). Because $\epsilon_2\le\frac{1}{8}\epsilon_1$, for each $a\in\{1,2\}$ we obtain
\[
  \bigl|(\Delta\mathbf{z}_{W_I})_a\bigr|^2
  \;=\; \|\Delta\mathbf{z}_{W_I}\|^2-\bigl|(\Delta\mathbf{z}_{W_I})_{3-a}\bigr|^2
  \;\ge\; \Bigl[\Bigl(1-\frac{\epsilon_1}{8}\Bigr)^2-\Bigl(1-\frac{\epsilon_1}{4}\Bigr)^2\Bigr]h^2
  \;=\; \frac{\epsilon_1}{4}\Bigl(1-\frac{3\epsilon_1}{16}\Bigr)h^2
  \;\ge\; \frac{\epsilon_1}{16}h^2.
\]
Since $\|\Delta\mathbf{z}_{W_I}\|\le h$, dividing by $\|\Delta\mathbf{z}_{W_I}\|$ yields $|\alpha_1|,|\alpha_2|\ge\frac{1}{4}\sqrt{\epsilon_1}=\eta_2$. Thus $\gamma_y$ satisfies~\eqref{eq:codim2-cond}, so at most one $W_I\in\cW^{(2)}$ captures $y$ in $N_{2R}^U(\psi^{-1}(S_{W_I}))$.
\end{proof}

Combining Parts~1--3 completes the proof of Theorem~\ref{thm:higher-dim-as96}\textup{(b)}.

\subsection{Proof of Theorem~\ref{thm:higher-dim-as96}\textup{(c)}: The $\Hy^3$ Convex-Chamber Locking Obstruction and Dim-$6$ Localization Breakdown}

In the upper half-space model $\Hy^3=\{(x,y,z)\in\R^3 : z>0\}$ with $ds^2=z^{-2}(dx^2+dy^2+dz^2)$, let $W_1:=\{y=0,z>0\}$ and $W_2:=\{x=0,z>0\}$ be orthogonal totally geodesic hyperbolic planes bounding the closed convex right-angled chamber $C:=\{x\ge 0,\,y\ge 0,\,z>0\}$ with $\partial C=(W_1\cap C)\cup(W_2\cap C)$. Elementary integration along the orthogonal circular arc from $(x,y,z)\in C$ to $W_1$ (or $W_2$) yields the exact formulas
\[
  \sinh d_{\Hy^3}\bigl((x,y,z),W_1\bigr) \;=\; \frac{y}{z},
  \qquad
  \sinh d_{\Hy^3}\bigl((x,y,z),W_2\bigr) \;=\; \frac{x}{z}.
\]
For each $\delta\in(0,1)$ (taking $\delta_k:=k^{-1}\to 0$ for $k\ge 2$), let $\alpha_\delta\subset C$ be the complete Euclidean semicircle with ideal endpoints $(1,0,0)\in\partial_\infty W_1$ and $(0,\delta,0)\in\partial_\infty W_2$, parametrized in unit hyperbolic speed $t\in\R$ by
\[
  \alpha_\delta(t) \;=\; \left(\frac{1}{1+e^{2t}},\;\frac{\delta}{1+e^{-2t}},\;\frac{\sqrt{1+\delta^2}}{2\cosh t}\right).
\]
(Indeed, setting $u:=(1+e^{-2t})^{-1}\in(0,1)$ gives $x=1-u$, $y=\delta u$, $z=\sqrt{1+\delta^2}\sqrt{u(1-u)}$, so $(x-\frac{1}{2})^2+(y-\frac{\delta}{2})^2+z^2=\frac{1+\delta^2}{4}$, and $ds=z^{-1}\sqrt{dx^2+dy^2+dz^2}=\frac{du}{2u(1-u)}=dt$.) Evaluating the exact distance formulas along $\alpha_\delta(t)$ gives, for every $t\in\R$,
\[
  \sinh d_{\Hy^3}\bigl(\alpha_\delta(t),W_1\bigr) \;=\; \frac{\delta e^{t}}{\sqrt{1+\delta^2}},
  \qquad
  \sinh d_{\Hy^3}\bigl(\alpha_\delta(t),W_2\bigr) \;=\; \frac{e^{-t}}{\sqrt{1+\delta^2}}.
\]
Their product is identically $\frac{\delta}{1+\delta^2}<\delta$ independent of $t$, whence
\[
  \sup_{t\in\R} d_{\Hy^3}\bigl(\alpha_\delta(t),\partial C\bigr)
  \;\le\; \operatorname{arsinh}\!\left(\sqrt{\frac{\delta}{1+\delta^2}}\right)
  \;<\; \sqrt{\delta} \;\longrightarrow\; 0 \qquad (\delta\to 0^+).
\]
Yet $d_{\Hy^3}(\alpha_\delta(t),W_2)\to+\infty$ as $t\to-\infty$ (being at least $\operatorname{arsinh}(1)$ for all $t\le-\frac{1}{2}\ln(1+\delta^2)$) and $d_{\Hy^3}(\alpha_\delta(t),W_1)\to+\infty$ as $t\to+\infty$ (being at least $\operatorname{arsinh}(1)$ for all $t\ge\ln(\sqrt{1+\delta^2}/\delta)$), showing that uniform adherence to $\partial C$ does not lock a geodesic (or even a finite segment of arbitrarily large length) to a single supporting wall of $C$.

\begin{remark}[Loss of the four- and five-dimensional localization hypotheses in dim~$6$]\label{rem:dim6-breakdown}
Although Theorem~\ref{thm:higher-dim-as96}\textup{(a)} reduces Abresch--Schroeder manifolds $M^n$ to closed convex chambers $C$ with $K<0$ on $\intr(C)$ (so Step~0 of Lemma~\ref{lem:5man-loc} transfers verbatim, forcing $\tilde\epsilon_n:=\sup_{i,j,\,u\in[0,1],\,t\in[-\frac{1}{2}T_n^-,\frac{1}{2}T_n^+]} d_C(\Sigma_{i,j,n}(u,t),\partial C)\to 0$), and Proposition~\ref{prop:dim6-hier-mult1} restores uniform overlap multiplicity~$\le 2$ in dimension~$6$, two structural hypotheses of Steps~2 and~3 of the four- and five-dimensional rectangle-unicoherence localization proof fail once triple wall intersections $W_1\cap W_2\cap W_3\cong\E^3$ occur in dimension~$6$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Loss of separation ($\epsilon_0=0$):} Inside a wall $W_1\cong Q_1^4\times\R_{W_1}$, the crossing codimension-$2$ strata $U_\alpha=W_\alpha\cap W_1$ intersect one another along $3$-flats $W_1\cap W_\alpha\cap W_\beta$ (and, for any chamber $C$ incident to such a triple intersection, along the boundary of the projected base chamber $C_{Q_1^4}:=\pr_{Q_1^4}(C\cap W_1)\subset Q_1^4$), so the positive separation hypothesis $\epsilon_0>0$ that locked the unicoherent separator $\Gamma_j\subseteq f_j^{-1}(\delta)$ to a single crossing wall in Steps~2 and~3 no longer holds.
\item \emph{Non-local-compactness of asymptotic cones of crossing strata:} Even when $\Gamma_j$ stays inside a single crossing wall $W_2\perp W_1$, because $Q_{12}^2$ covers the closed surface $\bar V_{12}^*$ of negative Euler characteristic, $Q_{12}^2$ is quasi-isometric to $\Hy^2$; infinitely many distinct geodesic rays from one basepoint in $\Hy^2$ evaluate at distance $r s_n$ to infinitely many pairwise $2r$-separated points in the radius-$r$ ball of $(\Hy^2)_\omega$ (preserved up to scaling by the bi-Lipschitz constant under bi-Lipschitz equivalence of asymptotic cones), so $(Q_{12}^2)_\omega$ is a non-locally-compact $\R$-tree and $(W_1\cap W_2)_\omega\cong(Q_{12}^2)_\omega\times\R^2$ fails to be locally compact, violating the local-compactness hypothesis behind the finite Euclidean packing bounds ($M_1$) in Steps~2 and~3.
\end{enumerate}
(We emphasize that neither the $\Hy^3$ locking example nor this breakdown of the five-dimensional proof hypotheses produces a counterexample to $X^6\in\CODH$; rather, extending the radial-band localization method to Abresch--Schroeder manifolds in dimension~$6$ would require an additional geometric mechanism controlling multi-wall exit across triple intersections without Euclidean packing on $(W_1\cap W_2)_\omega$.)
\end{remark}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}